\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,longtable,array,enumitem,multirow}
\usepackage[left=2.5cm,right=2.5cm,top=2.7cm,bottom=2.7cm]{geometry}
\usepackage{microtype,mathrsfs,fvextra,xurl,xcolor,needspace}
\definecolor{DeepBlue}{HTML}{173F67}
\definecolor{DeepTeal}{HTML}{137B80}
\definecolor{CertificateLink}{HTML}{8E1459}
\usepackage[colorlinks=true,linkcolor=DeepBlue,citecolor=DeepTeal,urlcolor=DeepTeal]{hyperref}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\DeclareMathOperator{\Irr}{Irr}

\DeclareMathOperator{\Bl}{Bl}
\DeclareMathOperator{\bl}{bl}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Inn}{Inn}
\DeclareMathOperator{\Out}{Out}
\DeclareMathOperator{\Ind}{Ind}

\DeclareMathOperator{\Inf}{Inf}
\DeclareMathOperator{\Syl}{Syl}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\GU}{GU}
\DeclareMathOperator{\SU}{SU}
\DeclareMathOperator{\Sp}{Sp}

\DeclareMathOperator{\Spin}{Spin}

\DeclareMathOperator{\Br}{Br}

\DeclareMathOperator{\Lin}{Lin}
\DeclareMathOperator{\dz}{dz}
\DeclareMathOperator{\tr}{tr}

\DeclareMathOperator{\Cl}{Cl}

\newcommand{\Z}{\mathbb Z}

\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\K}{\mathbb K}
\newcommand{\cO}{\mathcal O}
\newcommand{\cE}{\mathcal E}

\newcommand{\bG}{\mathbf G}

\newcommand{\bL}{\mathbf L}
\newcommand{\bM}{\mathbf M}

\newcommand{\bX}{\mathbf X}

\newcommand{\bU}{\mathbf U}

\newcommand{\gec}{\mathrel{\geq_c}}
\newcommand{\geb}{\mathrel{\geq_b}}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=*,itemsep=3pt}
\setlist[itemize]{leftmargin=*,itemsep=3pt}
\DefineVerbatimEnvironment{verbatim}{Verbatim}{fontsize=\small,breaklines=true,breakanywhere=true}
\makeatletter
\def\section{\@startsection{section}{1}\z@
  {1.5\linespacing\@plus\linespacing}{.5\linespacing}
  {\normalfont\scshape\centering}}
\def\subsection{\@startsection{subsection}{2}\z@
  {.7\linespacing\@plus.7\linespacing}{.3\linespacing}
  {\normalfont\bfseries}}
\makeatother

\title[Further cases of the inductive Alperin--McKay condition]
{Further cases of the inductive Alperin--McKay condition}
\author{Qiyue Tang}
\address{Zhili College, Tsinghua University, Beijing 100084, China}
\email{tangqy24@mails.tsinghua.edu.cn}
\date{November 14, 2026}
\hypersetup{
  pdftitle={Further cases of the inductive Alperin--McKay condition},
  pdfauthor={Qiyue Tang},
  pdfsubject={Inductive Alperin--McKay conditions for classical groups and F4},
  pdfkeywords={Alperin--McKay conjecture, inductive condition, finite groups of Lie type}
}
\begin{document}
\begin{abstract}
We verify the inductive Alperin--McKay condition for simple groups
of types \(A\), \({}^2A\), \(B\), \(C\), and \(F_4\), for groups of
type \(D\) in even defining characteristic, and for unipotent blocks
of type \(D\). The constructions at odd nondefining primes retain
the actual defect normalizers, central characters, and block
relations for all ordinary upper characters. These results
supply further simple-group cases required by the reduction of
the Alperin--McKay conjecture.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:introduction}

For a block \(B\) of a finite group \(G\), let \(\Irr_0(B)\) denote
its ordinary irreducible characters of height zero. If \(D\) is
a defect group of \(B\), and \(b\) its Brauer correspondent in
\(N_G(D)\), the Alperin--McKay conjecture predicts
\[
                         |\Irr_0(B)|=|\Irr_0(b)|.
\]
Sp\"ath's reduction \cite{Spaeth13AM} asks for more than this
equality on simple groups: the bijection on a universal cover
must respect automorphisms, central characters, and blocks of
ordinary characters above every matched pair. We use the
character-triple formulation of this inductive condition,
abbreviated iAM, recalled in Section~\ref{sec:finite}.

\begin{theorem}\label{thm:main}
Every nonabelian finite simple group of type \(A\), \({}^2A\),
\(B\), \(C\), or \(F_4\) satisfies iAM for every prime.
The same conclusion holds for simple groups of type
\(D_n^\epsilon(q)\), \(n\geq4\), when \(q\) is even.
For arbitrary \(q\), every unipotent block of the natural
type-\(D_n^\epsilon(q)\) group satisfies the iAM block condition
on the prescribed central quotient.
\end{theorem}

Here a unipotent block means the \emph{whole block} containing
a unipotent character; all its ordinary nonunipotent characters
are included. In the last assertion, a block is considered on
the prescribed central quotient of the natural simply connected
group. At the extra universal cover of \(\Omega_8^+(2)\), all
central-character sectors are treated in
Section~\ref{sec:exceptional-covers}.
The theorem makes no assertion about nonunipotent type-\(D\)
blocks in odd defining characteristic.

The prime two is a published case for all simple groups
\cite{Ruh25Two}. The defining-characteristic case, including
exceptional covers, is \cite[Lemma~7.4]{BR22}. It therefore
suffices to prove the theorem at odd nondefining primes.
The additional assertions about natural-group source systems,
actual defect normalizers, and ordinary regular fibres in the
family sections concern these odd nondefining primes.
The table separates the main previously published inputs
from the additional arguments of this paper.
\begin{center}\small
\begin{tabular}{@{}p{.19\textwidth}p{.36\textwidth}p{.37\textwidth}@{}}
\toprule
Type & Published input & Argument retained here\\
\midrule
\(A,{}^2A\) &
\(\ell\geq5\): \cite[Corollary~12.5]{Ruh22QI};
maximal defect: \cite{CS15} &
Prime three, natural central covers, and all ordinary regular fibres\\
\(B,C\) &
Odd \(q\), \(\ell\geq5\): \cite{BR23};
small even-field groups: \cite{SF14} &
Prime three and the remaining even-characteristic symplectic groups\\
\(D\) &
Unipotent source classification and ordinary Jordan theory &
Complete unipotent blocks; rank induction staying in characteristic two\\
\(F_4\) &
Block classification \cite{KM13,KM15,AHL22};
\(F_4(2)\): \cite[Proposition~4]{Sambale17} &
Full ordinary inverses and automorphism actions, including the prime three\\
\bottomrule
\end{tabular}
\end{center}

The proof has three common parts. An ordinary correction theorem
upgrades a central character-triple comparison to a block
comparison while retaining coefficients of arbitrary degree.
A normal defect-zero source theorem passes from a source
normalizer to the actual defect normalizer. Rational Levi
assembly and ordinary Jordan transfer preserve the prescribed
regular block anchors and actual field and graph returns.
The family sections verify the hypotheses on concrete sources,
including the inverse parametrization of the entire relevant
height-zero set. Finite computations used at the small boundaries
are described in Section~\ref{sec:finite-certificates}.

\section{Ordinary character triples and block comparison}\label{sec:finite}

For a positive integer $n$, write $n_\ell=\ell^{v_\ell(n)}$
and $n_{\ell'}=n/n_\ell$, where $v_\ell(n)$ is the
$\ell$-adic valuation. For a finite group $H$, let
$\Lin(H)$ be its group of linear ordinary characters and
let $\Lin_{\ell'}(H)$ consist of those of order prime to
$\ell$. Write $\dz_\ell(H)$ for the irreducible ordinary
characters $\theta$ with $\theta(1)_\ell=|H|_\ell$,
and abbreviate this to $\dz(H)$ when $\ell$ is fixed.
For $\theta\in\Irr(H)$ put
\[
 d_\ell^H(\theta)=v_\ell(|H|)-v_\ell(\theta(1)).
\]
If $B=\bl(\theta)$ has defect group $D$, its height is
$h_B(\theta)=v_\ell(|D|)-d_\ell^H(\theta)$.
We write $\operatorname{Def}(B)$ for the set of defect
groups of $B$, and $\Irr(H\mid\eta)$ for the irreducible
characters of $H$ lying above a specified character
$\eta$ of a normal subgroup.
The groups $O_\ell(H)$ and $O_{\ell'}(H)$ are the largest
normal $\ell$- and $\ell'$-subgroups of $H$, respectively.
We write $O^\ell(H)$ for the intersection of the normal
subgroups of $H$ whose index is a power of $\ell$.

Fix a splitting modular system $(\K,\cO,k)$ for all finite groups
under consideration, with residue characteristic $\ell$. Reduction
of an algebraic integer is denoted by a superscript $*$.
For a union $S$ of conjugacy classes of a finite group $H$,
put $S^+=\sum_{s\in S}s\in\cO H$. For $\theta\in\Irr(H)$,
its ordinary central character has value
\[
 \omega_\theta(S^+)=\frac{1}{\theta(1)}\sum_{s\in S}\theta(s).
\]
This is an algebraic integer. Its reduction is the value of the
central character of $\bl(\theta)$ on $S^+$. In particular, block
induction can be tested by comparing an ambient class sum with its
intersection with the subgroup.

\subsection{The inductive condition and its quantifiers}

Suppose $G\lhd Y=GH$, $M=G\cap H$, and $\chi\in\Irr(G)$,
$\psi\in\Irr(M)$ are invariant under $Y,H$, respectively. An
associated projective representation $P$ of $Y$ restricts to a
representation of $G$ affording $\chi$; its factor set is inflated
from $Y/G$. We use normalized finite factor sets, trivial if either
argument belongs to the base group. The relation
\[
                  (Y,G,\chi)\gec(H,M,\psi)
\]
means that $C_Y(G)\leq H$ and associated systems $P,Q$ have the
same factor set on $H$ and the same scalar matrices on the whole
group $C_Y(G)$. For $G\leq V\leq Y$, the same irreducible
inverse-factor-set representation $E$ of $V/G\simeq(V\cap H)/M$
gives the ordinary correspondence
\begin{equation}\label{eq:ordinary-coefficients}
 \tr(E\otimes P|_V)\longmapsto\tr(E\otimes Q|_{V\cap H}).
\end{equation}
Clifford theory says that this exhausts all ordinary characters
above $\chi$ and $\psi$. We write $\ge_b$ if, in addition, a
defect group $D$ of $\bl(\psi)$ satisfies $C_Y(D)\leq H$ and
every correspondence~\eqref{eq:ordinary-coefficients} satisfies
\begin{equation}\label{eq:block-triple}
 \bl\bigl(\tr(E\otimes Q|_{V\cap H})\bigr)^V
       =\bl\bigl(\tr(E\otimes P|_V)\bigr).
\end{equation}
These are the ordinary character-triple relations of
\cite{NS14,Spaeth17Dade,Spaeth18Reduction}.

Let $S$ be nonabelian simple, let $G$ be its universal covering
group, and let $B$ be a block with noncentral defect $D$. Set
$\Gamma=\Aut(G)_{B,D}$. The inductive Alperin--McKay condition
requires a $\Gamma$-stable subgroup $N_G(D)\leq M<G$, its
corresponding block $b$ with $b^G=B$, and a $\Gamma$-equivariant
bijection $\Omega:\Irr_0(B)\to\Irr_0(b)$ preserving all
characters of $Z(G)$. For every $\chi$, with
$K_\chi=\ker\chi\cap Z(G)$, it further requires
\begin{equation}\label{eq:strong-iAM}
 \bigl((G/K_\chi)\rtimes\Gamma_\chi,G/K_\chi,\bar\chi\bigr)
 \geb
 \bigl((M/K_\chi)\rtimes\Gamma_\chi,M/K_\chi,
                   \overline{\Omega(\chi)}\bigr).
\end{equation}
This is \cite[Definition 4.12]{Spaeth18Reduction}. The relation
in~\eqref{eq:strong-iAM} concerns every intermediate group and
every ordinary upper character. The linear correction below is extended on the effective outer
group; the relation~\eqref{eq:strong-iAM} is imposed on
$\Gamma_\chi$.

We use restriction, transitivity, the induction theorem for
character triples, and the block Butterfly theorem in
\cite[Section 3]{NS14}, \cite[Theorem 4.6]{Spaeth18Reduction}
and \cite[Theorem 1.10]{Ruh22JD}. In the last theorem the
conjugation images of the two ambient groups must coincide,
and the new local group is the inverse image of the old local
action image. We verify those requirements whenever the ambient
group is changed.

\subsection{An ordinary correction theorem}

\begin{theorem}\label{thm:upgrade}
Let $G\lhd Y=GH$, $M=G\cap H$, and let $\chi,\psi$ be as above.
Put $B=\bl(\chi)$, $b=\bl(\psi)$. Assume
\[
 b^G=B,\qquad D\in\operatorname{Def}(b),\qquad C_Y(D)\leq H.
\]
Suppose associated projective systems $P,Q$ give
$(Y,G,\chi)\ge_c(H,M,\psi)$, with the same finite factor set.
Write $C=C_Y(G)$ and $F=Y/(GC)$. Assume that every
$F$-invariant linear character of order prime to $\ell$ of every
normal subgroup of $F$ extends to a linear character of $F$ of
order prime to $\ell$. Then there is $\delta\in\Lin_{\ell'}(F)$
such that $P$ and $\delta Q$ give
\[
                    (Y,G,\chi)\ge_b(H,M,\psi).
\]
If $G$ is perfect, $b,B$ have the same actual defect group $D$,
and $N_Y(D)\leq H$, the same assertion holds on each quotient by
a $Y$-normal subgroup $K\leq Z(G)\cap\ker\chi\cap\ker\psi$.
The lower matched pair is unchanged.
\end{theorem}

\begin{proof}
We first treat genuine representations, with characters
$\widehat\chi\in\Irr(Y)$ and $\psi_0\in\Irr(H)$ extending
$\chi,\psi$. Let $T=Y[B]$ be Dade's ramification group. Its
cyclic membership test gives
\begin{equation}\label{eq:ramification-hereditary}
 V[B]=V\cap Y[B]\quad(G\leq V\leq Y).
\end{equation}
In particular $T[B]=T$ and $V[B]=V$ when $V\leq T$.
Moreover $C\leq T$: for $c\in C$, the element $c$ is central
in $G\langle c\rangle$ and acts in the restriction of
$\widehat\chi$ as a root of unity, whose reduction is nonzero.
This is the ramification test of \cite[Notation 3.1]{KS15}.

Apply \cite[Theorem C(b)(2)]{KS15} to $(T,G,T\cap H,M)$.
The chosen extension of $\chi$ restricts to $T$; the chosen
extension of the prescribed $\psi$ restricts to the local
preimage of every Sylow $\ell$-subgroup of $T/G$; and
$C_T(D)\leq T\cap H$. The theorem gives an extension
$\eta\in\Irr(T\cap H)$ of this same $\psi$ satisfying
\begin{equation}\label{eq:KS-all-subgroups}
 \bl(\eta|_{V\cap H})^V=\bl(\widehat\chi|_V)
                        \quad(G\leq V\leq T).
\end{equation}
There is a unique line $\lambda\in\Lin(T/G)$ with
$\eta=(\psi_0|_{T\cap H})\lambda$. This is a tensor identity:
after identifying the two representations on $M$, their matrix
quotient centralizes that irreducible representation and is scalar.
Write $\lambda=\lambda_\ell\lambda_{\ell'}$.

If $V/G$ is cyclic of order prime to $\ell$, with $V\leq T$,
\cite[Lemma 3.7]{KS15} gives a unique block of $V\cap H$ over
$b$ inducing $\bl(\widehat\chi|_V)$, and restriction from its
entire ordinary character set to $\Irr(b)$ is bijective. Thus it
contains exactly one extension of $\psi$. Two extensions satisfying
\eqref{eq:KS-all-subgroups} consequently differ by a line of
$\ell$-power order. For $h\in H$, the character $\eta^h$
also satisfies~\eqref{eq:KS-all-subgroups}, since $T\lhd Y$ and
$\widehat\chi,\psi_0$ are ambient characters. Hence
\begin{equation}\label{eq:canonical-correction}
                     \lambda_{\ell'}^h=\lambda_{\ell'}.
\end{equation}
As $Y=GH$, this is invariance under the whole ambient group.

We next prove that this line kills the entire centralizer. The
restrictions of the two genuine representations to $C$ have the
same scalar character $\omega$. For $c\in C$, put
$V=G\langle c\rangle$ and $I=V\cap H=M\langle c\rangle$.
For $g\in G$ and every integer $j$ one has exact set identities
\[
 \Cl_V(gc^j)=\Cl_G(g)c^j,\qquad
 \Cl_V(gc^j)\cap I=(\Cl_G(g)\cap M)c^j.
\]
They remain true when $\langle c\rangle\cap G$ is nontrivial.
Their ordinary central-character values are the corresponding
base values multiplied by the same unit $\omega(c^j)$. Since
$b^G=B$, their reductions agree. Induction of the covering local
block is defined: its defect contains a conjugate of $D$, and
the chosen centralizer lies in $I$. Therefore
\[
               \bl(\psi_0|_I)^V=\bl(\widehat\chi|_V).
\]
For $c$ of $\ell'$-order, uniqueness in \cite[Lemma 3.7]{KS15}
gives $\lambda(c)=1$. For arbitrary $c$, its commuting primary
parts lie in $C$, and $\lambda_{\ell'}$ also kills the
$\ell$-part. Thus $\lambda_{\ell'}|_C=1$.

The line now defines an $F$-invariant $\ell'$-line on
$T/(GC)\lhd F$. Extend it to $\delta\in\Lin_{\ell'}(F)$
and put $\widehat\psi=\psi_0\delta|_H$. On $T\cap H$ this
is $\eta\lambda_\ell^{-1}$. Tensoring with an $\ell$-power
line preserves every $\ell$-block. Consequently
\begin{equation}\label{eq:corrected-ramification}
 \bl(\widehat\psi|_{V\cap H})^V=\bl(\widehat\chi|_V)
                          \quad(G\leq V\leq T).
\end{equation}
The correction is trivial on $G$ and $C$, so neither the lower
pair nor the full centralizer scalar changes.

Fix $G\leq V\leq Y$,
$I=V\cap H$, $A=V/G$, and any $\xi\in\Irr(A)$. For $x\in V$
write $a=xG$ and choose $h\in I$ above $a$. Put
\[
 L=G\langle h\rangle=G\langle x\rangle,
 \qquad S=\Cl_V(x)\cap hG.
\]
The set $S$ is a union of $L$-classes. Set
\[
 u_x=\omega_{\widehat\chi|_L}(S^+),\qquad
 v_x=\omega_{\widehat\psi|_{L\cap H}}((S\cap I)^+).
\]
These are algebraic integers. If $h\in T$, equation
\eqref{eq:corrected-ramification} gives $u_x^*=v_x^*$. If
$h\notin T$, Dade vanishing in \cite[Lemma 4.2(b)]{Spaeth17Dade}
gives zero for each of these reduced class sums; its local block
induction is defined by the same defect-centralizer containment.
Thus $u_x^*=v_x^*$ in both cases. The full ambient class splits
into fibers over $\Cl_A(a)$; conjugation in $V$ identifies the
global fibers, and conjugation in $I$, which surjects onto $A$,
identifies their local intersections. It follows, in characteristic
zero, that
\begin{align}
 \omega_{(\widehat\chi|_V)\xi}(\Cl_V(x)^+)
   &=u_x\,\omega_\xi(\Cl_A(a)^+),\label{eq:integral-product}\\
 \omega_{(\widehat\psi|_I)\xi}((\Cl_V(x)\cap I)^+)
   &=v_x\,\omega_\xi(\Cl_A(a)^+).\nonumber
\end{align}
All factors are algebraic integers. Reducing these products proves
the block identity for every $\xi$, including $\ell\mid\xi(1)$.
Gallagher's theorem gives
every ordinary upper character, proving the genuine case.

For projective systems use the convention
$P(y)P(y')=\alpha(y,y')P(yy')$. Let $Z_0$ be the finite cyclic
group generated by the values of $\alpha$ and form
\[
 \widehat Y=\{(y,z):y\in Y,z\in Z_0\},\qquad
 (y,z)(y',z')=(yy',zz'\alpha(y,y')).
\]
Embed the base as $G_0=\{(g,1):g\in G\}$ and put
$D_0=\{(d,1):d\in D\}$. The genuine systems are
$\widehat P(y,z)=zP(y)$ and $\widehat Q(h,z)=zQ(h)$.
Direct multiplication shows
\[
 C_{\widehat Y}(G_0)=\pi^{-1}(C),\quad
 C_{\widehat Y}(D_0)=\pi^{-1}(C_Y(D)),\quad
 \widehat Y/(G_0C_{\widehat Y}(G_0))\simeq F.
\]
The genuine argument therefore supplies a correction on the same
$F$, trivial on $Z_0$. If $E$ has factor set $\alpha^{-1}$, then
\[
              \widehat E((v,z)G_0)=z^{-1}E(vG)
\]
is a genuine irreducible coefficient on $\pi^{-1}(V)/G_0$.
Its tensor products with the two corrected genuine systems kill
$Z_0$ and are exactly the inflations of
\eqref{eq:ordinary-coefficients}. The block identity descends by
\cite[Theorem 4.1(i)]{Spaeth17Dade}, or by
\cite[Proposition 2.4(b),(c)]{NS14}, first through the central
$\ell'$-part and then the central $\ell$-part. Definedness
downstairs follows from the original defect-centralizer condition.

Finally suppose the additional hypotheses concerning $G,K,D$ hold.
If $yK$ centralizes $G/K$, the map $g\mapsto g^{-1}g^y$ takes
values in $K\leq Z(G)$ and is a homomorphism. Perfectness makes
it trivial. Thus the full quotient centralizer has inverse image
$C$, and the two systems descend with their common factor set and
their entire scalar condition. Every central $\ell$-subgroup is
contained in $D$, so $DK=D K_{\ell'}$ has unique Sylow
$\ell$-subgroup $D$. Hence
\begin{equation}\label{eq:central-quotient-normalizer}
 \pi^{-1}N_{Y/K}(DK/K)=N_Y(D),\qquad
 C_{Y/K}(DK/K)\leq H/K.
\end{equation}
The quotient blocks have actual common defect $DK/K$, and their
base block induction follows from \cite[Proposition 2.4]{NS14}.
The effective quotient remains $F$. Apply the theorem just proved
on $Y/K$ itself. This constructs the block relation on the exact
central quotient, completing the proof.
\end{proof}

\begin{corollary}[Correction preserving a prescribed normal layer]
\label{cor:anchored-correction}
Keep the genuine-representation hypotheses in the proof of
Theorem~\ref{thm:upgrade}, but do not assume its extension
condition on the effective outer group.  Suppose that
\(GC_Y(G)\leq J\lhd Y\), and that every \(Y/J\)-invariant
\(\ell'\)-line of every normal subgroup of \(Y/J\) extends
to an \(\ell'\)-line of \(Y/J\). In particular this holds
if \(Y/J\) is abelian. Suppose the prescribed extensions
\(\widehat\chi,\psi_0\) satisfy
\[
 \bl(\psi_0|_{V\cap H})^V=\bl(\widehat\chi|_V)
                       \qquad(G\leq V\leq J).
\]
Then a character \(\delta\in\Lin_{\ell'}(Y/J)\) makes
\(\widehat\chi,\psi_0\delta\) give the full relation
\((Y,G,\chi)\ge_b(H,M,\psi)\).  In particular the correction
fixes the specified extension on \(J\cap H\), not only its block.
\end{corollary}
\begin{proof}
Set \(T=Y[B]\) and choose the extension \(\eta\) of the
prescribed \(\psi\) by \cite[Theorem~C(b)(2)]{KS15}, exactly
as in \eqref{eq:KS-all-subgroups}.  Write
\(\eta=(\psi_0|_{T\cap H})\lambda\).  If \(x\) is an
\(\ell'\)-element of \(T\cap J\), the two prescribed block
identities on \(G\langle x\rangle\) and
\cite[Lemma~3.7]{KS15} give \(\lambda(x)=1\).
Taking the commuting primary parts of an arbitrary element of
\(T\cap J\) therefore shows
\(\lambda_{\ell'}|_{T\cap J}=1\).
The resulting \(\ell'\)-line of
\(T/(T\cap J)\simeq TJ/J\) is invariant by
\eqref{eq:canonical-correction}. Since \(TJ/J\) is normal
in \(Y/J\), the assumed extension property gives
\(\delta\in\Lin_{\ell'}(Y/J)\) with this restriction.

On \(T\cap H\), the corrected extension is
\(\eta\lambda_\ell^{-1}\), so
\eqref{eq:corrected-ramification} holds.  Since
\(C_Y(G)\leq J\), its complete centralizer scalar is unchanged.
The Dade vanishing argument and the integral products
\eqref{eq:integral-product} now prove the block identity for
every ordinary upper coefficient.  No division by its degree
is used.  Finally \(\delta|_J=1\), which gives the asserted
preservation of the specified normal layer.
\end{proof}

\subsection{The linear extension hypothesis}

\begin{lemma}\label{lem:outer-lines}
Let $R\lhd F$ and let $\tau\in\Lin(R)$ be $F$-invariant.
It extends linearly to $F$ if and only if
$\tau|_{R\cap F'}=1$. In particular the extension hypothesis of
Theorem~\ref{thm:upgrade} holds when $F$ is abelian, and when
$F$ is a subgroup of $C_r\rtimes A$, where $r$ is prime and
$A$ is abelian. If $F'$ is an $\ell$-group, every
$\ell'$-line of any subgroup extends to an $\ell'$-line of $F$.
\end{lemma}

\begin{proof}
Necessity is immediate. For sufficiency extend the induced line
from $RF'/F'$ to the finite abelian group $F/F'$. Such an
extension is obtained by adjoining a generator at a time and
choosing a root of its prescribed power value. Taking the
$\ell'$-part preserves a prescribed $\ell'$ restriction.
For a nonabelian subgroup $F\leq C_r\rtimes A$ one has
$F'=C_r$, and some element acts nontrivially on $C_r$. If
$R\cap C_r=1$, then $[R,F]=1$; if $C_r\leq R$, then
$[R,F]=C_r$. Thus $R\cap F'=[R,F]$, which every invariant
line kills. The last assertion follows because an $\ell'$-line
kills any $\ell$-subgroup.
\end{proof}

For a perfect central cover of a simple group $S$,
$\Out(G)\hookrightarrow\Out(S)$. Indeed an automorphism
trivial on $S$ differs from the identity by a homomorphism
$G\to Z(G)$, which is trivial. Removing an inner lift proves
the assertion for outer classes. Consequently the effective
quotients in our applications are actual subgroups of $\Out(S)$.
The same statement holds
after the central quotients in Theorem~\ref{thm:upgrade}.

\subsection{A centerless cyclic-outer endpoint}

\begin{proposition}\label{prop:cyclic-outer-endpoint}
Let $G$ be centerless and perfect with cyclic $\Out(G)$. Let $B$
have actual defect $D$, let $N_G(D)\leq M<G$ be
$\Aut(G)_{B,D}$-stable, and let $b\in\Bl(M)$ have the same
actual defect $D$ with $b^G=B$. Every $\Aut(G)_{B,D}$-equivariant bijection
$\Omega:\Irr_0(B)\to\Irr_0(b)$ satisfies the full inductive
block-triple condition.
\end{proposition}

\begin{proof}
For a matched pair $\chi,\psi$ put
$Y=\Aut(G)_\chi$, $H=M N_Y(D)$. Identifying $G$ with $\Inn(G)$,
defect conjugacy gives $Y=GH$, $G\cap H=M$. The stability of
$M$ makes $H$ a group. Equivariance and inner invariance give
$H_\chi=H_\psi=H$. Both quotients by their bases are cyclic,
so the two prescribed ordinary characters extend genuinely. To
construct an extension, for a lift $x$ of a cyclic generator
rescale an intertwiner $T$ so that $T^r=\rho(x^r)$; this keeps
the actual return element.

Let $\Gamma=\Aut(G)_{B,D}$, $X=G\rtimes\Gamma_\chi$ and
$X_M=M\rtimes\Gamma_\chi$. The map
\[
             \varepsilon(g,a)=\operatorname{inn}_g a
\]
surjects onto $Y$, is injective on the base, and satisfies
\[
 \varepsilon^{-1}(H)=X_M\supseteq N_X(D),\qquad
 C_X(G)=\ker\varepsilon
   =\{(m,\operatorname{inn}_{m^{-1}}):m\in N_G(D),\
                  \operatorname{inn}_{m^{-1}}\in\Gamma_\chi\}.
\]
Pulling back the genuine extensions gives common factor set one
and the identity scalar on this whole centralizer, which need
not be central in $X$. Moreover
$X/(GC_X(G))\simeq Y/G$ is cyclic. Apply
Theorem~\ref{thm:upgrade} directly in $X$. Its conclusion includes
all coefficients in $\Irr(K)$ for every $K\leq\Gamma_\chi$;
these groups can be noncyclic because they retain inner
automorphisms. This is exactly~\eqref{eq:strong-iAM}.
\end{proof}

\section{Normal defect-zero sources}\label{sec:normal-sources}

This section gives the local passage from a source normalizer to
the actual defect normalizer. It also fixes the ordinary upper
characters and the central quotients needed when this passage is
composed with a global correspondence.

\begin{theorem}\label{thm:normal-source}
Let $N\leq V$ be normal subgroups of a finite group $A$. Let
$\kappa\in\dz(N)$, put $I=V_\kappa$, and suppose $Q=I/N$
has a normal $\ell$-subgroup $U$ with $C_Q(U)\leq U$.
Then $I$ has a unique block $c_I$ over $\bl(\kappa)$.
Let $c_V$ be its Fong--Reynolds correspondent, assume that $A$
stabilizes $c_V$, and fix an actual defect group $D\leq I$
of these blocks. There is a single $N_A(D)$-equivariant bijection
\[
 \Omega_V:\Irr_0(c_V)\longrightarrow\Irr_0(b_V),
\]
where $b_V$ is the Brauer correspondent in $N_V(D)$, preserving
the characters of $Z(V)$ and satisfying
\begin{equation}\label{eq:source-block-triple}
 (A_\chi,V,\chi)\geb
 (N_A(D)_{\Omega_V(\chi)},N_V(D),\Omega_V(\chi)).
\end{equation}
For every fixed $A$-stable subgroup $C\leq Z(V)$, the map can
be chosen so that the corresponding relation also holds on the
quotient by $K_\chi=\ker\chi\cap C$, with local group
$N_V(D)/K_\chi=N_{V/K_\chi}(DK_\chi/K_\chi)$.
All these relations include every ordinary upper coefficient.
\end{theorem}

\subsection{Invariant sources and their faithful scalar covers}

First suppose $V=I$ and $\kappa$ is $A$-invariant. On the
preimage $W$ of a Sylow $\ell$-subgroup of $A/N$, the unique
block over $\kappa$ has a defect group $E$ with $W=NE$ and
$N\cap E=1$. This follows from covering Brauer pairs for a
defect-zero block and an $\ell$-group quotient. Hence
$N_W(E)=C_N(E)\times E$. The Dade--Glauberman--Nagao
correspondent $\kappa_E\in\dz(C_N(E))$ extends there as
$\kappa_E\otimes1_E$. The extension implication in
\cite[Theorem 5.5]{NS14}, with lower section $N\lhd NE$,
therefore shows that $\kappa$ extends to $W$.

The Clifford obstruction in $H^2(A/N,\C^\times)$ consequently
has $\ell'$-order, by restriction and corestriction. Represent
it by a normalized finite cocycle $\alpha$ with values in a
cyclic group $Z$ of $\ell'$-roots of unity, and form
\[
 \widehat A=A\times_\alpha Z,
 \qquad (a,z)(a',z')=(aa',zz'\alpha(aN,a'N)).
\]
The embedded $N=\{(n,1):n\in N\}$ is normal and disjoint from
$Z$. The associated projective source becomes a genuine
representation $\widehat S(a,z)=zS(a)$ of $\widehat A$.
Its character $\widehat\kappa$ extends $\kappa$ and has
faithful scalar character $\mu$ on $Z$. Put
\[
 \widehat I=\pi^{-1}(I),\quad
 \widehat Q=\widehat I/N,\quad \overline A=\widehat A/N.
\]
The preimage of $U$ in $\widehat Q$ has the form
$Z\times\widehat U$ with unique Sylow $\ell$-subgroup
$\widehat U\lhd\widehat Q$. Since $C_Q(U)=Z(U)$,
\begin{equation}\label{eq:source-centralizer}
 C_{\widehat Q}(\widehat U)=Z\times Z(\widehat U).
\end{equation}
For each $\lambda\in\Irr(Z)$ its central idempotent
$e_\lambda$ is a block of the right side. It is also a block
of $\widehat Q$: every block of $\widehat Q$ has a defect group
containing its normal $\ell$-subgroup $\widehat U$, and hence
has nonzero Brauer image at $\widehat U$. If $e_\lambda$
split into two or more such block idempotents, their nonzero
orthogonal Brauer images would split the primitive idempotent
$e_\lambda$ of $kC_{\widehat Q}(\widehat U)$, a contradiction.
Its Brauer image at any
$P\in\Syl_\ell(\widehat Q)$ is $e_\lambda\ne0$, so it has
full defect. The same argument applies to
$X=N_{\widehat Q}(P)$, using~\eqref{eq:source-centralizer}.

Take a $\widehat A$-stable lattice $L_\kappa$. Since
$\kappa$ has defect zero, $kN e_\kappa$ is the full matrix
algebra on the simple reduction $k\otimes_\cO L_\kappa$,
whose dimension is $\kappa(1)$. Thus the action map
$\cO N e_\kappa\to\End_\cO(L_\kappa)$ is surjective
modulo the maximal ideal of $\cO$, and Nakayama's lemma
makes it surjective over $\cO$. Both sides are free of
rank $\kappa(1)^2$, so it is an isomorphism. The map
\[
 ge_\kappa\longmapsto
 \widehat S(\hat g)\otimes(\hat gN)e_{\mu^{-1}}
\]
is independent of the lift $\hat g$, is multiplicative, and is
an isomorphism on every $N$-coset. It gives the integral algebra isomorphism
\begin{equation}\label{eq:source-algebra}
 \cO I e_\kappa\simeq
 M_{\kappa(1)}(\cO)\otimes_\cO\cO\widehat Q e_{\mu^{-1}}.
\end{equation}
Thus $e_\kappa$ is the unique block $c_I$ over $\kappa$, and
its ordinary characters are the descents of
\begin{equation}\label{eq:source-ordinary}
 \widehat\kappa|_{\widehat I}\Inf(\gamma),
                \qquad\gamma\in\Irr(\widehat Q\mid\mu^{-1}).
\end{equation}

An actual defect $D$ of $c_I$ has $D\cap N=1$.
Extend $\mu^{-1}$ trivially across a Sylow $\ell$-subgroup
of $\widehat Q$. Its induction to $\widehat Q$ has degree
prime to $\ell$, and all its irreducible constituents lie
in the $\mu^{-1}$-slice. At least one constituent has
degree prime to $\ell$. Thus the minimum $\ell$-part of
a degree in this full-defect scalar block is $1$.
The defect/degree formula and
\eqref{eq:source-ordinary} therefore give
\begin{equation}\label{eq:source-actual-defect}
 |D|=|I/N|_\ell,\qquad
 \chi_\gamma\in\Irr_0(c_I)\Longleftrightarrow
                                      \ell\nmid\gamma(1).
\end{equation}
The preimage of $D$ is $Z\times\widehat D$, with
unique Sylow subgroup $\widehat D$, and
$P=\widehat DN/N\in\Syl_\ell(\widehat Q)$.

\subsection{Actual normalizers and the prescribed DGN extension}

Set
\[
 \widehat J=N_{\widehat I}(\widehat D),\quad
 \widehat Y=N_{\widehat A}(\widehat D),\quad
 N_0=C_N(\widehat D),\quad M=N\widehat D.
\]
Uniqueness of $\widehat D$ in its preimage gives
$\widehat J=\pi^{-1}(N_I(D))$ and
$\widehat Y=\pi^{-1}(N_A(D))$. Also
$N_N(\widehat D)=N_0$. The unique block of $M$ over $\kappa$
has actual defect $\widehat D$: its Brauer image is nonzero
there, while every defect intersects $N$ trivially and has order
at most $|M/N|$.

If $xN$ normalizes $P$ in $\overline A$, then $x$ normalizes
$M$ and its unique block. Its two actual defects
$\widehat D^x,\widehat D$ are $M$-conjugate. Correcting $x$
by an element of $N$ makes it normalize $\widehat D$ without
changing its quotient image. Consequently the actual quotient
maps give
\begin{equation}\label{eq:source-normalizers}
 \widehat J/N_0=N_{\widehat Q}(P)=X,\qquad
 \widehat Y/N_0=N_{\overline A}(P).
\end{equation}
Put $A_0=N\widehat Y$. The DGN setting of
\cite[Hypothesis 5.1]{NS14} holds with
$K=N$, $M=N\widehat D$, $G=A_0$, $D_0=1$, $D=\widehat D$,
and $L=N_0$. Let $\varphi\in\dz(N_0)$ be the DGN
correspondent. Apply \cite[Proposition 5.12]{NS14} to the
already prescribed genuine extension $\widehat\kappa|_{A_0}$.
It provides a genuine extension $\widehat\varphi\in\Irr(\widehat Y)$
with the same scalars on $C_{A_0}(M)$ and, for every
$\ell'$-element $h$ with
$\widehat D\in\Syl_\ell(C_M(h))$,
\[
 \widehat\kappa(h)^*=e\widehat\varphi(h)^*,
 \qquad e=[\kappa|_{N_0},\varphi].
\]
The degree congruence in \cite[Theorem 5.2(b)]{NS14} gives
$\ell\nmid e$ and
$\kappa(1)_{\ell'}^*=e^*[N:N_0]_{\ell'}^*\varphi(1)_{\ell'}^*$.
Dividing only by these units yields
\begin{equation}\label{eq:normalized-DGN}
 \left(\frac{|N|_{\ell'}\widehat\kappa(h)}{\kappa(1)_{\ell'}}\right)^*
 =
 \left(\frac{|N_0|_{\ell'}\widehat\varphi(h)}{\varphi(1)_{\ell'}}\right)^*.
\end{equation}
In particular $\widehat\varphi$ has the same faithful scalar
$\mu$ on $Z$.

Using~\eqref{eq:source-normalizers} and $\widehat\varphi$, the
same integral untwisting gives
\[
 \cO N_I(D)e_\varphi\simeq
 M_{\varphi(1)}(\cO)\otimes\cO X e_{\mu^{-1}}.
\]
There is therefore one local block $b_0$ over $\varphi$.
Its defect order is $|X|_\ell=|D|$. Since $D\lhd N_I(D)$,
the group $D$ is an actual defect of $b_0$. Its height-zero
characters are exactly the descents of
$\widehat\varphi\Inf(\delta)$ for
$\delta\in\Irr_{\ell'}(X\mid\mu^{-1})$. The next argument
identifies $b_0$ as the Brauer correspondent.

\subsection{Block compatibility}

Theorem B of~\cite{CS26}, applied to the finite group
$\widehat Q$ and $P\in\Syl_\ell(\widehat Q)$, gives one
$\Aut(\widehat Q)_P$-equivariant bijection
\[
 f:\Irr_{\ell'}(\widehat Q)\longrightarrow\Irr_{\ell'}(X)
\]
with central character-triple systems. For $z\in Z$, the
two scalar matrices in those systems have scalars
$\gamma(z)/\gamma(1)$ and $f(\gamma)(z)/f(\gamma)(1)$.
Their equality shows that $f$ preserves the $\mu^{-1}$-slice.
For a fixed $\gamma$ put
\[
 Y_\gamma=N_{\overline A}(P)_\gamma,
 \qquad
 \Gamma_0=\varepsilon(Y_\gamma),
 \quad
 \varepsilon:\overline A_\gamma\longrightarrow
                 \Aut(\widehat Q).
\]
Sylow conjugacy gives
$\overline A_\gamma=\widehat QY_\gamma$.
Restrict the systems to
$\widehat Q\rtimes\Gamma_0$ and $X\rtimes\Gamma_0$.
Their global action image is
$\Inn(\widehat Q)\Gamma_0=\varepsilon(\overline A_\gamma)$,
and their local action image is $\Inn(X)\Gamma_0$.
Moreover,
\[
 \varepsilon^{-1}(\Inn(X)\Gamma_0)=Y_\gamma.
\]
Indeed, an element in the left side has the same action
as some $xy$ with $x\in X$ and $y\in Y_\gamma$; their
quotient belongs to $C_{\overline A}(\widehat Q)$, which
normalizes $P$. The reverse inclusion is immediate.
Theorem~2.8 of~\cite{CS26} therefore gives common-factor
associated representations $R_\gamma,R_{f(\gamma)}$
on these actual quotient inertias.
Let $S_\varphi$ afford the genuine character $\widehat\varphi$
on $\widehat Y$, and put
$\widehat\chi=\widehat\kappa|_{\widehat I}\Inf(\gamma)$.
Tensor the associated representations with these genuine source systems:
\begin{equation}\label{eq:source-tensor}
 T(\hat a)=\widehat S(\hat a)\otimes R_\gamma(\hat aN),
 \qquad
 T'(\hat y)=S_\varphi(\hat y)\otimes R_{f(\gamma)}(\hat yN_0).
\end{equation}
They have the same factor set and full centralizer scalars,
because $C_{\widehat A}(\widehat I)\leq C_{A_0}(M)$.

The remaining block condition is the normalized trace test of
\cite[Theorem 4.4]{NS14}, for every $\ell'$-element
$h\in\widehat Y$ in the matched inertia such that
\begin{equation}\label{eq:source-trace-test}
                   \widehat D\in\Syl_\ell(C_{\widehat I}(h)).
\end{equation}
We must compare
$\bigl(|\widehat I|_{\ell'}\tr T(h)/\widehat\chi(1)_{\ell'}\bigr)^*$
and its local counterpart.

An automorphism $\alpha$ of $Q$ fixing $U$ pointwise has
$g^{-1}\alpha(g)\in C_Q(U)=Z(U)$. Put
$f_\alpha(g)=g^{-1}\alpha(g)$. Since $\alpha$ fixes $Z(U)$
pointwise, $f_{\alpha\beta}(g)=f_\alpha(g)f_\beta(g)$.
Thus $\alpha\mapsto f_\alpha$ embeds this automorphism
group into the finite abelian $\ell$-group
$\prod_{g\in Q}Z(U)$, with componentwise multiplication.
The $\ell'$-automorphism induced by $h$ fixes the
Sylow image of $\widehat D$, hence $U$, and is therefore
trivial. Its action on $\widehat Q$ is of the form
\[
 \tau_h(g)=g^{-1}g^{hN}\in Z,
\]
a homomorphism trivial on $ZP$.

If $\tau_h\ne1$, faithfulness of $\mu$ and the intertwining
identity imply $\tr R_\gamma(hN)=0$: conjugating this matrix
by a suitable lower matrix multiplies it by a nontrivial
$\mu^{-1}$-value. The same is true locally. Indeed
$K_h=\ker\tau_h\lhd\widehat Q$ contains $P$, so the
Frattini argument gives $\widehat Q=K_hX$ and
$\tau_h(X)=\tau_h(\widehat Q)$. Thus both tensor traces
vanish in characteristic zero.

If $\tau_h=1$, the two central-triple quotient matrices are
the same scalar $s_h$. Their degrees cancel in the normalized
traces because the lower coefficients have $\ell'$-degree.
The remaining expressions are
\[
 |\widehat Q|_{\ell'}s_h
       \frac{|N|_{\ell'}\widehat\kappa(h)}{\kappa(1)_{\ell'}},
 \qquad
 |X|_{\ell'}s_h
       \frac{|N_0|_{\ell'}\widehat\varphi(h)}{\varphi(1)_{\ell'}}.
\]
Equation~\eqref{eq:source-trace-test} permits the use of
\eqref{eq:normalized-DGN}, and
$[\widehat Q:X]\equiv1\pmod\ell$ is the number of Sylow
$\ell$-subgroups. This proves the trace test. The conclusion
of \cite[Theorem 4.4]{NS14} is the full block relation, with
every ordinary upper inverse-factor coefficient, without a
restriction on its degree.

We descend through the faithful source cover directly. If
$a\in C_A(I)$, a lift $\hat a$ centralizes the embedded $N$.
Its source matrix is scalar. For $g\in\widehat I$ the
commutator $[g,\hat a]$ lies in $Z$ and has trivial source
matrix, so faithfulness gives $[g,\hat a]=1$. Hence
\[
            \pi^{-1}(C_A(I))=C_{\widehat A}(\widehat I).
\]
The tensor systems kill $Z$ and descend with all centralizer
scalars. A downstairs $\ell'$-test element centralizing $D$
lifts to an $\ell'$-element centralizing the unique
$\widehat D$. No larger $\ell$-subgroup can centralize the
lift, since it would inject into the downstairs centralizer.
The two normalized order factors upstairs are both multiplied
by the unit $|Z|$. Thus the same trace test holds downstairs.
In particular $b_0^I=c_I$, and the actual common defect $D$
identifies $b_0$ as the Brauer correspondent. This proves the
invariant-source case, with a single equivariant map since
the source extensions and $f$ were fixed on the whole ambient.

\subsection{Moving sources and all upper inductions}

Return to general $V$. Apply the invariant-source construction
once in $A_\kappa$, where $N,I$ are normal. Put
$Y=N_A(D)$, $M_V=N_V(D)$, $J_I=N_I(D)$,
$Y_\kappa=N_{A_\kappa}(D)$ and $N_0=C_N(D)$.
If $\varphi$ is the $D$-DGN correspondent of $\kappa$, then
\begin{equation}\label{eq:moving-inertias}
                  Y_\varphi=Y_\kappa,
                  \qquad (M_V)_\varphi=J_I.
\end{equation}
For if $\varphi^y=\varphi$, the unique blocks of $ND$ over
$\kappa^y$ and $\kappa$ have the same Brauer correspondent
in $N_0\times D$. They are equal by Brauer's first main
theorem. Their covered $D$-invariant defect-zero blocks of
$N$ are then equal, and their unique ordinary characters give
$\kappa^y=\kappa$. The converse is naturality of DGN.

Also $Y=Y_\kappa M_V$. To see this, for $y\in Y$ first
choose $v\in V$ with $\kappa^y=\kappa^v$. The source
blocks have actual defects $D$ and $D^v$. Correct $v$ inside
its source inertia so that $vi\in N_V(D)$ while
$\kappa^{vi}=\kappa^y$. This proves the product assertion
with an actual defect correction.

Let $\Omega_I$ be the invariant-source map and define
\begin{equation}\label{eq:moving-map}
 \Omega_V(\Ind_I^V\tau)
       =\Ind_{J_I}^{M_V}\Omega_I(\tau).
\end{equation}
Both inductions are Fong--Reynolds bijections, by
\eqref{eq:moving-inertias}, and preserve the actual defect $D$.
Their local block induces $c_V$ by transitivity, hence is
the required $b_V$. Equivariance under $Y_\kappa$ and inner
invariance under $M_V$ give equivariance under $Y$.

Fix $\chi=\Ind_I^V\tau$ and put
$G_1=(A_\chi)_\kappa$, $H=N_{A_\chi}(D)$,
$H_1=H\cap G_1$. Then $A_\chi=VG_1=VH$ and
$H=M_VH_1$. For every $V\leq L\leq A_\chi$, ordinary
Clifford theory gives the two full-domain bijections
\[
 \Irr(L\cap G_1\mid\tau)\xrightarrow{\Ind}
        \Irr(L\mid\chi),\qquad
 \Irr(L\cap H_1\mid\Omega_I(\tau))\xrightarrow{\Ind}
        \Irr(L\cap H\mid\Omega_V(\chi)).
\]
All lower heights are preserved; $N_V(D)=M_V$ is the actual
local group. These are exactly the hypotheses of
\cite[Theorem 3.14]{NS14}, which proves
\eqref{eq:source-block-triple} for every ordinary upper
character. Its central part preserves $Z(V)$.

\subsection{Constructing the strong map on the quotient first}

We record the quotient argument, since a central kernel need
not lie in the source group $N$. A group $Q$ with
$C_Q(O_\ell(Q))\leq O_\ell(Q)$ retains this property after
quotienting by $W\leq Z(Q)$. Indeed $Z(Q)$ is an
$\ell$-group. With $R=O_\ell(Q)$, the preimage $L$ of
$C_{Q/W}(R/W)$ acts trivially on $R/W$ and fixes $W$.
Its action embeds, modulo $C_Q(R)$, into
$\Hom(R/W,W)$ by $rW\mapsto r^{-1}r^x$. Thus $L$ is a
normal $\ell$-group and lies in $R$.

Now let $C\leq Z(V)$ be $A$-stable and
$K=\ker\chi\cap C$. The image of $C$ in $Q=I/N$ is
central and hence an $\ell$-group, so $C_{\ell'}\leq N$.
The defect-zero block of $N$ implies $O_\ell(N)=1$.
Consequently
\[
 K\cap N=K_{\ell'},\qquad K_\ell\leq O_\ell(V)\leq D,
 \qquad K\cap N\leq\ker\kappa.
\]
Thus $\kappa$ descends to a defect-zero character of
$\bar N=NK/K$, its inertia is $I/K$, and its quotient is
$Q/(NK/N)$, to which the preceding paragraph applies.
The actual quotient block has defect $\bar D=DK/K$ and
the heights are unchanged. Since
$DK=D\times K_{\ell'}$, one has, for every relevant ambient
$B$ stabilizing $K$,
\begin{equation}\label{eq:source-quotient-normalizer}
                 N_{B/K}(DK/K)=N_B(D)/K.
\end{equation}
The quotient of the local block is the Brauer correspondent:
its defect is $\bar D$ and its block induction follows from
\cite[Propositions 2.4--2.5]{NS14} and
\eqref{eq:source-quotient-normalizer}.

For one representative of every $N_A(D)$-orbit of possible
$K$, run the already proved theorem in $A_K/K$. Restrict its
map to characters faithful on $C/K$, and inflate. These are
exactly the characters whose central kernel on $C$ is $K$.
Transport by $N_A(D)$. Equivariance under the stabilizer
makes this independent of the transporter, and the distinct
kernels give disjoint sets. The resulting single map has the
required quotient relation for each matched pair. Inflation
by \cite[Lemma 3.12]{NS14} gives the upstairs relation as
well. This proves Theorem~\ref{thm:normal-source}.

\subsection{Composition with a global correspondence}

Apply Theorem~\ref{thm:normal-source} once in $V\rtimes\Gamma$,
where $\Gamma\leq\Aut(V)$ preserves the normal source group,
the block and $D$. In toral applications this preservation
follows from the intrinsic description of the torus as the
centralizer of a characteristic subgroup of $D$. A witness
ambient $B$ with the same actual action is treated by the
block Butterfly theorem: if $\varepsilon:B\to\Aut(V)$
is its action map, defect conjugacy gives
\[
 \varepsilon(B)=\Inn(V)\varepsilon(N_B(D)),\qquad
 \varepsilon^{-1}(\varepsilon(N_B(D)))=N_B(D).
\]
The second equality holds because the indicated automorphisms
preserve the actual subgroup $D$.

Suppose a global construction reaches a subgroup $V$ containing
$N_G(D)$ and gives a block relation with ambient
$H=VN_A(D)$. The theorem then reaches $N_V(D)=N_G(D)$ in
that same ambient. Transitivity composes the two block
relations. For a strong global relation, perform this
composition on its exact central quotient first, using
\eqref{eq:source-quotient-normalizer}, and inflate only afterwards.

\section{Ordinary Jordan parameters and actual relative groups}
\label{sec:reductive-tools}

Let $\bG$ be connected reductive, let $F$ be a Frobenius
map defining an $\F_q$-structure, and write $G=\bG^F$.
Here $q$ is a power of the defining prime $p$, and the
block prime is $\ell\ne p$. A star denotes a fixed dual
root datum, including its Frobenius. For a semisimple element
$s\in\bG^{*F^*}$, $\cE(G,s)$ denotes the rational Lusztig
series and
\[
 \cE_\ell(G,s)=\bigcup_{t\in C_{\bG^*}(s)^{F^*}_{\ell}}
                                      \cE(G,st)
 \qquad(s\text{ of }\ell'\text{-order}).
\]
The union is over rational conjugacy classes of $\ell$-elements.
An $e$-split Levi is the centralizer of an $F$-stable
$\Phi_e$-torus; in the applications $e$ is the order of $q$
modulo the odd prime $\ell$. All dualities, rational conjugations
and Jordan maps below are fixed together.

\subsection{The ordinary inverse required in a block construction}

A block construction in a semisimple $s$-series uses the following
three different statements. A block theorem identifies the block
attached to a marked $e$-cuspidal pair. An ordinary Jordan theorem
then identifies its intersection with each $\cE(G,st)$. Finally
unipotent $e$-Harish--Chandra theory labels that intersection by
ordinary characters of the marked relative group.

We use the individual-block intersection assertion and its inverse
in \cite[Proposition 2.3.6]{Enguehard13}, with its stated
hypotheses on the prime and the actual isogeny type. For the
exceptional bad-prime series, the source arrows are the
individual-block arrows in \cite{KM13,KM15,KM25}. The exceptional
cases in which two source blocks share a union of parameters are
separated in the family proofs below. For unipotent ordinary
$e$-series we use \cite[Theorem 3.4]{Rossi25}. Its statement
applies to connected reductive groups in nondefining
characteristic, including the exceptional types.

More explicitly, an inverse starts with an arbitrary
$\chi\in\Irr_0(B)$, determines its rational semisimple
parameter $st$, recovers its marked unipotent source
$(\bM^*,\kappa)$ in $C_{\bG^*}(s)$, and then recovers an
ordinary coefficient $\eta$ in the actual $t$-stabilizer of
the marked relative group. The height formula must be applied
at this stage. In particular, an upper character in a regular
embedding may have positive height while its natural-group
constituents have height zero. Each family proof records these
cases. The map to a local group is defined only after this
inverse, its block membership, and its equivariance have been
established.

\subsection{Relative normalizers and Jordan parameters}

\begin{lemma}\label{lem:dual-normalizers}
Let $\bX$ have connected centre, let $\bL$ be an $F$-stable
$e$-split Levi, and fix dual data. Let
$X=\bX^F$ and $L=\bL^F$. Let
$s\in\bL^{*F^*}$ be semisimple, take
$\lambda\in\cE(L,s)$, and put
\[
 \bM^*=C_{\bL^*}(s),\qquad
 M^*=(\bM^*)^{F^*},\qquad
 \kappa=J_{L,s}(\lambda).
\]
Use the Jordan maps characterized in~\cite{SFTV25}. Suppose
\begin{equation}\label{eq:actual-e-centre}
             \bL^*=C_{\bX^*}(Z^\circ(\bM^*)_{\Phi_e}).
\end{equation}
Then, with a fixed opposite convention if necessary, there is
an isomorphism of the actual finite groups
\begin{equation}\label{eq:actual-dual-relative}
 \frac{N_{X}(\bL,\lambda)}{L}
 \simeq
 \frac{N_{C_{\bX^*}(s)^{F^*}}(\bM^*,\kappa)}{M^*}.
\end{equation}
It commutes with every pair of dual field or diagram isotypies
preserving the data. If $s$ has $\ell'$-order and
$t\in Z(\bL^*)^{F^*}$ has $\ell$-power order, the ordinary
inertia of $\lambda\theta_t$ corresponds under this map to
the $t$-stabilizer on the right, where $\theta_t$ is the
ordinary line dual to $t$.
\end{lemma}

\begin{proof}
The connected-centre hypothesis passes to $\bL$. To see
this, let $\mathsf X$ be the character lattice of a maximal
torus and choose simple roots for which $\bL$ is standard.
Connectedness of $Z(\bX)$ says that the torsion subgroup
of $\mathsf X/\Z\Phi(\bX)$ has $p$-power order.
The Levi simple roots form a subset of the ambient simple
roots, so $\Z\Phi(\bX)/\Z\Phi(\bL)$ is free abelian.
In the exact sequence
\[
 0\longrightarrow\Z\Phi(\bX)/\Z\Phi(\bL)
 \longrightarrow\mathsf X/\Z\Phi(\bL)
 \longrightarrow\mathsf X/\Z\Phi(\bX)
 \longrightarrow0,
\]
the torsion subgroup of the middle term therefore injects
into the torsion subgroup of the last term. It too has
$p$-power order, proving that $Z(\bL)$ is connected.
For each dual group the simply connected covering kernel
of the derived group consequently has $p$-power order.
It has trivial geometric points, so the covering is
bijective on geometric points. The connectedness theorem
for semisimple centralizers in simply connected derived
groups therefore gives connected semisimple centralizers
in the dual groups used here.

Relative algebraic normalizers on the two dual root data are
identified by their Weyl actions. This identification commutes
with Frobenius and the specified isotypies. Connected Lang on
$\bL$ and $\bL^*$ identifies their fixed relative quotients
with the quotients of their actual finite normalizers. Thus an
actual coset $nL$ has a rational dual coset $n^*L^*$.

If $n$ fixes $\lambda$, disjointness of rational Lusztig series
provides $h\in L^*$ such that $c=n^*h$ centralizes $s$.
The isotypy equivariance of the fixed Jordan map,
\cite[Theorem 6.2]{SFTV25}, says exactly that $c$ fixes the
mark $\kappa$. It normalizes $C_{\bL^*}(s)=\bM^*$.
The ambiguity in $h$ is an element of $M^*$, so $cM^*$
is well defined. Composing two rational normalizers composes
their dual cosets and correcting conjugations; the remaining
correction lies in $M^*$. This proves that the map is a
homomorphism. If $c\in M^*$, then $n^*\in L^*$ and
$n\in L$, proving injectivity.

Conversely an element $c$ in the right numerator preserves
$Z^\circ(\bM^*)_{\Phi_e}$, hence normalizes $\bL^*$ by
\eqref{eq:actual-e-centre}. Take its rational dual coset
$nL$. The Jordan images of $\lambda^n$ and $\lambda$ agree
by the same isotypy theorem. Injectivity of $J_{L,s}$ gives
$\lambda^n=\lambda$. This proves surjectivity. Transporting
the correcting $h$ proves equivariance, since its ambiguity
remains exactly $M^*$.

The central-twist property of this Jordan map gives
\[
 C_{\bL^*}(st)=\bM^*,\qquad
 J_{L,st}(\lambda\theta_t)=\kappa.
\]
The coprime orders of $s,t$ give
$C_{\bX^*}(st)=C_{\bX^*}(s)\cap C_{\bX^*}(t)$.
Repeating the preceding construction for $st$ identifies
its marked relative group with
\[
 \frac{N_{C_{\bX^*}(s)^{F^*}\cap C_{\bX^*}(t)^{F^*}}
                    (\bM^*,\kappa)}{M^*},
\]
which is precisely the $t$-stabilizer in
\eqref{eq:actual-dual-relative}. This works for every
$\ell$-power order of $t$.
\end{proof}

The lemma also verifies that $\bM^*$ is $e$-split in
$C_{\bX^*}(st)$: centralizing its source $e$-torus in
$\bX^*$ gives $\bL^*$, and intersecting with $C(st)$ gives
$\bM^*$. Thus \cite[Theorem 3.4]{Rossi25} labels the
complete unipotent ordinary series by $\Irr(W_{s,t})$,
with $W_{s,t}$ the actual group in the proof. A source
extension on its full semilinear stabilizer makes the
coefficient actions equivariant. The family proofs supply
this extension and the block membership. The argument
applies for every $q\geq2$.

\subsection{Three ordinary extension constructions}

We record the elementary operator constructions repeatedly
used below. Let $\rho$ be an irreducible representation of
a normal subgroup $N$ and suppose $I/N$ is cyclic, generated
by $aN$ of order $m$. If $a^m=h\in N$, an intertwiner $A$
for $a$ has $A^m=c\rho(h)$ for a scalar $c$. Rescaling
$A$ by an $m$th root of $c^{-1}$ gives an extension to the
actual group $I$. This retains the return $h$.

If equal marked factors are permuted, use the permutation
of tensor factors. For associated systems with
factor sets $\alpha_i$, the resulting factor set is
\begin{equation}\label{eq:tensor-factor-set}
 \alpha((x_i)\sigma,(y_i)\tau)
       =\prod_i\alpha_i(x_i,y_{\sigma^{-1}(i)}).
\end{equation}
Matching local systems give exactly the same factor. A
central product is formed only on the matching scalar slice
of its actual kernel. Both operations preserve all ordinary
inverse-factor coefficients.

Finally suppose a canonical virtual representation is a
signed sum of induced modules whose defining ordinary
linear characters are fixed by a pinned automorphism group.
Those induced modules have actual semidirect-product actions.
For an invariant constituent of virtual multiplicity one,
let $\alpha$ be its Clifford obstruction and let the
multiplicity spaces have dimensions $m_i$ and signs
$\epsilon_i$. Each multiplicity space is projective with
factor $\alpha^{-1}$. Taking determinants gives a coboundary
for $\alpha^{m_i}$, and
$\sum_i\epsilon_i m_i=1$ gives a coboundary for $\alpha$.
Thus the constituent extends. When a central lift occurs in
a return relation, retain its scalar in every module before
taking determinants; this fixes that same scalar in the
extension. The family proofs specify the actual inducing
characters and the multiplicity-one input when using this
argument, including the disconnected orthogonal and half-spin
cases.

All extensions in this section are ordinary extensions over
$\K$. The integral block comparison is supplied by Theorem~\ref{thm:upgrade},
Theorem~\ref{thm:normal-source}, or the next section.

\section{Rational Levi groups and ordinary Jordan transfer}
\label{sec:rational-levis}

\subsection{The finite assembly theorem}

\begin{theorem}\label{thm:levi-assembly}
Let $\bL$ be an $F$-stable Levi of a simply connected
semisimple group, put $L=\bL^F$ and
$H=[\bL,\bL]^F$, and let $c\in\Bl(L)$ have actual defect
$D$. Let $X$ be a finite ambient group normalizing $L$,
whose action is induced by regular conjugations, algebraic
isotypies, field automorphisms and diagram automorphisms
preserving $\bL,c$ and the algebraic derived subgroup.
For every natural Frobenius factor block of $H$ covered by
$c$, assume a height-zero bijection to its actual defect
normalizer, equivariant for the induced algebraic action,
preserving its whole centre and having full
ordinary block-triple systems in the induced algebraic
automorphism action. Central-defect factors use the identity.
Then there is a single $N_X(D)$-equivariant bijection
\[
 \phi_c:\Irr_0(c)\longrightarrow\Irr_0(c_D),
 \qquad c_D\in\Bl(N_L(D)),
\]
where $c_D$ is the Brauer correspondent. It has full ordinary
block-triple systems in the actual ambient and preserves
all central scalars. It also supplies all ordinary regular
fibres, covariance under every quotient line, genuine
extension transfer, and the block equality at each specified
regular Clifford inertia.
\end{theorem}

\begin{proof}
The quotient $L/H$ is the full finite group of the connected
quotient torus, hence is abelian. It includes the rational
central-isogeny cosets. If $F$ permutes simple derived
components in a cycle of length $e$, projection to one
component identifies its fixed points with the natural
group for $F^e$. Retain that extension field and its actual
diagram return.

Choose a covered $H$-block $c_0$ whose Fong--Reynolds block
$c_1$ in $J=L_{c_0}$ has defect $D$; this is
\cite[Proposition 2.5(f)]{NS14}. Then $D_0=D\cap H$ is
a defect of $c_0$. Decompose $c_0$ and $D_0$ into their
actual factor blocks and factor defects. Inflate any strong
factor systems from their specified central quotients by
\cite[Lemma 3.12]{NS14} before inserting the natural group
in $\bL$.

Choose systems on representatives of the actual factor
orbits and transport them. For a fixed product character,
choose the constituent representatives so that constituents
in the same factor-automorphism orbit are equal.
Its stabilizer in the product action is then a product of
wreath products of factor stabilizers with symmetric groups
permuting equal constituents. Tensor the factor matrices
and use the permutation matrices of
\eqref{eq:tensor-factor-set}. By
\cite[Proposition 2.18, Theorems 2.21 and 4.6]{Spaeth18Reduction},
these systems give the full ordinary block relation.
Restrict them to the actual algebraic action.
Put $X_0=X_{c_0}$ and $M_0=N_H(D_0)$, and let $e_0$
be the Brauer correspondent of $c_0$ in $M_0$.
For $\vartheta\in\Irr_0(c_0)$ set
\[
 Y_\vartheta=N_{X_0}(D_0)_\vartheta,
 \qquad
 \Gamma_\vartheta=\varepsilon(Y_\vartheta),
 \quad
 \varepsilon:X_{0,\vartheta}\longrightarrow\Aut(H).
\]
Defect conjugacy gives $X_{0,\vartheta}=HY_\vartheta$.
Since $C_{X_0}(H)$ centralizes $D_0$,
\[
 \varepsilon^{-1}(\Inn(M_0)\Gamma_\vartheta)
       =Y_\vartheta.
\]
To check this equality, choose an element of
$M_0Y_\vartheta$ inducing any prescribed action in
$\Inn(M_0)\Gamma_\vartheta$; every other lift differs
from it by an element of $C_{X_0}(H)$.
The block Butterfly theorem thus yields the factor map
to $M_0$ in $X_0$ and retains the entire centralizer,
including the regular torus scalars.

Defect conjugacy gives $X_0=H N_{X_0}(D_0)$. Let $C_1$
be the unique block of $V_1=N_J(D_0)$ of defect $D$
inducing $c_1$. It exists since $N_J(D)\leq V_1$.
Apply \cite[Proposition 1.12]{Ruh22JD} with
\[
 N=H,\quad \mathcal H=N_{X_0}(D_0),\quad M=M_0,
 \quad J=L_{c_0},\quad e=c_0,\quad E=e_0,
 \quad c=c_1,\quad C=C_1.
\]
The resulting map on $c_1$ has target $C_1$ and its full
ordinary upper-block relation. If $c_0$ moves, Brauer
injectivity at $D_0$ identifies the inertia of its local
block in $V=N_L(D_0)$ with $V_1$. Induce on both sides.
At every upper subgroup these are the ordinary Clifford
bijections: a global transporter of $c_0$ is corrected
inside its block inertia by a defect conjugator to preserve
$D_0$. Thus both quotient-surjection hypotheses of
\cite[Theorem 3.14]{NS14} hold. The common defect is $D$,
so the lower height differences vanish. We have a single
equivariant map
\begin{equation}\label{eq:levi-first-map}
 \phi_1:\Irr_0(c)\longrightarrow\Irr_0(C),
 \quad C\in\Bl(V),\quad C^L=c,\quad D\in\operatorname{Def}(C).
\end{equation}

It remains to pass from $V=N_L(D_0)$ to $N_L(D)$. The
argument must allow an $\ell$-part in $L/H$.
For $\psi\in\Irr_0(C)$, choose a linear constituent
$\nu\in\Irr(D_0)$ whose Clifford correspondent $\tau$ in
$R=V_\nu$ has a block $C_R$ of actual defect $D$.
Existence and conjugacy of valid choices under $N_V(D)$ are
\cite[Proposition 2.5(a),(f)]{NS14}. Put
\[
 B_0=R\cap H,\qquad
 K/B_0=(R/B_0)_{\ell'},\qquad Z=\ker\nu.
\]
Put $U=(N_X(D_0))_{\nu,C_R}$. Then $R\lhd U$ and
$Z\lhd U$. The abelian quotient makes $K\lhd U$,
$R/K$ is an $\ell$-group, and $D\cap K=D_0$.
Work modulo $Z$ first. Bars denote these quotients.
Faithfulness of $\bar\nu$ makes $\bar D_0$ central in
$\bar R$. Retain the specified block
$\bar C=\bl(\bar\tau)$, of actual defect $\bar D=D/Z$.
Here $Z$ need not be central in $R$: the defect assertion is
\cite[Proposition 2.5(c)]{NS14}, applied with its normal subgroup
$Z$, its extending character $1_R$, and its height-zero
product $\tau$.
Retain the preimage of $(U/Z)_{\bar C}$ as the quotient-block
inertia. It contains the character inertia, and can depend
on the specified block $\bar C$ dominated by $C_R$.
Every upper character above $\tau$ kills $Z$ and therefore
descends to the quotient.

In the specified block $\bar C$, choose a covered
$\bar K$-block $a$ whose Fong--Reynolds block $C_a$
in $R_a=(\bar R)_a$ has the actual defect group
$\bar D$. Let $\tau_a\in\Irr(C_a)$ be the
Fong--Reynolds correspondent of $\bar\tau$, and choose
$\bar\kappa$ as an irreducible constituent of
$\tau_a|_{\bar K}$. Proposition~2.5(a),(e)
of~\cite{NS14} gives height zero for both $\tau_a$
and $\bar\kappa$.

The block $a$ has central defect
$\bar D_0$, $R_a/\bar K$ is an $\ell$-group, and the
Fong--Reynolds block is its unique covering block. Therefore
\cite[Hypothesis 5.1]{NS14} gives
\begin{equation}\label{eq:levi-central-defect}
            R_a=\bar K\bar D,
             \qquad\bar K\cap\bar D=\bar D_0.
\end{equation}
Clifford theory writes
\[
 \tau_a(1)=[R_a:(R_a)_{\bar\kappa}]\,
             m\,\bar\kappa(1),
\]
where $m$ is the degree of an irreducible projective
representation of $(R_a)_{\bar\kappa}/\bar K$.
The orbit index is an $\ell$-power. The same is true
of $m$: the factor-set class is annihilated by the order
of this $\ell$-group, so it has a representative realized
by a finite central $\ell$-extension. Both height-zero degrees have
$\ell$-part $|\bar K:\bar D_0|_\ell$, so the orbit
index and $m$ are both one. Thus $\bar\kappa$ is
$R_a$-invariant and $\tau_a$ genuinely extends it.
Write $\bar U=(U/Z)_{\bar C}$. In the actual inertia
$\bar U_{a,\bar\kappa}$, the subgroups $\bar K$
and $R_a$ are normal and $\bar\kappa$ is invariant.
Apply \cite[Theorem 5.13]{NS14} with
\[
 (G,K,M,D_0,D)=
 (\bar U_{a,\bar\kappa},\bar K,R_a,
                         \bar D_0,\bar D).
\]
It gives the central-defect DGN bijection
\begin{equation}\label{eq:levi-DGN}
 \Irr_0(R_a\mid\bar\kappa)\longrightarrow
 \Irr_0(N_{R_a}(\bar D)\mid\bar\kappa^{\bar D})
\end{equation}
with its full ordinary block relation. Its prescribed
extension is the one in \cite[Proposition 5.12]{NS14};
the whole centralizer scalar is retained.

The inertia of the DGN block $a^{\bar D}$ in
$N_{\bar R}(\bar D)$ is precisely $N_{R_a}(\bar D)$.
Indeed, if $a$ and $a^x$ have the same local block, their
unique covers in $\bar K\bar D$ have the same Brauer
correspondent at $\bar D$. Brauer's first main theorem
makes the covers equal and then $a=a^x$. Naturality proves
the converse. The character version follows from the
natural bijection in \cite[Theorem 5.2]{NS14}. Thus the
source-block inertia and the source-character inertia both
match, inside the previously specified quotient-block inertia.

Induce~\eqref{eq:levi-DGN} through these inertias.
Clifford uniqueness gives the global surjection, and
Proposition 2.5(f), followed by a defect-conjugacy correction,
gives the local surjection at every upper subgroup. Theorem
3.14 of~\cite{NS14} gives the full ordinary relation on
$\bar C$. Since $Z\leq D$, the normalizers satisfy
\[
             N_{R/Z}(D/Z)=N_R(D)/Z.
\]
Inflate a resulting local character to $\eta\in\Irr(N_R(D))$.
Proposition 2.4(a) of~\cite{NS14} gives
$\bl(\eta)^R=C_R$. A defect of $\bl(\eta)$ contains the
normal $\ell$-subgroup $D$, and block induction places it
inside a conjugate of a defect of $C_R$, whose order is
$|D|$. Its defect is therefore exactly $D$. This identifies
the actual Brauer block, proves height zero, and supplies
the common-defect hypothesis for inflation of the relation
by \cite[Lemma 3.12]{NS14}.

Take the disjoint union over the dominated quotient blocks.
For the inverse retain a local character's quotient block,
take its inverse Brauer block, and invert the DGN and
Clifford maps. Brauer uniqueness and the same defect
calculation put its inflation in $C_R$. Choose representatives
of the data $(\nu,\bar C,a,\bar\kappa)$ under the full
normalizer ambient once, construct on their stabilizers,
and transport. Write $\psi_\nu$ for the Clifford correspondent
of $\psi$ over $\nu$ in $V_\nu$. For a representative
$\nu_i$, let $\Theta_i$ be the disjoint union of the specified
quotient-block maps, inflated to $N_{V_{\nu_i}}(D)$. If $h$
carries a valid $\nu$ to $\nu_i$, the final formula is
\[
 \Omega(\psi)=
 \left(\Ind_{N_{V_{\nu_i}}(D)}^{N_V(D)}
       \Theta_i((\psi_\nu)^h)\right)^{h^{-1}}.
\]
Two valid choices are $N_V(D)$-conjugate; equivariance on
the representative's stabilizer and inner invariance after
induction make this independent of the choice. The same
calculation proves full ambient equivariance. A second
application of Theorem 3.14 handles the $\nu$-induction at
every upper subgroup. Since
$N_V(D)=N_L(D)$, composition with
\eqref{eq:levi-first-map} proves the asserted lower map
and block relation.

Finally let $\widetilde L$ be the actual regular overgroup,
$M=N_L(D)$, and $\widetilde M=N_{\widetilde L}(D)$.
For a matched pair $\theta,\theta'$, actual stabilizer
equality and defect conjugacy give
\[
 I=\widetilde L_\theta=LJ,\qquad
 J=\widetilde M_{\theta'},\qquad I/L=J/M.
\]
Use the same irreducible inverse-factor coefficient $E$ in
$P\otimes E$ and $P'\otimes E$, and Clifford-induce over
moving regular orbits. This produces
\[
 \widetilde\phi_c:
 \Irr(\widetilde L\mid\Irr_0(c))\longrightarrow
 \Irr(\widetilde M\mid\Irr_0(c_D)).
\]
Tensoring by every ordinary quotient line commutes with
this formula. Whole-centre scalars agree because the same
$E$ and the same centralizer scalar are used. A genuine
extension is characterized by a one-dimensional
inverse-factor coefficient and is therefore preserved.
At the specified Clifford inertia the block relation gives
$\bl(\theta'_0)^I=\bl(\theta_0)$, before induction to
the top regular group. This proves all the final assertions.
\end{proof}

\subsection{Transfer from a canonical proper Jordan Levi}

Say that $s\in\bG^{*F^*}$ is strictly quasi-isolated if
no proper $F^*$-stable Levi contains
\[
 C(s)=C_{\bG^*}^{\circ}(s)C_{\bG^{*F^*}}(s).
\]
For a non-strictly-quasi-isolated $s$, choose a minimal
such Levi $\bL^*$. Its finite BDR source is $L$ itself:
a rational normalizer fixing the $s$-series can be corrected
by an element of $L^*$ to centralize $s$, and then belongs
to $L^*$ by the defining containment.

\begin{lemma}\label{lem:rational-levi-transport}
Let $\bX$ be connected reductive, let $F_0$ be a Steinberg
endomorphism, and put $F=F_0^r$. Suppose $s\in\bX^F$ is
semisimple and its $\bX^F$-conjugacy class is $F_0$-stable.
Let $\bL$ be the minimal Levi containing
$C_{\bX}^{\circ}(s)C_{\bX^F}(s)$. There is $x\in\bX^F$
such that $\mathbf K=x\bL x^{-1}$ is $F_0$-stable and the
$\mathbf K^F$-conjugacy class of $xsx^{-1}$ is $F_0$-stable.
\end{lemma}

\begin{proof}
The minimal Levi is unique: it is the centralizer of the
connected centre of $C_{\bX}^{\circ}(s)C_{\bX^F}(s)$.
Indeed this group contains a maximal torus of $\bX$, so
its connected centre is a torus. If a Levi contains it,
the connected centre of that Levi is contained in this
torus; taking centralizers gives the asserted minimality.
Choose $g\in\bX^F$ with $F_0(s)=gsg^{-1}$. Then
$F_0(\bL)=g\bL g^{-1}$. By Lang's theorem choose
$h\in\bX$ with $F_0(h)=hg^{-1}$. Consequently
$h\bL h^{-1}$ is $F_0$-stable and $hsh^{-1}$ is fixed
by $F_0$. Put
\[
 a=h^{-1}F(h)
   =g^{-1}F_0(g^{-1})\cdots F_0^{r-1}(g^{-1}).
\]
Since $g\in\bX^F$ and $F,F_0$ commute, $a\in\bX^F$.
The $F$-fixedness of $hsh^{-1}$ gives $a\in C_{\bX}(s)$,
and hence $a\in C_{\bX^F}(s)\leq\bL$. Apply Lang's
theorem in the connected $F$-stable group $\bL$ to choose
$l\in\bL$ satisfying $l^{-1}aF(l)=1$. Then $x=hl$
belongs to $\bX^F$ and
$x\bL x^{-1}=h\bL h^{-1}=\mathbf K$. Finally set
\[
 u=F_0(x)gx^{-1}
   =h\bigl(g^{-1}F_0(l)g\bigr)l^{-1}h^{-1}.
\]
The middle factors lie in $\bL$, so $u\in\mathbf K$;
$x,g\in\bX^F$ also give $u\in\bX^F$. Direct
multiplication now gives
\[
 F_0(xsx^{-1})=u(xsx^{-1})u^{-1},\qquad u\in\mathbf K^F,
\]
as required. Every return in this construction is the
actual $r$-fold field return.
\end{proof}

\begin{proposition}\label{prop:ordinary-jordan-transfer}
Let $\bG$ be simply connected with its regular embedding
and standard field and diagram automorphisms, in the scope
of \cite[Theorems 2.1, 2.11, 2.12]{Ruh22JD}; in particular,
$G=\bG^F$ is the universal covering group of its nonabelian
simple central quotient, as assumed in Section~2 of that
paper. Let $B$
be in the $\ell$-series of an $\ell'$-element $s$ and let
$\bL^*$ be the canonical proper Levi above. Suppose its
source block $c$ has the systems of
Theorem~\ref{thm:levi-assembly}, including the full ordinary
regular fibres and the specified Clifford-inertia block
equalities. Then the maps of the global and local Brauer
complexes give
\begin{equation}\label{eq:Jordan-composite}
 \Omega_B=R_D\phi_cR^{-1}:
 \Irr_0(B)\longrightarrow\Irr_0(b),
 \qquad b\in\Bl(N_G(D)).
\end{equation}
This is equivariant under the full required automorphism
stabilizer and has the strong relation
\eqref{eq:strong-iAM}. Ordinary extension transfer in this
statement uses $C(s)\leq\bL^*$ and the full field and
diagram inertia, including its $\ell$-part.
\end{proposition}

\begin{proof}
The splendid complex
\[
 \mathcal C=G\Gamma_c(Y_{\bU}^{\bG},\cO)^{\mathrm{red}}e_s^L
\]
has concentrated cohomology giving the Morita equivalence
under $C(s)\leq\bL^*$, by \cite[Theorem 2.28]{Ruh22Derived}
and \cite[Theorem 7.7]{BDR17}. Fix a maximal $c$-Brauer
pair with subgroup $D\leq L$. Its nonzero corner in
$\Br_{\Delta D}(\mathcal C)$ gives the corresponding
$B$-pair with this same subgroup. Equality of defect orders
makes it maximal, and the corresponding centralizer block
is unique. This identifies the subgroup $D$ in the subpair correspondence of
\cite[Theorem 1.3, Proposition 1.4]{Ruh22Derived}. Normalizer induction
of that same Brauer complex gives the local Morita map
$R_D$ between $N_L(D)$ and $N_G(D)$. These maps preserve
heights. Thus~\eqref{eq:Jordan-composite} and its inverse
$R\phi_c^{-1}R_D^{-1}$ have the stated domains and blocks.

For the geometric field generator, use
Lemma~\ref{lem:rational-levi-transport} in the dual group.
It gives both the stable minimal Levi and its stable
rational source series. The subsequent commuting diagram
operator construction in \cite[Proposition 4.8]{Ruh22Derived}
therefore applies to this choice. More explicitly, write
$\sigma$ for the diagram operation commuting with $F_0$.
Its rational correction gives $y\in\bG^F$ such that
$y\sigma$ stabilizes the chosen Levi and its source
idempotent, with $b=F_0(y)y^{-1}\in\bL^F$.
Choose $l\in\bL$ by Lang's theorem with
$F_0(l)l^{-1}=b$, and put $x=l^{-1}y$. Then
$F_0(x)=x$, so $x\in\bG^{F_0}\leq\bG^F$ and
$l=yx^{-1}\in\bL^F$. Thus $x\sigma$ still stabilizes
the Levi and source idempotent and commutes with $F_0$.
This supplies the required commuting operators.

The containment in \cite[Theorem 5.8]{Ruh22Derived}
can be weakened for the ordinary extension statement over
$\K$ as follows. This is an argument from its proof, rather
than an application of its stronger stated hypothesis.
Its proof uses the diagonal field action of
Proposition 5.7 and the fact that the underlying bimodule
is Morita. The parabolic independence immediately preceding
Theorem 2.27, and its restriction-of-scalars realization in
Section 5.3, require only
$C_{\bG^*}^{\circ}(s)\leq\bL^*$. Lemma 5.6 and the
transport of the natural field action then give Proposition
5.7 on this same bimodule. The Morita property follows from
Theorem 2.28 under $C(s)\leq\bL^*$. Rouquier's cyclic
module-extension argument and Theorem 1.7 in that proof
therefore apply with this weaker containment. Locally,
Proposition 5.10, the diagonal version of Theorem 5.2, and
the actual local equivalence of Theorem 3.10 give the same
argument for Theorem 5.11. For this use take coefficients
in $\K$. Every finite order is invertible there, including
the order-three diagram operation at $\ell=3$ and field
orders divisible by $\ell$. The resulting ordinary functors
commute with restriction, induction and the chosen corrected
automorphisms, and transfer genuine extensions.
The integral block anchor below is constructed separately;
this argument makes no claim of an integral extension by a
diagram or field operator whose order is divisible by $\ell$.

For the regular Clifford inertia put
\[
 I=\widetilde G_\chi,
 \qquad I_L=I\cap\widetilde L=\widetilde L_\theta,
 \qquad J=N_I(D),\qquad J_L=N_{I_L}(D),
 \quad \theta=R^{-1}(\chi).
\]
Equivariance and $\widetilde G=G\widetilde L$ give
$I=GI_L$ and $I/G\cong I_L/L$.
The complex $\mathcal C$ carries the integral diagonal
$\widetilde L$-action. Form
\[
 \mathcal C_I=
 \Ind_{(G\times L^{\mathrm{opp}})\Delta I_L}
       ^{I\times I_L^{\mathrm{opp}}}(\mathcal Cc).
\]
As in \cite[Lemma 2.14]{Ruh22JD},
\cite[Lemma 7.4]{BDR17} and
\cite[Lemma 1.9]{Ruh22Derived} give its splendid Rickard
equivalence; cohomology concentration and
\cite[Theorem 1.7]{Ruh22Derived} give the corresponding
Morita bimodule. Denote its ordinary correspondence by
$R_I$. The integral local complex in
\cite[Lemma 2.14]{Ruh22JD} reduces to the specified block
corner of $\Br_{\Delta D}(\mathcal C_I)$ followed by
normalizer induction. Its concentrated cohomology gives
the local Morita correspondence $R_{I,D}$ between $J_L$
and $J$.

Both correspondences commute with induction to the top
regular groups, by \cite[Remark 1.8]{Ruh22Derived} and
the local calculation in \cite[Lemma 2.14]{Ruh22JD}.
Consequently, for the chosen regular characters and their
Clifford correspondents $\chi_0,\chi'_0$, the characters
\[
 \theta_0=R_I^{-1}(\chi_0),\qquad
 \theta'_0=R_{I,D}^{-1}(\chi'_0)
\]
are the specified Clifford correspondents in the assembly
theorem. That theorem gives
$\bl(\theta'_0)^{I_L}=\bl(\theta_0)$.
The Harris--Knorr compatibility of the integral complex
and its Brauer construction,
\cite[Remark 1.21]{Ruh22Derived}, therefore gives
\begin{equation}\label{eq:Jordan-integral-anchor}
                      \bl(\chi'_0)^I=\bl(\chi_0).
\end{equation}
For the genuine extensions used in Theorem~2.1 of
\cite{Ruh22JD}, Lemma~2.2 of that paper gives the
corresponding equality at every $G\le I_0\le I$.

The same Brauer pairs and actual defect conjugacy give
\[
 N_G(D)N_{\widetilde L\mathcal A}(D,c_D)
                  =N_{\widetilde G\mathcal A}(D,b),
\]
where $\mathcal A$ is the corrected geometric stabilizer.
The ordinary fibres in the assembly theorem are covariant
under all quotient lines and preserve the entire regular
centre. They preserve genuine extension obstruction by
using the same coefficient. These are exactly hypotheses
(i)--(iii) of \cite[Theorem 2.12]{Ruh22JD}.

The passage back to the standard automorphism ambient
is part of that theorem. The good representatives
of Theorem 2.11 give stabilizer factorization and genuine
standard extensions. Lemmas 2.3--2.4 transfer them to the
corrected geometric generators and back. In split $D_4$,
Lemmas 2.7--2.8 apply separately to every required Sylow
two and Sylow three inertia; vanishing of both restricted
Clifford obstructions gives the full extension by
restriction and corestriction. The comparison lines and
whole-centre scalars are those of Lemmas 2.9--2.10, and
\eqref{eq:Jordan-integral-anchor} is the required block
anchor. These are the five conditions of Theorem 2.1,
including its nonabelian outer quotient case.

That theorem constructs the systems first on
$G/K_\chi$, $K_\chi=\ker\chi\cap Z(G)$, and proves the
full ordinary block relation there. The block Butterfly
theorem realizes the actual semidirect automorphism
inertia. For a perfect natural group no additional action
kernel appears on this quotient: an automorphism acting
identically modulo $K_\chi$ defines a homomorphism
$G\to K_\chi$, which is trivial. Its full character
inertia image is generated by inner automorphisms and
the stabilizer of the actual block and defect, by defect
conjugacy. Finally $D$ is the unique Sylow $\ell$-subgroup
of $DK_\chi$, since the central $\ell$-part lies in $D$.
Thus the local quotient satisfies
\[
 N_{G/K_\chi}(DK_\chi/K_\chi)=N_G(D)/K_\chi.
\]
This proves the strong assertion. Natural small groups are
handled directly in the family proofs before this perfect
group passage is used.
\end{proof}

\section{Ordinary source systems for classical groups}\label{sec:classical-sources}

Throughout this section \(p\) is the defining characteristic, \(q=p^f\),
and \(\ell\ne p\) is odd.  A statement about a natural group refers to
the fixed points of the specified simply connected algebraic group.
In the classical sections, a rational Levi \(L\) has algebraic
Levi \(\bL\), with \(L=\bL^F\); its finite dual is
\(L^*=(\bL^*)^{F^*}\). Centres of algebraic groups are
taken before fixed points when they parametrize dual torus lines.
For \(\epsilon\in\{1,-1\}\), write
\(\GL_n^\epsilon(q)=\GL_n(q),\GU_n(q)\), respectively, and use the
analogous convention for \(\SL_n^\epsilon(q)\).
We retain the action on a finite factor induced by its actual embedding:
in particular, an automorphism returning from a cycle of factors can
have a nontrivial inner power.

The phrase \emph{full source system} means an equivariant height-zero
bijection with the prescribed strong block character-triple relation.
Its associated systems give maps on all ordinary characters above a
paired character at every intermediate group, and have the same scalar
on the entire ambient centralizer.

We first record several constructions used more than once.
They also specify precisely the ordinary information carried by the
source maps.

\subsection{Independent coordinates and ordinary packets}

\begin{lemma}\label{lem:classical-coordinate}
Let
\[
 A=\prod_i(C_{\ell^{a_i}})^{w_i},\qquad D=A\rtimes P,
\]
where \(P\) is an \(\ell\)-group acting faithfully by permutations of
coordinates of equal order.  Then \(A\) is the unique maximal abelian
normal subgroup of \(D\).  In particular \(A\) is characteristic in \(D\).
\end{lemma}
\begin{proof}
Let \(U\lhd D\) be abelian and let \(x\in U\), with permutation image
\(\pi\).  For every \(a\in A\), the commutator \([x,a]\) belongs to
\(U\cap A\); hence \(x\) centralizes it.  Thus
\((\pi-1)^2A=0\).  If \(\pi\ne1\), choose a coordinate \(i\) moved by
\(\pi\).  Its cycle has odd \(\ell\)-power length at least three, and
\[
 (\pi-1)^2e_i=e_{\pi^2i}-2e_{\pi i}+e_i\ne0.
\]
The three positions are distinct and the two coefficients \(1\) remain
nonzero even at \(\ell=3\).  Therefore \(\pi=1\), so \(U\leq A\).
\end{proof}

\begin{proposition}\label{prop:classical-packets}
Let \(\bG\) have connected centre and a simple classical
derived group,
and put \(X=\bG^F\). Let \(\bL\) be an \(F\)-stable
\(e\)-split Levi, put \(L=\bL^F\), and let \((L,\lambda)\)
be an \(e\)-cuspidal source of an \(\ell\)-block \(B\),
with semisimple \(\ell'\)-parameter \(s\in(\bL^*)^{F^*}\). Put
\[
 A=Z(L)_\ell,\quad N=N_X(L),\quad W_\lambda=N_\lambda/L.
\]
Suppose that \(C_X(A)=L\), that \(\lambda\) is the canonical
central-defect character of its block \(c\), and that the corresponding
dual unipotent source \(\bM^*=C_{\bL^*}(s)\) satisfies
\begin{equation}
 (Z(\bM^*)^{F^*})_\ell=(Z(\bL^*)^{F^*})_\ell.     \label{eq:cls-C1}
\end{equation}
Assume the actual source decomposition
\[
 L=A\times K,\qquad K=O^\ell(L),\qquad
 \lambda=1_A\otimes\kappa,\qquad \kappa\in\dz(K).
\]
Central duality is assumed to identify
\((Z(\bL^*)^{F^*})_\ell\) with \(\Irr(A)\), by
restriction of its linear characters to \(A\).
Suppose also that the source characters have genuine equivariant
extensions to their actual normalizer inertias. For
\(t\in(Z(\bL^*)^{F^*})_\ell\), let \(\widehat t\) be
the ordinary linear character of \(L\) dual to \(t\),
put \(\theta_t=\lambda\widehat t\) and \(W_t=N_{\theta_t}/L\),
and write \(\Lambda(\theta_t)\) for its chosen genuine
extension to \(N_{\theta_t}\). There are ordinary packet maps
\begin{equation}
 I_t:\Irr(W_t)\longrightarrow
 \cE(X,(L,\theta_t))
       =\Irr(B)\cap\cE(X,st),                       \label{eq:cls-C2}
\end{equation}
and the map
\begin{equation}
 I_t(\eta)\longmapsto
 \Ind_{N_{\theta_t}}^N\bigl(\Lambda(\theta_t)\eta\bigr) \label{eq:cls-C3}
\end{equation}
is a bijection on the height-zero sets of the specified global and
local blocks.  Its parameter set is
\begin{equation}
 \left\{(t,\eta):
  [W_\lambda:W_t]_\ell\,\eta(1)_\ell=1\right\}/N.    \label{eq:cls-C4}
\end{equation}
The actual defect order is \(|A|\,|W_\lambda|_\ell\).
These statements apply separately to every regular covering source
block. The resulting maps preserve every regular linear twist and
the complete ordinary central character.
\end{proposition}
\begin{proof}
The hypotheses on classical groups in
\cite[Assumptions~2.1.2 and 2.2.3]{Enguehard13} allow every odd
nondefining prime.  Apply its height-preserving block Jordan
correspondence, Theorem~1.4(B.1),(B.3), to the unipotent block
dual to \(C_{\bG^*}(s)\).  The height-zero exhaustion theorem
\cite[Theorem~5.2]{BS20} places its \(\ell\)-element parameter in
\((Z(\bM^*)^{F^*})_\ell\). Condition \eqref{eq:cls-C1} therefore places every
height-zero character of \(B\) in one of the displayed series.
No rational \({}^3D_4\) factor occurs in this use of the theorem.

For a fixed \(t\), the centralizer of \(t\) is a Levi subgroup.
Indeed, an odd-order semisimple element has no nontrivial
self-inverse eigenvalue; reciprocal eigenvalue packets give general
linear or unitary factors and the \(1\)-space gives the residual
classical factor.
Let \(\mathbf H^*=C_{\mathbf G^*}(t)\), and choose the dual
Levi \(\mathbf H\) containing \(\mathbf L\).  Since
\(t\in Z(\mathbf L^*)\) and \(\mathbf L\) is \(e\)-split,
\[
 C_{\mathbf H^*}(Z^\circ(\mathbf L^*)_{\Phi_e})
 =C_{\mathbf G^*}(Z^\circ(\mathbf L^*)_{\Phi_e})
 =\mathbf L^*.
\]
Thus \((\mathbf L,\lambda)\) is the same \(e\)-cuspidal pair
inside \(\mathbf H\).  In
\cite[Proposition~2.3.6]{Enguehard13}, take
\(\mathbf L_0=\mathbf L\) and \(s_0=t\).
Its auxiliary dual Levi is \(\mathbf L^*\), since
\[
 C_{\mathbf G^*}(Z^\circ(\mathbf L_0^*)_{\Phi_e})
   =\mathbf L^*.
\]
Its induced source character is therefore \(\lambda\widehat t\),
and its equation~(2.3.6.3) gives
\[
 \Irr(B)\cap\cE(X,st)
       =\cE(X,(L,\lambda\widehat t)),
\]
with the original embedded source and its specified block.
The ordinary
parameterization and its equivariance are
\cite[Theorems~3.2 and 3.4, Lemmas~3.5--3.7]{Rossi25}.
Hypothesis~3.1 holds for this ambient group with simple
classical derived group; its statements already include the
Levi subgroups appearing here.  Products of natural Frobenius
factors, their common centres and their rational central-isogeny
cosets are treated by Theorem~\ref{thm:levi-assembly} after
constructing the individual factor systems.
The degree formulas are
\begin{equation}
 I_t(\eta)(1)_\ell
   =\frac{|X|_\ell}{|A|\,|W_t|_\ell}\eta(1)_\ell,
 \qquad
 \Ind_{N_{\theta_t}}^N(\Lambda(\theta_t)\eta)(1)_\ell
   =\frac{|N|_\ell}{|A|\,|W_t|_\ell}\eta(1)_\ell.      \label{eq:cls-C5}
\end{equation}
The inverse locally is ordinary Clifford correspondence, followed
by division by the chosen genuine extension.  Uniqueness of the
marked cuspidal support proves that fusion on both sides is exactly
the same actual normalizer action.

We verify the block and defect before using \eqref{eq:cls-C5} as a height
comparison.  The source theorem
\cite[Proposition~2.1.6]{Enguehard13} gives the actual pair \((A,c)\)
of \(B\).  The displayed decomposition makes \(K\)
characteristic in \(L\), hence normal in \(N\), and
\(N_\kappa=N_\lambda\).  In
\(Q=N_\kappa/K\), the image of \(A\) is a normal
\(\ell\)-subgroup and is self-centralizing: an element
centralizing it modulo \(K\) has commutators in
\(A\cap K=1\), so belongs to \(C_N(A)=L\).
Theorem~\ref{thm:normal-source}, with defect-zero source
\(\kappa\) on \(K\), therefore gives one covering block
in \(N\) for this source orbit and an actual defect of order
\(|A|\,|W_\lambda|_\ell\).  In all applications below its
\(\ell\)-part is represented by the specified permutation matrices,
or their odd-order Spin lifts.
Choose its maximal pair \((D,c_D)\) above \((A,c)\).
Since
\[
 C_X(D)\leq C_X(A)=L\leq N,
\]
the centralizers and Brauer maps along a normal-step chain from \(A\)
to \(D\) are the same locally and globally.  Thus \((D,c_D)\)
is a \(B\)-pair.  On the other hand the minimum in \eqref{eq:cls-C5} is attained
at \(t=1,\eta=1\).  Every displayed character belongs to \(B\), and
every height-zero character of \(B\) has already been exhausted.
The block degree-minimum formula gives defect order
\(|A|\,|W_\lambda|_\ell\).  The constructed pair is therefore maximal
in \(X\) as well.  This proves the asserted induced-block identity
and \eqref{eq:cls-C4}.

Repeat the argument on each regular covering block, with the whole
regular central \(\ell\)-torus included in \(A\) and the same
source decomposition verified there.  Its ordinary
source restricts to the given source orbit by
\cite[Proposition~2.1.5]{Enguehard13} and source uniqueness.
Conversely every such covering source produces a covering block.
Induction modules have the same action of every regular central
element as their source, so preserve its scalar in characteristic
zero.  Central dual multiplication is precisely regular linear
twisting; \cite[Lemma~3.7]{Rossi25} makes the two constructions
covariant for all these twists. For types \(B,C,D\), the following
lemma identifies their union with the entire ordinary regular fibre.
The full fibre in type \(A\) is constructed in
Section~\ref{sec:type-a}.
\end{proof}

\begin{lemma}\label{lem:classical-regular-height}
Let \(G\leq X\) be a regular embedding of a natural group
of type \(B,C\), or \(D\), and let \(\ell\) be odd and
nondefining. Let \(B\) be an \(\ell\)-block of \(G\). Then
\[
 \Irr(X\mid\Irr_0(B))
       =\bigcup_{B_X\text{ covering }B}\Irr_0(B_X).
\]
\end{lemma}
\begin{proof}
Put \(Z=Z(X)\) and \(X_0=GZ\).  The quotient \(X/X_0\)
is a two-group. Choose a block \(B_X\) covering \(B\).
Let \(\widetilde\chi\in\Irr(B_X)\), and
choose a constituent \(\chi\in\Irr(B)\) of its restriction
to \(G\).  A constituent on \(X_0\) is obtained from
\(\chi\) and the prescribed scalar character of \(Z\)
by descent through their central intersection, and has
degree \(\chi(1)\).  Clifford theory across the two-group
\(X/X_0\) consequently gives
\(\widetilde\chi(1)_\ell=\chi(1)_\ell\).

If \(D\) is a defect group of \(B\), the block on \(X_0\)
containing that constituent has defect of order
\[
 |D|\,|Z|_\ell/|Z\cap G|_\ell.
\]
Indeed, on the central product this is the image of
\(D\times Z_\ell\).  Passing from \(X_0\) to \(X\)
does not change its defect order: every \(\ell\)-subgroup
of \(X\) lies in \(X_0\), and the normal-subgroup defect
theorem identifies its intersection with the defect of
the covered block.  Hence, for a defect group \(D_X\)
of \(B_X\),
\[
 \frac{|X|_\ell}{|D_X|}
       =\frac{|G|_\ell}{|D|}.
\]
The degree definition of height now gives
\(h_{B_X}(\widetilde\chi)=h_B(\chi)\).
Every constituent over \(G\) belongs to a conjugate of
\(B\), and conjugation preserves height, proving the equality.
\end{proof}

\subsection{Fourier restriction, twisting, and actual returns}

\begin{lemma}\label{lem:classical-fourier}
Let \(N\lhd R\), with \(\Delta=R/N\) abelian of \(\ell'\)-order.
Suppose a block idempotent \(e\) of \(\cO R\) has free orbit under
\(\Irr(\Delta)\).  Then
\[
 E=\sum_{\delta\in\Irr(\Delta)}\delta(e)\in Z(\cO N)
\]
is a block idempotent, and
\begin{equation}
 \cO N E\xrightarrow{\ \sim\ }\cO R e,\quad a\mapsto ae,
 \qquad
 x\mapsto|\Delta|\operatorname{pr}_1(x)              \label{eq:cls-C6}
\end{equation}
are inverse algebra maps, where \(\operatorname{pr}_1\) projects
onto the identity component of the \(\Delta\)-grading.
Restriction is consequently an irreducible
bijection on the entire ordinary block.  Every lower character has
a unique extension in the specified upper block.
\end{lemma}
\begin{proof}
Use the \(\Delta\)-grading of \(\cO R\).  Fourier orthogonality
places \(E\) in the identity component and gives
\(\operatorname{pr}_1(e)=E/|\Delta|\).
For \(x\in\cO R e\),
\[
 |\Delta|\operatorname{pr}_1(x)
     =\sum_\delta\delta(x).
 \]
Multiplication by \(e\) kills every summand except \(x\), because
the idempotents \(\delta(e)\) are orthogonal.  Conversely
\(|\Delta|\operatorname{pr}_1(ae)=aE=a\).
This proves \eqref{eq:cls-C6}.  The upper algebra is indecomposable, so the
lower central idempotent is primitive.  The equivalence preserves
the underlying ordinary representation on \(N\), proving the
character assertion.  Uniqueness also gives covariance for every automorphism
stabilizing the chosen upper block.
\end{proof}

\begin{lemma}\label{lem:classical-invariant-twist}
Suppose
\[
 (Y,N,\chi)\geq_b(H,M,\psi),\qquad M=N\cap H,
\]
and \(\beta\) is a \(Y\)-invariant linear character of \(N\).
Then the same relation holds for
\((\beta\chi,\beta|_M\psi)\).
\end{lemma}
\begin{proof}
Put \(Q=Y/N\), choose \(t:Q\to Y\), and set
\[
 a(x,y)=\beta(t(x)t(y)t(xy)^{-1}).
 \]
Invariance makes this a normalized cocycle with values in a finite
cyclic group \(C\).  Form
\(\widehat Q=Q\times C\) with multiplication
\((x,z)(y,w)=(xy,zw\,a(x,y))\), and let
\(\widehat Y=Y\times_Q\widehat Q\).
Embed the original \(N\) by \(n\mapsto(n,(1,1))\).
For \(g=nt(x)\), the formula
\[
 \widehat\beta(g,(x,z))=\beta(n)z^{-1}
 \]
is a genuine linear character of \(\widehat Y\), because the
cocycle in the numerator and denominator cancels in a product.
Its restriction is \(\beta\).
The action images of \(Y\) and \(\widehat Y\) on this same \(N\)
are equal.  Apply the block Butterfly theorem, multiply the two
associated systems by \(\widehat\beta\), and apply Butterfly back.
Every intermediate ordinary coefficient receives the same linear
twist; block induction commutes with it, and the full centralizer
receives the same scalar on both sides.
\end{proof}

An invariant irreducible character extends over a cyclic quotient
with its actual return: if \(yN\) has order \(r\), choose an
intertwiner \(U\), compare \(U^r\) with \(\rho(y^r)\), and rescale
\(U\) by an \(r\)-th root of the scalar discrepancy.
This works in characteristic zero even when \(\ell\mid r\).
With an induced-block anchor and equal ordinary centralizer
scalars, Theorem~\ref{thm:upgrade} then gives every upper block
relation. For an abelian quotient it applies to the genuine
joint extensions constructed below.

\section{Type A and twisted type A}\label{sec:type-a}

Throughout this section, \(\ell\) is an odd prime different from the
characteristic of the defining field.  Write
\(\GL_n^+(q)=\GL_n(q)\), \(\GL_n^-(q)=\GU_n(q)\), and use the
analogous convention for \(\SL_n^\epsilon(q)\).

\begin{theorem}\label{thm:type-a}
The inductive Alperin--McKay condition holds for every
\(\ell\)-block of a nonabelian finite simple group of type
\(A\) or \({}^2A\).
For the natural groups \(\SL_n^\epsilon(q)\), the constructions also
supply the following data in their actual regular, field and graph
ambients: a height-zero bijection to the Brauer correspondent in the
actual defect normalizer, the associated block character-triple
relations on the prescribed central quotients, and the full ordinary
maps on every regular fibre above these lower characters.
These maps preserve all quotient linear twists and the complete
ordinary central character.  They are compatible with central products
and permutations of equal factors, with the actual return automorphism
on each factor cycle.
\end{theorem}

The iAM assertion for \(\ell\geq5\) is already contained in
\cite[Corollary~12.5]{Ruh22QI}; maximal-defect blocks are covered by
\cite[Theorem~1.1]{CS15}.  The purpose of the argument below is to
include the nonmaximal-defect blocks at three and to retain the natural
central-cover data needed in Levi subgroups.  We do not infer these data
merely from the iAM assertion for a simple quotient.

An ordinary fibre in this section means
\[
 \Irr(\widetilde X\mid\Irr_0(B)),
\]
not just \(\Irr_0(\widetilde B)\).  Its characters may have positive
height.  On an intermediate inertia group, if \(\mathcal P\) is an
associated projective representation, every ordinary coefficient of
factor set \(\alpha^{-1}\) is retained in
\(\mathcal P\otimes\mathcal R\).  This is the meaning of a full
ordinary system; no restriction on \(\mathcal R(1)_\ell\) is imposed.
The common block-triple, normal-source and Levi-assembly results apply
to these systems.

\subsection{Ordinary source packets and exact normalizers}

\begin{lemma}\label{lem:a-coordinate}
Let
\[
 A=\prod_i(C_{\ell^{a_i}})^{w_i},\qquad D=A\rtimes P,
\]
where \(P\) is an \(\ell\)-group acting faithfully by permutations of
coordinates of equal order.  Then \(A\) is the unique maximal abelian
normal subgroup of \(D\).  In particular \(A\) is characteristic in \(D\).
\end{lemma}
\begin{proof}
Let \(U\lhd D\) be abelian and let \(x\in U\), with permutation image
\(\pi\).  For every \(a\in A\), the commutator \([x,a]\) belongs to
\(U\cap A\); hence \(x\) centralizes it.  Thus
\((\pi-1)^2A=0\).  If \(\pi\ne1\), choose a coordinate \(i\) moved by
\(\pi\).  Its cycle has odd \(\ell\)-power length at least three, and
\[
 (\pi-1)^2e_i=e_{\pi^2i}-2e_{\pi i}+e_i\ne0.
\]
The three positions are distinct and the two coefficients \(1\) remain
nonzero even at \(\ell=3\).  Therefore \(\pi=1\), so \(U\leq A\).
\end{proof}

\begin{proposition}\label{prop:a-packets}
Let \(\bG\) have connected centre and simple derived group of type \(A\),
and put \(X=\bG^F\). Let \(\bL\) be an \(F\)-stable
\(e\)-split Levi, put \(L=\bL^F\), and let \((L,\lambda)\)
be an \(e\)-cuspidal source of an \(\ell\)-block \(B\),
with semisimple \(\ell'\)-parameter \(s\in(\bL^*)^{F^*}\). Put
\[
 A=Z(L)_\ell,\quad N=N_X(L),\quad W_\lambda=N_\lambda/L.
\]
Suppose that \(C_X(A)=L\), that \(\lambda\) is the canonical
central-defect character of its block \(c\), and that the corresponding
dual unipotent source \(\bM^*=C_{\bL^*}(s)\) satisfies
\begin{equation}
 (Z(\bM^*)^{F^*})_\ell=(Z(\bL^*)^{F^*})_\ell.     \label{eq:a-C1}
\end{equation}
We require the actual source decomposition
\[
 L=A\times K,\qquad K=O^\ell(L),\qquad
 \lambda=1_A\otimes\kappa,\quad
 \kappa\in\operatorname{dz}_\ell(K).
\]
In particular \(K\) is characteristic in \(L\), and every
ordinary \(\ell\)-power-order line of \(L\) kills \(K\).
Central defect alone is not used as a substitute for this decomposition.
We also require that duality identifies
\((Z(\bL^*)^{F^*})_\ell\) with \(\Irr(A)\), by restriction
of \(\widehat t\) to \(A\).  This holds for the torus sources
used below by the perfect pairing on each rational cyclic torus.
Suppose also that the source characters have genuine equivariant
extensions to their actual normalizer inertias. For
\(t\in(Z(\bL^*)^{F^*})_\ell\), let \(\widehat t\) be
the ordinary linear character of \(L\) dual to \(t\),
put \(\theta_t=\lambda\widehat t\) and \(W_t=N_{\theta_t}/L\),
and write \(\Lambda(\theta_t)\) for its chosen genuine
extension to \(N_{\theta_t}\). There are ordinary packet maps
\begin{equation}
 I_t:\Irr(W_t)\longrightarrow
 \cE(X,(L,\theta_t))
       =\Irr(B)\cap\cE(X,st),                       \label{eq:a-C2}
\end{equation}
and the map
\begin{equation}
 I_t(\eta)\longmapsto
 \Ind_{N_{\theta_t}}^N\bigl(\Lambda(\theta_t)\eta\bigr) \label{eq:a-C3}
\end{equation}
is a bijection on the height-zero sets of the specified global and
local blocks.  Its parameter set is
\begin{equation}
 \left\{(t,\eta):
  [W_\lambda:W_t]_\ell\,\eta(1)_\ell=1\right\}/N.    \label{eq:a-C4}
\end{equation}
The actual defect order is \(|A|\,|W_\lambda|_\ell\).
These statements apply separately to every regular covering source
block. The resulting maps preserve every regular linear twist and
the complete ordinary central character.
\end{proposition}
\begin{proof}
The hypotheses on type \(A\) groups in
\cite[Assumptions~2.1.2 and 2.2.3]{Enguehard13} allow every odd
nondefining prime.  Apply its height-preserving block Jordan
correspondence, Theorem~1.4(B.1),(B.3), to the unipotent block
dual to \(C_{\bG^*}(s)\).  The height-zero exhaustion theorem
\cite[Theorem~5.2]{BS20} places its \(\ell\)-element parameter in
\((Z(\bM^*)^{F^*})_\ell\). Condition \eqref{eq:a-C1} therefore places every
height-zero character of \(B\) in one of the displayed series.
No rational \({}^3D_4\) factor occurs in this use of the theorem.

For a fixed \(t\), the centralizer of \(t\) is a Levi subgroup.
In type \(A\), a semisimple centralizer is the block-diagonal
Levi on the distinct eigenspaces.  The determinant and central-isogeny
relations are those of the specified dual group; they are retained.
Frobenius permutes the eigenspaces, giving the actual rational
linear or unitary factors and their rational central multiplication.
Let \(\mathbf H^*=C_{\mathbf G^*}(t)\), and choose the dual
Levi \(\mathbf H\) containing \(\mathbf L\).  Since
\(t\in Z(\mathbf L^*)\) and \(\mathbf L\) is \(e\)-split,
\[
 C_{\mathbf H^*}(Z^\circ(\mathbf L^*)_{\Phi_e})
 =C_{\mathbf G^*}(Z^\circ(\mathbf L^*)_{\Phi_e})
 =\mathbf L^*.
\]
Thus \((\mathbf L,\lambda)\) is the same \(e\)-cuspidal pair
inside \(\mathbf H\).  In
\cite[Proposition~2.3.6]{Enguehard13}, take
\(\mathbf L_0=\mathbf L\) and \(s_0=t\).
Its auxiliary dual Levi is \(\mathbf L^*\), since
\[
 C_{\mathbf G^*}(Z^\circ(\mathbf L_0^*)_{\Phi_e})
   =\mathbf L^*.
\]
Its induced source character is therefore \(\lambda\widehat t\),
and its equation~(2.3.6.3) gives
\[
 \Irr(B)\cap\cE(X,st)
       =\cE(X,(L,\lambda\widehat t)),
\]
with the original embedded source and its specified block.
The ordinary
parameterization and its equivariance are
\cite[Theorems~3.2 and 3.4, Lemmas~3.5--3.7]{Rossi25}.
Hypothesis~3.1 holds for these connected-centre groups with simple
derived group of type \(A\).  A torus is handled directly by
ordinary duality; products and their actual rational central
multiplication are handled by Theorem~\ref{thm:levi-assembly}.
The degree formulas are
\begin{equation}
 I_t(\eta)(1)_\ell
   =\frac{|X|_\ell}{|A|\,|W_t|_\ell}\eta(1)_\ell,
 \qquad
 \Ind_{N_{\theta_t}}^N(\Lambda(\theta_t)\eta)(1)_\ell
   =\frac{|N|_\ell}{|A|\,|W_t|_\ell}\eta(1)_\ell.      \label{eq:a-C5}
\end{equation}
The inverse locally is ordinary Clifford correspondence, followed
by division by the chosen genuine extension.  Uniqueness of the
marked cuspidal support proves that fusion on both sides is exactly
the same actual normalizer action.

We verify the block and defect before using \eqref{eq:a-C5} as a height
comparison.  The source theorem
\cite[Proposition~2.1.6]{Enguehard13} gives the actual pair \((A,c)\)
of \(B\).  In the source inertia, the core block has defect zero,
and the toral part has normal subgroup \(A\).
Theorem~\ref{thm:normal-source} gives one covering block for this
source orbit and an actual defect of order
\(|A|\,|W_\lambda|_\ell\).  In all applications below its
\(\ell\)-part is represented by the specified permutation matrices,
in their natural linear or unitary realizations.
Choose its maximal pair \((D,c_D)\) above \((A,c)\).
Since
\[
 C_X(D)\leq C_X(A)=L\leq N,
\]
the centralizers and Brauer maps along a normal-step chain from \(A\)
to \(D\) are the same locally and globally.  Thus \((D,c_D)\)
is a \(B\)-pair.  On the other hand the minimum in \eqref{eq:a-C5} is attained
at \(t=1,\eta=1\).  Every displayed character belongs to \(B\), and
every height-zero character of \(B\) has already been exhausted.
The block degree-minimum formula gives defect order
\(|A|\,|W_\lambda|_\ell\).  The constructed pair is therefore maximal
in \(X\) as well.  This proves the asserted induced-block identity
and \eqref{eq:a-C4}.

Repeat the argument on each regular covering block, with the whole
regular central \(\ell\)-torus included in \(A\).  Its ordinary
source restricts to the given source orbit by
\cite[Proposition~2.1.5]{Enguehard13} and source uniqueness.
Conversely every such covering source produces a covering block.
Induction modules have the same action of every regular central
element as their source, so preserve its scalar in characteristic
zero.  Central dual multiplication is precisely regular linear
twisting; \cite[Lemma~3.7]{Rossi25} makes the two constructions
covariant for all these twists. The full fibre for special linear and unitary groups is constructed
below; in particular, restriction to a special group is not presumed
to preserve height in a regular extension of \(\ell\)-divisible index.
\end{proof}

\begin{lemma}\label{lem:a-fourier}
Let \(N\lhd R\), with \(\Delta=R/N\) abelian of \(\ell'\)-order.
Suppose a block idempotent \(e\) of \(\cO R\) has free orbit under
\(\Irr(\Delta)\).  Then
\[
 E=\sum_{\delta\in\Irr(\Delta)}\delta(e)\in Z(\cO N)
\]
is a block idempotent, and
\begin{equation}
 \cO N E\xrightarrow{\ \sim\ }\cO R e,\quad a\mapsto ae,
 \qquad
 x\mapsto|\Delta|\operatorname{pr}_1(x)              \label{eq:a-C6}
\end{equation}
are inverse algebra maps, where \(\operatorname{pr}_1\) projects
onto the identity component of the \(\Delta\)-grading.
Restriction is consequently an irreducible
bijection on the entire ordinary block.  Every lower character has
a unique extension in the specified upper block.
\end{lemma}
\begin{proof}
Use the \(\Delta\)-grading of \(\cO R\).  Fourier orthogonality
places \(E\) in the identity component and gives
\(\operatorname{pr}_1(e)=E/|\Delta|\).
For \(x\in\cO R e\),
\[
 |\Delta|\operatorname{pr}_1(x)
     =\sum_\delta\delta(x).
 \]
Multiplication by \(e\) kills every summand except \(x\), because
the idempotents \(\delta(e)\) are orthogonal.  Conversely
\(|\Delta|\operatorname{pr}_1(ae)=aE=a\).
This proves \eqref{eq:a-C6}.  The upper algebra is indecomposable, so the
lower central idempotent is primitive.  The equivalence preserves
the underlying ordinary representation on \(N\), proving the
character assertion.  Uniqueness also gives covariance for every automorphism
stabilizing the chosen upper block.
\end{proof}

\begin{lemma}\label{lem:a-invariant-twist}
Suppose
\[
 (Y,N,\chi)\geq_b(H,M,\psi),\qquad M=N\cap H,
\]
and \(\beta\) is a \(Y\)-invariant linear character of \(N\).
Then the same relation holds for
\((\beta\chi,\beta|_M\psi)\).
\end{lemma}
\begin{proof}
Put \(Q=Y/N\), choose \(t:Q\to Y\), and set
\[
 a(x,y)=\beta(t(x)t(y)t(xy)^{-1}).
 \]
Invariance makes this a normalized cocycle with values in a finite
cyclic group \(C\).  Form
\(\widehat Q=Q\times C\) with multiplication
\((x,z)(y,w)=(xy,zw\,a(x,y))\), and let
\(\widehat Y=Y\times_Q\widehat Q\).
Embed the original \(N\) by \(n\mapsto(n,(1,1))\).
For \(g=nt(x)\), the formula
\[
 \widehat\beta(g,(x,z))=\beta(n)z^{-1}
 \]
is a genuine linear character of \(\widehat Y\), because the
cocycle in the numerator and denominator cancels in a product.
Its restriction is \(\beta\).
The action images of \(Y\) and \(\widehat Y\) on this same \(N\)
are equal.  Apply the block Butterfly theorem, multiply the two
associated systems by \(\widehat\beta\), and apply Butterfly back.
Every intermediate ordinary coefficient receives the same linear
twist; block induction commutes with it, and the full centralizer
receives the same scalar on both sides.
\end{proof}

An invariant irreducible character extends over a cyclic quotient
with its actual return: if \(yN\) has order \(r\), choose an
intertwiner \(U\), compare \(U^r\) with \(\rho(y^r)\), and rescale
\(U\) by an \(r\)-th root of the scalar discrepancy.
This works in characteristic zero even when \(\ell\mid r\).
With an induced-block anchor and equal ordinary centralizer
scalars, Theorem~\ref{thm:upgrade} then gives every upper block
relation. For an abelian quotient it applies to the genuine
joint extensions constructed below.

\subsection{Full general linear and unitary factors at three}

\begin{proposition}\label{prop:a-full-linear}
Let \(R=\GL_n^\epsilon(Q)\), \(3\nmid Q\), and let \(B\) be a
unipotent \(3\)-block or a central \(3'\)-linear twist of such a
block.  Its source normalizer supports a height-zero
correspondence with full ordinary block-triple and regular
source data, preserving every central scalar and every ordinary
regular twist.  The assertion holds in the full field--graph
ambient, and in a product ambient with the actual return of
each factor cycle.
These are relations with base \(R\) and all of its ordinary
upper characters.  The prescribed strong central quotients
of the natural special groups are supplied by their descent
below; this proposition does not assert a separate strong
relation on every central quotient of \(R\).
\end{proposition}
\begin{proof}
For \(n=1\) the source normalizer is the torus itself.
For \(R=\GL_2(2)\) or \(\GU_2(2)\), the source torus
contains the normal Sylow three-subgroup and its normalizer
is \(R\).  Choose the identity correspondence and identical
associated systems in these cases.  This matches the whole
actual ambient centralizer, including any inner graph lift.
We may exclude these identity cases in the following construction.
Put \(h=\operatorname{ord}_3(\epsilon Q)\) and write
\(n=r+hw\), where the block has \(h\)-core \(\kappa\) of size \(r\).
Write \(\chi_\kappa\) for its corresponding unipotent character.
Its source is
\begin{equation}
 L=\GL_r^\epsilon(Q)\times T_h^w,\qquad
 |T_h|=Q^h-\epsilon^h,\qquad
 \lambda=\chi_\kappa\otimes1.                       \label{eq:a-C7}
\end{equation}
The core character has defect zero by the hook formula.
For \(h=1\) the core is empty; for \(h=2\) its hook lengths are
odd and the denominator has no factor \(3\).
The source has central defect
\(A=(T_h)_3^w\) and its entire ordinary block is
\(\{\chi_\kappa\otimes\theta:\theta\in\Irr(A)\}\).
More precisely,
\[
 L=A\times K,\qquad
 K=\GL_r^\epsilon(Q)\times(T_h)_{3'}^w=O^3(L).
\]
For \(h=1\), the core factor is absent.  For \(h=2\),
the abelianization of the core factor has order dividing
\(Q-\epsilon\), which is prime to three; the small core factors
have the same conclusion directly.  Thus the displayed equality
with \(O^3(L)\) follows, and the core character on \(K\) has
defect zero.  This verifies the actual splitting hypothesis of
Proposition~\ref{prop:a-packets}.
The integer \(h\) is the partition hook parameter.  The algebraic
split parameter is \(\operatorname{ord}_3(Q)\), which need not
equal \(h\) for unitary groups.

The natural representation gives \(C_R(A)=L\) and the actual
monomial normalizer with quotient \(C_h\wr S_w\).
Permutations of equal summands give a genuine Sylow \(3\)-subgroup
\(P\) of the relative quotient and \(D=A\rtimes P\).
Lemma~\ref{lem:a-coordinate} applies.
The source pair and the argument of
Proposition~\ref{prop:a-packets} prove the actual global
and local block anchor.  They also give the complete parameter set
\begin{equation}
 (t,\eta),\quad t\in A^*,\quad
 \eta\in\Irr((C_h\wr S_w)_t),\quad
 [C_h\wr S_w:(C_h\wr S_w)_t]_3\eta(1)_3=1,           \label{eq:a-C8}
\end{equation}
modulo the actual monomial action.
For \(h=1\), the signed hook formula gives this directly.
If \(t\) has eigenvalue multiplicities \(m_c\), then
\(C_R(t)=\prod_c\GL_{m_c}^\epsilon(Q)\).
For a partition \(\alpha\) of \(m\), write \(\chi_\alpha\)
for the unipotent character of \(\GL_m^\epsilon(Q)\),
\(\eta_\alpha\) for the Specht character of \(S_m\),
and \(h(b)\) for the hook length of a box \(b\) of \(\alpha\).
Since \(\epsilon Q\equiv1\pmod3\), the lifting-the-exponent
identity gives, for every \(j\geq1\),
\[
 v_3(Q^j-\epsilon^j)
 =v_3((\epsilon Q)^j-1)
 =v_3(Q-\epsilon)+v_3(j).
\]
The signed hook numerator and denominator each contain
\(m\) factors, and the remaining power of \(Q\) is a
three-adic unit. Therefore
\[
 v_3(\chi_\alpha(1))
 =v_3(m!)-\sum_{b\in\alpha}v_3(h(b))
 =v_3(\eta_\alpha(1)).
\]
Conversely a degree prime to \(3\) has a semisimple centralizer
containing a Sylow \(3\)-subgroup, and its parameter is therefore
in the diagonal \(A\).

For \(h=2\), choose one member of each nonzero inverse colour
pair.  Then the little group is
\[
 (C_2\wr S_{m_0})\times
       \prod_{[c]\ne[0]}S_{m_{[c]}}.
 \]
Extend the \(3\)-primary torus line trivially across the actual
splitting.  Its extension is unique among \(3\)-primary lines
because this little group's abelianization is a \(2\)-group.
In general a cyclic phase stabilizer of order \(a\mid h\) is
handled by assigning its actual lift \(v\) the unique
\(3\)-primary \(a\)-th root of \(\theta(v^a)\).
Tensor permutations on equal colour spaces then give the
extensions for all ordinary coefficients.  This is also the
ordinary extension-map statement of
\cite[Corollary~4.7(b)]{BS20}.
Restriction to \(L\), followed by division by this extension,
recovers each local coefficient.  The global inverse is \eqref{eq:a-C2}.

We specify the full field action in the nonmatching linear case.
If \(Q=p^f\equiv-1\pmod3\), then \(p\equiv-1\pmod3\) and \(f\)
is odd.  On a quadratic summand \(K=\F_{Q^2}\), use a basis of
\(\F_{p^2}/\F_p\), put \(\tau:x\mapsto x^Q\) and
\(\phi:x\mapsto x^p\).  Then
\[
 \phi^f=\tau,\qquad \alpha=\tau\phi,\qquad \alpha^f=1.
 \]
Thus \(\alpha\) is the actual coefficient-field generator.
The trace form \(\operatorname{Tr}_{K/\F_Q}(xy)\) has a symmetric
prime-field Gram matrix \(H\); the graph map
\(\gamma_H(g)=H^{-1}g^{-T}H\) inverts the torus, fixes \(\tau\)
and the summand permutations, and commutes with \(\alpha\).
For odd \(p\), with \(u^2=d\) nonsquare, one can take
\[
 M_{a+bu}=\begin{pmatrix}a&db\\b&a\end{pmatrix},
 \quad H=\begin{pmatrix}2&0\\0&2d\end{pmatrix},
 \quad \tau=\begin{pmatrix}1&0\\0&-1\end{pmatrix}.
 \]
For \(p=2\), \(u^2+u+1=0\) gives
\[
 M_{a+bu}=\begin{pmatrix}a&b\\b&a+b\end{pmatrix},
 \quad H=\begin{pmatrix}0&1\\1&1\end{pmatrix},
 \quad \tau=\begin{pmatrix}1&1\\0&1\end{pmatrix}.
 \]
Multiplication verifies \(M_c^TH=HM_c\),
\(\tau^TH\tau=H\), and \(\tau M_c\tau=M_{c^Q}\).
The full quotient \(C_f\times C_2\) is cyclic, and the cyclic
extension construction therefore retains its entire \(3\)-part
and its quadratic return.

For the matching linear case the actual field--graph quotient is
abelian.  Local extensions are genuine tensor-permutation
extensions: order equal-colour positions and match the \(j\)-th
position under each colour automorphism.  These matching
permutations multiply exactly.  Use the same Specht space for
each equal partition label and induce the resulting representation
from its colour inertia.  Its restriction is the original
irreducible local character.
Globally \cite[Remark~4.7 and its preceding proof]{CS17A} gives
ordinary extension to the full field--graph inertia.
For its pinned graph representative \(v_0\), one has
\(v_0^2=(-1)^{n+1}I\).  A unipotent \(3\)-block kills that central
involution.  Multiplying its graph operator by
\(\rho(v_0)^{-1}\) therefore gives the transpose-inverse operator
with square \(1\), commuting with the prime-field operators.
In a unitary factor the prime-field action already includes the
graph return; its complete finite quotient is cyclic, and the
cyclic extension construction applies to that quotient.

The ordinary source and global induction modules give the same
scalar on \(Z(R)\), including its \(3\)-part.  Their block anchor
was proved before \eqref{eq:a-C8}.  Theorem~\ref{thm:upgrade}, on the cyclic
or abelian effective quotient just described, proves the full
block relation for every ordinary coefficient.  A central
\(3'\)-parameter is a genuine linear twist.  Its block inertia
fixes that line; apply Lemma~\ref{lem:a-invariant-twist}.
Here twisting is performed on the entire global and local associated
systems, including the extension on the normalizer, not just on the
source character.  This retains the value of a determinant line on a
permutation lift and proves covariance for its \(2\)-part as well.
Finally tensor the systems and their actual return operators
around factor cycles, and use the product, wreath and Butterfly
construction of Theorem~\ref{thm:levi-assembly}.
For the endpoint, write
\(L=A\times K\), where
\(K=\GL_r^\epsilon(Q)\times(T_h)_{3'}^w\), and take the
defect-zero character \(\chi_\kappa\otimes1_{(T_h)_{3'}^w}\) of \(K\).
The phase group \(C_h\) acts faithfully on \(A\), and the independent
coordinates give \(C_{N_R(L)/K}(A)=A\).
Since \(A\) is characteristic in \(D\),
\(N_R(D)\leq N_R(L)\).  The normal-source theorem therefore refines
the constructed system to \(N_R(D)\), with the same ordinary
coefficients and return operators.
\end{proof}

\subsection{Matching sources for special linear and unitary groups}
\label{sec:a-special}

In natural dimension two, every odd nondefining Sylow subgroup is
cyclic.  We use \cite[Theorem~1.1 and Definition~7.2(iii)]{KS16Cyclic};
the proof of that theorem chooses the actual subgroup \(N_G(D)\).
At the exceptional dimension-two parameters, the kernel
from the universal cover to the natural group has order prime to the
odd nondefining block prime.  The prescribed quotients by the kernels
of the ordinary central characters coincide, and the actual defect
normalizers commute with this central quotient.  Thus the same strong
system applies to the natural perfect group.

There is an actual ambient kernel in rank one which must be retained.
For \(j=\begin{pmatrix}0&1\\-1&0\end{pmatrix}\), inverse transpose
on \(\GL_2(q)\) has the form
\[
       \gamma(g)=\det(g)^{-1}jgj^{-1}.
\]
Consequently \(j^{-1}\gamma\) centralizes \(\SL_2(q)\), while it
can still act on the regular centre.  Instead of applying a criterion
which assumes that this centralizer is just the regular centre,
pull the cyclic-defect strong system back along the actual conjugation
action, using the block Butterfly theorem
\cite[Theorem~1.10]{Ruh22JD}.  The new local group is the full inverse
image of the old local action image.  It therefore contains the entire
ambient kernel, with its same ordinary scalar on both sides, and has
lower group \(N_G(D)\).  The unitary rank-one realization uses the
same argument after identifying its derived group with \(\SL_2(q)\).
Perform this pullback first on \(G/(\ker\chi\cap Z(G))\).
Perfection prevents an additional action kernel on that quotient.

We define the maps on every regular fibre by the associated systems
of this very pullback, using the same ordinary inverse-factor-set
coefficient globally and locally.  Thus their specified block anchors,
quotient-line covariance and whole-centre scalars are inherited from
one system; no separately chosen regular extension is substituted.
The nonperfect leaves use the identity systems described at the end
of the induction.  We may consequently take \(n\geq3\) below.

Let \(G=\SL_n^\epsilon(q)\) and first suppose
\(\ell\mid q-\epsilon\).  There is one unipotent \(\ell\)-block,
the principal block.  Put \(a=v_\ell(q-\epsilon)\), let \(T\) be
the diagonal split or unitary torus, and put \(M_0=N_G(T)\).
The maximal-defect correspondence of
\cite[Theorem~1.1 and Sections~4--6]{CS15} gives the required
ordinary system at \(M_0\), with the actual Sylow-normalizer
exception treated below.  We refine that correspondence to the
actual defect normalizer; this refinement is needed later for
rational type-\(A\) factors.

Write the toral Sylow subgroup additively as
\begin{equation}
 A=\{(x_1,\ldots,x_n)\in(\mathbb Z/\ell^a)^n:
                         \textstyle\sum_i x_i=0\},
 \qquad
 Z_\ell=\{(c,\ldots,c):nc=0\}.                       \label{eq:a-A1}
\end{equation}
The action of \(S_n\) on \(A/Z_\ell\) is faithful except when
\((n,\ell,a)=(3,3,1)\).  For \(n\geq5\), a permutation acting
trivially makes
\[
 e_{\sigma i}-e_{\sigma j}-e_i+e_j
 \]
a constant vector.  Its support has size at most four, so it is
zero; varying \(i,j\) gives \(\sigma=1\).
For \(n=4\), \(Z_\ell=1\), and the same difference argument
applies.  For \(n=3\) only \(\ell=3\) needs attention; the
second difference \((-1,2,-1)\) is constant precisely at
\(a=1\).  For \(n=2\), the nonidentity permutation acts by
inversion and is nontrivial at odd \(\ell\).

Assume for the moment that \(G\) is perfect and we are outside
that exception.  A principal height-zero character has
\(\ell'\)-degree.  Its determinant is trivial, so its scalar on
every central \(\ell\)-element is \(1\).  Its central
\(\ell'\)-character is also trivial because its block is
principal.  Thus it kills \(Z(G)\), as does its paired local
character.  Work first in \(S=G/Z(G)\).  The faithfulness just
proved gives, with bars denoting images,
\begin{equation}
 C_{\overline M_0}(\overline A)=\overline T,\qquad
 C_{\overline M_0/O_{\ell'}(\overline T)}
      (\overline A)=\overline A.                    \label{eq:a-A2}
\end{equation}
Apply Theorem~\ref{thm:normal-source} with defect-zero source
\(1_{O_{\ell'}(\overline T)}\), in the full block/defect
automorphism ambient.  It refines the specified principal
local block to the actual Sylow normalizer.
If \(P\in\Syl_\ell(G)\), then \(P\) is the unique Sylow subgroup
of \(PZ(G)\), and hence
\begin{equation}
 N_{G/Z(G)}(PZ(G)/Z(G))=N_G(P)/Z(G).                 \label{eq:a-A3}
\end{equation}
Composition on this same quotient, followed by ordinary
inflation, supplies the strong actual-normalizer system.
For the exceptional triple \((3,3,1)\), the direct
Sylow-normalizer correspondence is
\cite[Proposition~6.3]{CS15}, except for the small matrix group
\(\SL_3(4)\), which is constructed below.

\subsection{A natural-cover criterion and the small fields}

We use the following form of the regular-embedding criterion.  The
point of stating it is that a natural group need not be the universal
cover of its simple quotient.

\begin{lemma}[Criterion on an actual perfect central cover]
\label{lem:a-natural-criterion}
Let \(G\) be perfect, let \(G\lhd\widetilde G\) with
\(\widetilde G/G\) abelian, let an abelian group
\(E\) act on \(\widetilde G\), and suppose that
\(C_{\widetilde G E}(G)=Z(\widetilde G)\).
Let \(D\leq G\), and let
\(N_G(D)\leq M\leq G\) be stable under the relevant
\(D\)-stabilizing automorphisms.  Put
\(\widetilde M=M N_{\widetilde G}(D)\).
Suppose \(\chi\in\Irr_0(G)\) is paired with
\(\psi\in\Irr_0(M)\), their blocks have the same actual
defect group \(D\), the local block induces the global block,
and the following statements hold.
\begin{enumerate}
\item The global and local inertia groups factor as in
\cite[Theorem~4.1(iii),(iv)]{CS15}; \(\chi\) and \(\psi\)
extend to their respective field--graph inertia groups.
\item Their inertia groups have the same image modulo the lower
normal group:
\[
 (\widetilde G E)_\chi
   =G\bigl(\widetilde M N_{GE}(D)\bigr)_\psi.
\]
\item There are extensions \(\widetilde\chi\) to
\(\widetilde G_\chi\) and \(\widetilde\psi\) to
\(\widetilde M_\psi\) lying over the same linear character
of \(Z(\widetilde G)\).  For every
\(a\in N_{GE}(D)_\psi\), including the actual elements
\(ge\) with \(g\in G\), \(e\in E\), there is a line
\(\nu_a\in\Irr(\widetilde G_\chi/G)\) such that
\[
 \widetilde\chi^{,a}=\nu_a\widetilde\chi,
 \qquad
 \widetilde\psi^{,a}
       =\nu_a|_{\widetilde M_\psi}\widetilde\psi.
\]
\item Every regular intermediate group has the prescribed block
anchor:
\[
 \operatorname{bl}(\widetilde\chi|_J)
  =\operatorname{bl}
      (\widetilde\psi|_{J\cap\widetilde M})^{,J}
 \qquad (G\leq J\leq\widetilde G_\chi).
\]
\end{enumerate}
Then, with \(Z=\ker\chi\cap Z(G)\), these data give the block
character-triple relation on \(G/Z\) and \(M/Z\), for their actual
ambient inertia groups.  The relation includes every ordinary
coefficient over every intermediate subgroup.  Universality of the
central cover is not needed.
\end{lemma}
\begin{proof}
Conditions (1)--(3) are the projective construction in
\cite[Proposition~4.2]{CS15} and
\cite[Theorem~2.1(i)--(iv)]{Ruh22JD}.  The displayed common lines
make the global and local cross factors identical.  Condition (4)
is exactly the replacement for equation (4.2) in that construction;
no block is subsequently chosen by an arbitrary extension.

Let \(\rho\) afford \(\chi\) and let
\(\mathcal P\) be its projective system on the automorphism
inertia.  Write
\[
 \rho(g)=s(g)\mathcal P(\operatorname{ad}g).
 \]
Choose the same inner section on the local group.  In a finite
scalar extension containing the factor-set values and the
scalars \(s(g)\), the map
\begin{equation}
 g\longmapsto(\operatorname{ad}g,s(g))               \label{eq:a-A4}
\end{equation}
is a homomorphism with kernel \(\ker\chi\cap Z(G)\).
The multiplication law follows from the actual matrices
\(\rho(g)\); conjugation by an automorphism proves normality of
its image, since the scalar kernel acts faithfully.
Any automorphism trivial on this central quotient has central
deviation \(g\mapsto g^{-1}g^a\), a homomorphism from perfect
\(G\) to its centre, and is therefore trivial.
The complete ambient centralizer is consequently the scalar
one already matched.
If \(C\) is the added scalar group, the corresponding block
on the central product \((G/Z)C\) has actual defect
\(C_\ell\overline D\). Its intersection with the embedded
\(G/Z\) is \(\overline D\), so its normalizer is the
normalizer of \(\overline D\); their centralizers are also
equal because \(C\) is central.

Let \(Y\) be this finite scalar extension and let \(J\) be
the preimage of the action of \(\widetilde G_\chi\).
Then \(J\) contains the embedded \(G/Z\) and the whole
scalar centralizer, is normal in \(Y\), and \(Y/J\) is a
quotient of a subgroup of the abelian group \(E\).
The prescribed genuine systems on the regular layer lift the
same matrices as \(\widetilde\chi,\widetilde\psi\), multiplied
by the same scalar.  The class-sum comparison in the last
paragraph of \cite[Proposition~4.2]{CS15} therefore transports
(4) to every subgroup between the embedded \(G/Z\) and \(J\).
That comparison uses these matrix identities and central block
descent; its use of the covering group has already been replaced
by the embedding \eqref{eq:a-A4}.

Apply Corollary~\ref{cor:anchored-correction} in \(Y\).
It corrects the local genuine system by an \(\ell'\)-line
trivial on \(J\), and hence retains the specified regular
extensions.  Its integral class-sum argument proves the block
identity for all ordinary coefficients, even when their degrees
are divisible by \(\ell\).  Inverse-factor-set coefficients
are the scalar-killing slice of these ordinary coefficients, as
in the proof of Theorem~\ref{thm:upgrade}.  Finally the block
Butterfly theorem transports this system to the actual ambient
inertia, whose conjugation image is the same; its local group
is the complete inverse image of the actual local action image.
Together with \cite[Lemma~3.12]{NS14}, this gives the asserted
strong relation on the actual central quotient.
\end{proof}

\begin{lemma}[Proper Levi transfer on a natural type-\(A\) cover]
\label{lem:a-natural-jordan-transfer}
Let \(G=\SL_n^\epsilon(q)\), \(n\geq3\), be perfect with
nonabelian simple central quotient, let
\(\widetilde G=\GL_n^\epsilon(q)\), and let \(E\) be its
actual abelian standard field--graph automorphism group.  Let \(B\)
have semisimple \(\ell'\)-label \(s\), and suppose that the
canonical Levi \(\bL^*\) containing
\(C_{\bG^*}^{\circ}(s)C_{\bG^{*F^*}}(s)\) is proper.
Let \(c\) be the corresponding block of the dual finite
Levi \(L\), with its actual defect group \(D\).
Assume that \(c\), and its conjugate source blocks, have the
systems of Theorem~\ref{thm:levi-assembly} in the actual
regular and corrected geometric automorphism ambients.
In particular assume the whole ordinary regular fibres,
all quotient-line covariance, the whole regular-centre scalars,
extension transfer at every character inertia, and the
specified regular Clifford-inertia block equalities.
Then \(B\) has the full natural-group system with endpoint
\(N_G(D)\), including its prescribed strong central quotients
and its whole ordinary regular fibres.  The finite group
\(G\) need not be a universal covering group.
\end{lemma}
\begin{proof}
We separate the geometric construction from the finite-cover
criterion.  Theorem~2.28 of~\cite{Ruh22Derived} gives the
integral splendid complex \(\mathcal C\) for \(G,L\);
its Brauer construction at \(\Delta D\) and normalizer
induction give the local complex for \(N_G(D),N_L(D)\).
These constructions use the specified simply connected
algebraic group, and impose no condition on its finite
Schur multiplier.  The corresponding Brauer pairs have the
same actual subgroup \(D\), by
\cite[Theorem~1.3, Proposition~1.4]{Ruh22Derived}.
Write \(R,R_D\) for their ordinary bijections and set
\[
             \Omega=R_D\phi_cR^{-1}.
\]
The top regular complexes, composed with the assumed entire
source fibre map, likewise define
\[
 \widetilde\Omega:
 \Irr(\widetilde G\mid\Irr_0(B))
   \longrightarrow
 \Irr(N_{\widetilde G}(D)\mid\Irr_0(b_D)).
\]
Restriction and induction commute with these functors by
\cite[Remark~1.8]{Ruh22Derived}.  Thus these are exactly the
displayed fibres, including regular characters of positive
height.  The inverse is obtained by reversing all three maps.

Lemma~\ref{lem:rational-levi-transport} makes the canonical
Levi and its rational source series stable under the required
field generator.  The corrected diagram generator of
\cite[Proposition~4.8]{Ruh22Derived} commutes with it.
The ordinary extension construction from
Proposition~\ref{prop:ordinary-jordan-transfer} uses
Theorem~2.27 and Lemma~5.6 of that paper for parabolic
independence, Proposition~5.7 for the full field action,
and Proposition~5.10 and Theorem~5.2 for its local version.
The cyclic module-extension argument is over \(\K\).
Its Morita hypothesis is Theorem~2.28 under the displayed
rational total-centralizer containment.  Consequently it
transfers genuine extensions in both directions for the
full corrected geometric inertia \(\mathcal A\), including
its \(\ell\)-part.  This is the geometric portion of the
earlier proof, before its use of the universal-cover
criterion; it remains valid for the present natural group.

Here is the passage to the actual standard ambient.
By \cite[Theorem~4.1]{CS17A}, choose a regular conjugate
\(\chi\in\Irr_0(B)\), transporting \(B,c,D\) simultaneously
and renaming them, with
\[
 (\widetilde GE)_\chi=\widetilde G_\chi E_\chi,
       \qquad \chi\text{ extends to }GE_\chi.
\]
The extension comparisons in \cite[Lemmas~2.3--2.4]{Ruh22JD}
apply on these actual groups.  Their proofs compare an
extension on the cyclic field preimage and its invariance
under the standard graph lift and the corrected lift
\(\operatorname{ad}(x)\gamma\), with \(x\) fixed by the
field generator.  Locally the two lifts are
\(y\operatorname{ad}(x)\gamma\) and \(yx\gamma\), after
the actual defect conjugator \(y\) is inserted.
These are statements about these group actions and their
return elements, and use neither a universal central
extension nor a presentation of the Schur multiplier.
They transfer the displayed extension to the geometric
ambient.  Transfer through \(R^{-1}\), the assumed source
system, and \(R_D\), followed by the local comparison,
therefore proves that \(\psi=\Omega(\chi)\) extends to
\(N_{GE}(D)_\psi\).

Equivariance and defect conjugacy give
\[
 (\widetilde GE)_\chi
       =G\bigl(N_{\widetilde G}(D)N_{GE}(D)\bigr)_\psi.
\]
They also give the local inertia factorization.  Indeed,
write an element of its right-hand stabilizer as \(te\),
where \(t\in\widetilde G_\chi\), \(e\in E_\chi\).
Correct \(e\) by an element of \(G\) carrying \(D^e\)
back to \(D\); equivariance makes this corrected element
fix \(\psi\).  The remaining factor lies in
\(N_{\widetilde G}(D)_\psi\).  This proves (1)--(2) of
Lemma~\ref{lem:a-natural-criterion}.

Put \(I=\widetilde G_\chi\) and \(J=N_I(D)\).
Both \(I/G\) and \(J/N_G(D)\) are the same cyclic group.
Choose an extension \(\chi_0\) of \(\chi\) to \(I\),
and let \(\psi_0\) be the Clifford correspondent of
\(\widetilde\Omega(\Ind_I^{\widetilde G}\chi_0)\).
The restriction compatibility makes \(\psi_0\) an
extension of \(\psi\).
The isotypy covariance of the geometric maps is
\cite[Lemma~2.23]{Ruh22Derived}; their quotient-line
covariance is \cite[Lemma~2.9]{Ruh22JD}.
Combined with the assumed source covariance, these make
\(\widetilde\Omega\) equivariant for the actual standard
defect stabilizer as well.  Indeed, a standard lift and
its corrected geometric lift differ by an actual
\(G\)-inner action; after both lifts are corrected to
preserve \(D\), their local difference lies in
\(N_G(D)\).  These inner actions fix the respective
ordinary characters.

Explicitly, let \(a\in N_{GE}(D)_\psi\).  It fixes
\(\chi\) and normalizes \(I,J\).  There is a unique
\(\nu_a\in\Irr(I/G)\) with
\(\chi_0^a=\nu_a\chi_0\).  Extend this line to
\(\lambda_a\in\Irr(\widetilde G/G)\), and write
\(\widetilde M=N_{\widetilde G}(D)\).
Actual equivariance, quotient-line covariance, and Clifford
induction give
\begin{align*}
 \Ind_J^{\widetilde M}(\psi_0^a)
   &=\widetilde\Omega\bigl((\Ind_I^{\widetilde G}\chi_0)^a\bigr)\\
   &=\lambda_a|_{\widetilde M}\,
           \widetilde\Omega(\Ind_I^{\widetilde G}\chi_0)\\
   &=\Ind_J^{\widetilde M}(\nu_a|_J\,\psi_0).
\end{align*}
The two inducing characters lie over the same \(\psi\),
so Clifford uniqueness gives
\(\psi_0^a=\nu_a|_J\psi_0\).
This verifies the common-line assertion for every actual
\(ge\) in the required inertia, including its defect
correction.  The diagonal action on
the complexes and \cite[Lemma~2.10]{Ruh22JD} preserve
the whole \(Z(\widetilde G)\)-character.  This proves (3).
The corrected geometric ambient has only been used to
transport extensions and maps.  Its centralizer of \(G\)
may be larger, as in \cite[Remark~2.5]{Ruh22JD}; the
criterion is applied to the standard ambient
\(\widetilde GE\) after the two extension comparisons.

The block anchor is integral and independent of that ordinary
field extension.  Set \(I_L=I\cap\widetilde L\), so that
\(I=GI_L\) and \(I/G=I_L/L\), and form
\[
 \mathcal C_I=
 \Ind_{(G\times L^{\mathrm{opp}})\Delta I_L}
       ^{I\times I_L^{\mathrm{opp}}}(\mathcal Cc).
\]
The diagonal regular action exists over \(\cO\).
\cite[Lemma~7.4]{BDR17} and
\cite[Lemma~1.9, Theorem~1.7]{Ruh22Derived} give its
Rickard equivalence and concentrated Morita cohomology,
also when \(\ell\mid|I:G|\).  Its Brauer complex gives
the local correspondence between \(N_{I_L}(D)\) and
\(J\).  Commutation with induction identifies the
preimages of \(\chi_0,\psi_0\) as the specified source
Clifford correspondents.  The assumed source anchor and
Harris--Kn\"orr compatibility
\cite[Remark~1.21]{Ruh22Derived} therefore give
\[
                         \bl(\psi_0)^I=\bl(\chi_0).
\]
The normal-subgroup argument of \cite[Lemma~2.2]{Ruh22JD}
gives this equality after restriction to every
\(G\leq I_0\leq I\), proving (4).  Its only relevant
quotient assumption is that \(I/G\) is abelian.

Finally \cite[Section~3.2, equation~(3.1)]{CS17A} gives
\(C_{\widetilde GE}(G)=Z(\widetilde G)\) for these
perfect natural groups of dimension at least three.
All hypotheses of Lemma~\ref{lem:a-natural-criterion}
are now verified on the actual group.  That lemma constructs
the relation on \(G/(\ker\chi\cap Z(G))\), including
every ordinary coefficient at every intermediate group.
Its anchored correction fixes \(\chi_0,\psi_0\) on the
regular layer.  Since quotient-line covariance determines
the entire cyclic regular fibre from such a pair, it
also retains the particular map \(\widetilde\Omega\).
Transporting the construction on orbit representatives
gives the single equivariant natural system asserted.
\end{proof}

For \(G=\SL_n(4)\) or \(\SU_n(2)\), \(n\geq4\), let
\[
 R_0=\ker(\mathbb F_3^n\xrightarrow{\sum}\mathbb F_3),
 \qquad P=R_0\rtimes P_n,\quad P_n\in\Syl_3(S_n).
 \]
The group order gives \(|P|=|G|_3\).  If an abelian subgroup
\(U\leq P\) has nontrivial permutation image \(H\), write its
orbit sizes as \(s_1,\ldots,s_o\).
An abelian transitive permutation quotient is regular, so
\[
 |H|\leq\prod_i s_i,\qquad
 \log_3|H|\leq(n-o)/2.
 \]
The dimension of \(R_0^H\) is \(o-1\) if there is a fixed
coordinate, and \(o\) otherwise.  In the first case
\(\log_3|U|\leq(n+o)/2-1<n-1\); in the second,
\(o\leq n/3\), so
\(\log_3|U|\leq2n/3<n-1\).
Thus \(R_0\) is the unique largest abelian subgroup of \(P\).
Its distinct weights give the actual normalizer
\[
 M_0=(C_3\wr S_n)\cap G,
 \]
which contains \(N_G(P)\).
The regular quotient is \(C_3\).

For every perfect natural group of dimension at least three used
here, \cite[Section~3.2, equation~(3.1)]{CS17A} identifies the actual
regular field--graph ambient modulo its centre with its conjugation
image on \(G\).  Hence its centralizer of \(G\) is exactly the
regular centre.  In the unitary case its field--graph group is the
actual cyclic group, with the graph return already a field power.
This verifies the centralizer hypothesis of the natural-cover
criterion, including \(\SU_4(2)\), \(\SU_6(2)\), and the Hessian
case below.

The natural-group GGGR and regular correspondence theorems
\cite[Theorem~4.1, Theorems~4.4--4.6, and Theorem~6.1]{CS17A}
provide the global extension, splitting and regular maps.
In characteristic two the graph-pinning correction has square
one and is prime-field fixed.
There is also a direct local splitting argument.  On the
monomial group, entrywise squaring \(\phi\) and inverse transpose
\(\gamma\) coincide.  Hence \(\delta=\phi\gamma\) centralizes
the entire local group, while \(\phi\) inverts its diagonal
quotient \(C_3\).
On a three-element constituent orbit, an invariant involution
has a fixed constituent.  On a regular-extension torsor it acts
as \(t\mapsto a-t\), which has a unique fixed point.
Choose that constituent and extension and extend across the
cyclic involution.  For \(\SL_n(4)\), let the additional local
centralizing element \(\delta\) act identically.  For
\(\SU_n(2)\), field and graph are already the same actual
automorphism of the group, so the actual field--graph group is cyclic;
no second independent involution is introduced.
This proves the full local inertia assertion with the actual relations.

Both \(C_G(P)\) and \(C_{M_0}(R_0)=R_0\) are \(3\)-groups.
The Sylow normalizer therefore has one block, and \(G\) has one
full-defect block.  The local monomial group also has one
\(3\)-block.  Its regular \(3\)-extension has a unique covering
block, the principal block.  Consequently the regular block
anchor holds even for upper characters of positive height.
The natural-cover criterion applies, and \eqref{eq:a-A2}--\eqref{eq:a-A3} gives the
actual endpoint.  This includes the natural groups
\(\SU_4(2)\) and \(\SU_6(2)\).

\subsection{\texorpdfstring{The Hessian endpoint for \(\SL_3(4)\)}{The Hessian endpoint for SL3(4)}}

Let \(\omega^2+\omega+1=0\) in \(\F_4\), and on \(\F_4^3\) put
\[
 d=\operatorname{diag}(1,\omega,\omega^2),\quad
 p(e_i)=e_{i+1},\quad E=\langle d,p\rangle,
 \quad F=(\omega^{ij})_{0\leq i,j\leq2},\quad
 u=\operatorname{diag}(1,1,\omega).
 \]
Indices are read modulo three.  The commutator is a nontrivial
scalar, so \(E\) is extraspecial of order \(27\), exponent \(3\).
Its distinct \(d\)-eigenspaces and transitive \(p\)-action make
it absolutely irreducible. Let the bar denote entrywise
squaring in \(\F_4\). Direct multiplication gives
\begin{equation}
 FdF^{-1}=p^2,\quad FpF^{-1}=d,\quad
 upu^{-1}=\omega^2dp,\quad
 F^2=3J,\quad \overline F^{\,T}F=3I,\quad
 \overline u^{\,T}u=I,                              \label{eq:a-A5}
\end{equation}
where \(J\) exchanges the last two basis vectors.
The actions of \(F,u\) generate \(\SL_2(3)\) on \(E/Z(E)\).
A normalizer fixes the scalar commutator, so has symplectic
image; its kernel is \(E\), because an automorphism trivial on
both the centre and central quotient is inner.  Thus
\begin{equation}
 N_{\GL_3(4)}(E)=\langle E,F,u\rangle=\GU_3(2),\qquad
 N_{\SL_3(4)}(E)=\SU_3(2)=E:Q_8.                    \label{eq:a-A6}
\end{equation}
In characteristic two, \eqref{eq:a-A5} is unitary, and the two matrix groups
have orders \(648\) and \(216\), respectively.

We give the complete regular ordinary fibre.  The three
unipotent characters of \(\GL_3(4)\), of degrees \(1,20,64\),
have three determinant twists each.  The semisimple parameter
with eigenvalues \(1,\omega,\omega^2\) has degree \(105\) and
is determinant-self-twisted; its restriction splits into three
degree-\(35\) characters.  These are all the lower characters
of degree prime to \(3\).  Indeed a split multiplicity pattern
\(2+1\) has centralizer \(3\)-part \(27\), compared with
\(|\GL_3(4)|_3=81\), and has trivial scalar stabilizer.
A quadratic or cubic field factor has centralizer \(3\)-part
at most \(9\); even division of a restriction degree by three
leaves a factor three.  This exhausts the semisimple patterns
in dimension three.
Hence the lower global degrees are
\begin{equation}
 1,\ 20,\ 64,\ 35,\ 35,\ 35.                         \label{eq:a-A7}
\end{equation}

Locally the trivial character of \(E\) gives the four lines
and the degree-two character of \(Q_8\).
The eight nonzero characters of \(E/Z(E)\) form a free
\(Q_8\)-orbit and give one degree-eight character.
The nonlinear \(E\)-characters have degree three and contribute
no further height-zero characters.  Thus the local degrees are
\begin{equation}
 1,\ 1,\ 1,\ 1,\ 2,\ 8.                             \label{eq:a-A8}
\end{equation}
The regular diagonal \(C_3\) fixes three characters on each
side and cycles the other three.  The field and graph
involutions induce the same transposition on that orbit; their
product centralizes the entire actual local group in \eqref{eq:a-A6}.
Choose invariant regular extensions on the three fixed
torsors, using \(t\mapsto a-t\), pair them and all determinant
twists, and pair the regular character of degree \(105\) with
the induced local character of degree three.
This pairs all ten regular ordinary characters, including the
upper character of positive height.
All have trivial scalar on the central \(C_3\), globally by
perfection and \eqref{eq:a-A7}, locally by the construction through
\(E/Z(E)\).

The centralizer \(C_G(E)=Z(E)\) and the normal Sylow \(E\) of
the local group show that the local block is unique.  Brauer
correspondence identifies the unique global full-defect block,
and the regular \(3\)-extensions have unique principal
covering blocks.  The natural-cover criterion therefore
proves the full strong relation at the exact group \eqref{eq:a-A6}.
The same realization proves that \(\SU_3(2)\) has normal
Sylow three-subgroup and has the identity source system.
The group \(\SL_2(2)=\SU_2(2)=S_3\) is handled in the same way.

\subsection{Nonmatching unipotent sources}

Now let \(e=\operatorname{ord}_\ell(\epsilon q)>1\).
Write \(n=r+ew\), with \(e\)-core \(\kappa\) of size \(r\),
and work in \(\widetilde G=\GL_n^\epsilon(q)\).
If \(w=0\), the block of \(\widetilde G\) has defect zero.
Since \(\ell\nmid|\widetilde G:G|=q-\epsilon\), every
covered block of \(G\) also has defect zero; its identity
correspondence gives the required character-triple system.
Assume henceforth that \(w>0\).
The source is
\[
 \widetilde L=\GL_r^\epsilon(q)\times T_e^w,\qquad
 |T_e|=q^e-\epsilon^e,\qquad
 \widetilde\lambda=\kappa\otimes1.
 \]
For a unitary group, \(T_e=\GU_1(q^e)\) if \(e\) is odd
and \(T_e=\GL_1(q^e)\) if \(e\) is even.
Its determinant map onto \(\GU_1(q)\) is surjective.
For odd \(e\), the exponent on a norm-one element is the
product
\[
 \frac{q^e+1}{q+1}\frac{q^e-1}{q-1};
 \]
the second factor is \(1\) modulo \(q+1\).
For \(e=2d\), the action on a space and its dual has determinant
\[
 \operatorname{Norm}_{\F_{q^e}/\F_{q^2}}(x)^{1-q}
      =x^{-(q^e-1)/(q+1)}.
 \]
This proves surjectivity in both cases.  In the linear case it
is the ordinary norm map.  Since \(\ell\nmid q-\epsilon\),
surjectivity already holds on the \(\ell'\)-part.

Consequently, for \(L=\widetilde L\cap G\),
\begin{equation}
 L=A\times K_0,\qquad
 A=(T_e)_\ell^w,\qquad
 K_0=\bigl(\GL_r^\epsilon(q)\times(T_e)_{\ell'}^w\bigr)
          \cap G.                                  \label{eq:a-A9}
\end{equation}
There is no augmentation relation on \(A\).
The \(e\)-core character has defect zero; no nontrivial
determinant twist can fix its product with the trivial
active-torus line, because the latter determinant is onto.
Cyclic Clifford theory therefore makes its restriction
\(\kappa_0\) to \(K_0\) irreducible and defect zero.
It is invariant under the actual relative normalizer and
the source field--graph action.
Distinct independent coordinate weights give
\begin{equation}
 C_G(A)=L,\quad N_G(A)=N_G(L)=M,\quad
 C_{M/K_0}(A)=A.                                    \label{eq:a-A10}
\end{equation}
The relative phase group is \(C_e\), acting faithfully on each
coordinate; its order is prime to \(\ell\).
Genuine odd-order block permutations give
\(D=A\rtimes P\), \(P\in\Syl_\ell(S_w)\).
They have determinant one and are isometries in the unitary
model.  The actual source pair and the degree calculation of
Proposition~\ref{prop:a-packets} prove that \(D\) is a
global defect.  Lemma~\ref{lem:a-coordinate} gives
\(N_G(D)\leq M\).

We verify the whole ordinary regular restriction.
The determinant group \(\widetilde G/G\) has \(\ell'\)-order.
A nontrivial determinant line changes the central
\(\ell'\)-semisimple label of a regular unipotent block.
Lemma~\ref{lem:a-fourier} therefore identifies that
whole block algebra with its lower block algebra.  The same
argument applies locally, since the active torus detects
every determinant line.  Moreover, if the quotient has order
\(m\), its Fourier homogeneous central unit \(u\), normalized
by \(u^m=E\), gives
\[
 \cO\widetilde G E\simeq\cO G E\otimes\cO C_m.
 \]
In particular every covering block in every intermediate
regular group is regular-invariant.
For \(\ell\geq5\), these are the additional block hypotheses
of \cite[Corollary~6.1]{BS20}; its condition
\(\ell\nmid3q(q-\epsilon)\) is satisfied.
For the strengthened conclusion we use the inputs of that proof.
The bijection in \cite[Theorem~5.6]{BS20} preserves the whole
ordinary central character, all determinant lines, and the
specified induced block.  Since the determinant quotient has
\(\ell'\)-order and Fourier restriction is irreducible, its
height-zero domain is exactly the union of all regular fibres
over the lower height-zero set.  Thus no additional upper
characters are omitted.  The actual local inertia factorization
and extension are \cite[Theorem~1.2(b), Corollary~4.7]{BS20};
the global statements are \cite[Theorem~4.1]{CS17A}.
Here the automorphism group is the actual image \(E_0\) in
\cite[Theorem~1.2]{BS20}, so the return relation of a rational
torus, including a unitary graph return, is already imposed.
The regular block invariance just proved and Harris--Kn\"orr give
every intermediate block anchor exactly as in
\cite[Proposition~4.2, equation~(4.2)]{CS15}.
The twist-equivariant upper bijection supplies the common
cross-factor lines of Lemma~\ref{lem:a-natural-criterion}.
Its other hypotheses are the common actual defect established
above, the cyclic determinant quotient, and the actual ambient
centralizer identified in \cite[Section~3.2, equation~(3.1)]{CS17A}.
Consequently that lemma supplies the strong natural-cover system
and every ordinary intermediate coefficient.  This argument
uses neither universality of the natural cover nor the simple-group
conclusion of \cite[Corollary~6.1]{BS20} as a substitute for these data.

For \(\ell=3\), \(e=2\).
Use Proposition~\ref{prop:a-full-linear} instead.
In particular, \eqref{eq:a-C2} supplies the same-core ordinary inverse
for every \(t\), and the full regular ambient uses the actual
quadratic return described there.
In the unitary nonmatching case the geometric parameter is
\(\operatorname{ord}_3(q)=1\); the algebraic source is a
one-split Levi with ordinary cuspidal \(2\)-core.
The source therefore satisfies the algebraic cuspidality hypothesis.
Fourier restriction supplies the full regular fibre and
every diagonal intermediate block anchor, by the same
Harris--Kn\"orr argument.
The natural-cover criterion gives the strong lower map to \(M\)
also at three.

Finally apply Theorem~\ref{thm:normal-source} to \eqref{eq:a-A9}--\eqref{eq:a-A10},
with \(\kappa_0\), once in the full automorphism stabilizer.
It refines \(M\) to \(N_M(D)=N_G(D)\).
Here \(Z(G)\) is an \(\ell'\)-group, lies in \(K_0\), and is
killed by the unipotent source; perform the construction on
the prescribed central quotient first.  Composition gives
the required exact endpoint and all ordinary upper maps.

\subsection{All blocks and strict dimension induction}

We prove the type-\(A\) assertion simultaneously for every
field and sign by induction on \(n\).
For a non-strictly-quasi-isolated parameter, choose the
proper rational total-centralizer Levi.
Its derived factors have natural dimension less than \(n\).
Apply Theorem~\ref{thm:levi-assembly}, including its actual
central multiplication and moving block inertias, then
Lemma~\ref{lem:a-natural-jordan-transfer}.
Thus the proper-Levi step uses the actual natural-cover
criterion even when the natural group is not universal.
For universal covers it also verifies the all-ordinary
source hypotheses of \cite[Theorem~2.12]{Ruh22JD}.

We give the additional strictly quasi-isolated step.
Let \(s\ne1\) be a strictly quasi-isolated semisimple
\(\ell'\)-element of the projective dual.
Its rational component group has order \(m\) dividing
\(\gcd(n,q-\epsilon)\), and \(m\) is prime to \(\ell\).
Indeed, for a lift \(s_0\), choose an \(\ell'\)-integer \(k\)
with \(s_0^k=zI\).  A scalar component \(s_0\mapsto cs_0\)
satisfies \(c^k=1\), which proves the prime assertion.
Choose a prime \(r\mid m\).
\cite[Lemmas~6.1--6.2]{Ruh22QI} gives a proper Levi \(L'\)
and an actual group \(N'\), with
\[
 N'/L'\simeq C_r.
 \]
Its derived natural factors have dimension \(n/r<n\).
The original Jordan Levi \(L\) lies in \(L'\), and the
actual defect \(D\) lies in \(L\), because the component
extension has \(\ell'\)-order.
The induction hypothesis and Theorem~\ref{thm:levi-assembly}
give the complete source system on \(L'\).

There are three covering situations.  If a covered block \(c_1\) is stable and has one
cover, \cite[Proposition~1.12]{Ruh22JD} gives the selected
block of \(N'\).  If it has \(r\) covers, retain all their
ordinary colours and the particular cover selected by the
Jordan equivalence; the source subgroup is the one specified
in \cite[Definition~10.5]{Ruh22QI}.
If \(c_1\) moves, its inertia is \(L'\); use Fong--Reynolds
globally and locally.  Brauer's first main theorem identifies
the actual local block inertia, and
\cite[Theorem~3.14]{NS14} induces the associated systems at
every intermediate ordinary group.  The block Frattini factorizations are obtained in these inertias
by correcting conjugate defect groups.

The hypotheses on the local geometric module are as follows.
In the untwisted nonmatching case,
\(\ell\nmid2|H^1(F,Z(\bG))|\); use
\cite[Theorem~9.2]{Ruh22QI}.
There are two rational Levi possibilities.  If \(L'\) is one-split,
its defining complex is the permutation module and its Brauer quotient
is the local module of \cite[Lemma~8.3]{Ruh22QI}.  If \(L'\) is not
one-split, \cite[Lemma~6.11]{Ruh22QI} gives the abelian ambient quotient;
Lemmas~8.2--8.3 then give the same local extension.  Untwistedness of
\(G\) alone does not imply that this rational Levi is one-split.
In the matching case the source on the original \(L\) is a
central \(\ell'\)-twist of a principal source, so \(D\) is
Sylow in this original \(L\).  The actual equality
\[
 N_{\widetilde N'}(D)\,\widetilde L'=\widetilde N'
 \]
then follows from the normalizer factorization and Sylow
Frattini in \(L\), and verifies the generation condition
of Lemma~8.2.
For the twisted nonmatching case,
\cite[Theorem~10.6]{Ruh22QI} applies with \(Q=D\);
the extra generation condition of Lemma~8.2 is explicitly
an untwisted condition.

We spell out the upper maps used here.  On an inertia subgroup
\(J\) of a source character \(\theta\), choose the associated
projective systems \(\mathcal P_\theta\) and
\(\mathcal P_{\phi(\theta)}\) with their common factor set
\(\alpha\).  For every irreducible ordinary projective coefficient
\(\mathcal R\) of factor set \(\alpha^{-1}\), set
\[
 \operatorname{tr}(\mathcal P_\theta\otimes\mathcal R)
  \longmapsto
 \operatorname{tr}(\mathcal P_{\phi(\theta)}\otimes\mathcal R),
\]
and then apply ordinary Clifford induction to \(J\).
Restriction to the lower group recovers the source orbit and division
by the associated system recovers \(\mathcal R\); hence this map
and its inverse are defined on the whole ordinary fibre.
Do this on all covered block colours before choosing the particular
Jordan cover.  In the multiple-cover case, this also supplies the
characters of \(\widetilde N'\) above \(T=L'\), not only those
of \(\widetilde T\).  In the moving case, the same construction is
made in the block inertia and is then induced on both sides.
The block-triple relation on that inertia, followed by
\cite[Theorem~3.14]{NS14}, preserves the chosen induced block.
Thus the domain is exactly
\[
 \Irr(\widetilde N'\mid\Irr_0(T,\widehat c)),
\]
as required by the published
\cite[Theorem~10.6(i)]{Ruh22QI}.

Multiplying \(\mathcal R\) by a quotient line proves covariance for
every ordinary line.  The matched scalar on the full regular centre
proves the central-character clause.  A genuine extension is precisely
an appropriate degree-one coefficient, and is therefore transported as
a genuine extension.  Finally the common block-triple relation supplies
the block equality for every coefficient and each Clifford
correspondent; in the matching or twisted case it in particular gives
the top regular-block equality in
\cite[Theorem~10.6(iii)]{Ruh22QI}.
These are the three actual hypotheses of the cited reduction, including
upper characters of positive height.
If \(R\) and \(R_D\) denote the actual global and local
ordinary Jordan maps, the result is
\begin{equation}
 \Omega=R_D\phi R^{-1},\qquad
 \Omega^{-1}=R\phi^{-1}R_D^{-1}.                     \label{eq:a-A11}
\end{equation}
The same-complex Brauer comparison supplies its prescribed
regular block anchor. The strong quotient follows from
\cite[Theorem~9.1]{Ruh22QI} for universal covers and from
the natural-cover construction above for the exceptional
natural parameters.

We finish the small natural boundaries of this induction.
The nonperfect leaves are
\(\SL_2(2)=\SU_2(2)=S_3\),
\(\SU_3(2)=3^{1+2}:Q_8\), and
\(\SL_2(3)=\SU_2(3)\).
For the first two, three is the only odd nondefining divisor
of the order, and their Sylow three-subgroups are normal and
therefore characteristic.  Each centralizer of that subgroup
is a three-group, so each group has one three-block, of full
defect.  Its actual defect normalizer is the whole group.
Globally and locally take the identical
associated projective system in every actual factor ambient;
the same ordinary coefficients then give the identity on
every regular fibre, with every central scalar and return
operator retained.  This supplies full natural-group data.
The last group has order \(24\), so no odd nondefining prime
divides its order.  At every such prime all its blocks have
defect zero, and the same identity construction applies with
\(D=1\).  Primes not dividing the orders of the first two
groups are handled identically.  When a subsequent regular
extension has a larger defect, the second stage of
Theorem~\ref{thm:levi-assembly} passes from the normalizer of
the natural factor defect to the actual enlarged defect
normalizer; it is not identified with the whole regular group.
The exceptional natural type-\(A\) parameters are
\[
 \SL_2(4),\ \SL_3(2),\ \SL_2(9),\ \SL_4(2),\
 \SU_4(2),\ \SL_3(4),\ \SU_6(2),\ \SU_4(3).
 \]
At \(\ell\geq5\) their relevant natural Sylow subgroups are
cyclic, as follows from their group orders.
The kernel from their universal cover has only prime
divisors \(2,3\).  For its \(\ell'\)-kernel \(Y\),
\(\cO Ue_Y\simeq\cO(U/Y)\), with commuting Brauer maps.
The unique Sylow subgroup above a lower defect gives the
actual quotient normalizer, so the prescribed strong
central quotient in the cyclic theorem
\cite[Theorem~1.1 and Definition~7.2(iii)]{KS16Cyclic}
supplies the natural system at the actual defect normalizer.
At three the matching cases were proved above.
\(\SL_4(2)=\GL_4(2)\) is the nonmatching case with weight
at most two; \(\SL_2(4)\) and \(\SL_3(2)\) use their
cyclic universal-cover systems with central \(2\)-kernel.
For \(\SU_4(3)\) and \(\SL_2(9)\), three is defining.
Finally, at the remaining exceptional matching parameters
the strictly quasi-isolated component order divides
\(\gcd(n,q-\epsilon)\in\{1,3\}\) and is prime to three,
so is \(1\); their nonunipotent blocks enter the proper
Levi step through Lemma~\ref{lem:a-natural-jordan-transfer}.
This includes the noncyclic source in \(\SU_6(2)\) at three:
an order-five label has the four-dimensional unitary torus
\(T_4\), of order \(2^4-1=15\), and a two-dimensional
unitary residual space.  Its actual finite Levi is
\[
 L=\{(x,g)\in T_4\times\GU_2(2):
                         \det(x)\det(g)=1\}.
\]
The torus determinant is onto \(C_3\), and
\(\GU_2(2)\simeq C_3\times S_3\); eliminating the torus
\(3\)-part identifies \(L\) with \(C_5\times\GU_2(2)\).
Central Jordan twisting, \cite[Proposition~1.3.2(ii)]{Enguehard13},
identifies the source block as a nontrivial order-five line
on \(C_5\) tensored with the unique three-block of
\(\GU_2(2)\).  The latter uniqueness follows from
\(\GU_2(2)=C_3\times S_3\) and the normal self-centralizing
Sylow three-subgroup of \(S_3\).  Thus the source has
normal defect \(D=C_3^2\) and \(N_L(D)=L\).
It has the identity full ordinary system in every actual
source-block inertia, since this Sylow subgroup is
characteristic in \(L\); the lower and upper matrices and
all specified blocks are literally the same on both sides.
The smaller natural factor
\(\SU_2(2)=S_3\) has the identity system proved above;
Levi assembly retains the determinant \(3\)-quotient and
its full ordinary fibres.  The new transfer lemma supplies
the global ordinary extensions, every regular-inertia block
anchor, and the prescribed quotient for this block.
Thus this boundary is not reduced to a cyclic-defect claim.
This terminates the induction and proves the assertion for every
natural group.  For the eight simple groups with exceptional Schur
multipliers, the all-prime iAM input is recorded explicitly in
\cite[Section~6.1]{CS15}.  Thus the natural-group argument is not used
to discard an extra Schur kernel.  Together with that input, the
construction proves Theorem~\ref{thm:type-a}.

\section{Types \texorpdfstring{$B$ and $C$}{B and C}}
\label{sec:bc-reconstruction}

Write $G=\mathbf G^F$, where $\mathbf G$ is simply connected of
type $B_n$ or $C_n$, and put $q=p^f$.  In this section $\ell$ is odd
and $\ell\ne p$.  The notation $\widetilde G$ always denotes a regular
embedding of this natural group.  In particular, an exceptional
covering group is not silently identified with $G$.
In even characteristic the natural groups of types $B_n$ and
$C_n$ are identified by their standard exceptional isogeny,
which commutes with the defining Frobenius; we use the type-$C$
description for this finite group.

The case $q$ odd and $\ell\geq5$ is
\cite[Theorem~9.12]{BR23}.  The proof below treats the remaining
case $\ell=3$, and also type $C$ in even characteristic.  The two
normalizers used below are distinguished throughout: first
$N_G(A)$, where $A$ is the characteristic abelian subgroup of a
defect group, and finally the actual normalizer $N_G(D)$.
Defect-zero blocks use the identity correspondence and will be
omitted from the source-normalizer arguments.

\subsection{Central defect, ordinary packets, and integral returns}

The global use of Proposition~\ref{prop:classical-packets} is in
the connected-centre regular group, separately for each covering
source block.  Its derived algebraic group is simple.  The natural
group's lower correspondence is then obtained by the block criterion;
we do not apply a connected-centre statement directly to $G$.
Here is the source information used in that construction.
If $(\mathbf L,\lambda)$ is the relevant $e$-cuspidal
source, $A=Z(L)_\ell$, $C_G(A)=L$, and
\begin{equation}
 Z(C_{L^*}(s))_\ell=Z(L^*)_\ell,                 \label{eq:bc-new-center}
\end{equation}
and the actual decomposition $L=A\times O^\ell(L)$ and full
central duality below hold, its source block $c$ has central
defect $A$.  For every
$t\in Z(L^*)_\ell$ put $\theta_t=\lambda\widehat t$ and
$W_t=N_G(L,\theta_t)/L$.  Clifford theory gives the local
parameters $(t,\eta)$, $\eta\in\Irr(W_t)$.  On each regular
covering source, the packet proposition gives the corresponding
global parametrization with its regular versions of these parameters.
Height zero on both sides is precisely
\begin{equation}
 [W_1:W_t]_\ell\eta(1)_\ell=1.                \label{eq:bc-new-height}
\end{equation}
The conclusion is used separately for each prescribed regular
covering source, with its own Brauer pair.

Here are the hypotheses that make this input applicable at three.
The classical groups have good prime $3$, the Mackey formula in
\cite[Assumption~2.2.3]{Enguehard13} holds for their Levi subgroups,
and no rational factor of type ${}^3D_4$ occurs.
Thus \cite[Theorem~A(e)]{KM15} applies.  The ordinary block
identification, including the series $st$ with $t$ of $3$-power
order, is \cite[Proposition~2.3.6, especially (2.3.6.2)--(2.3.6.3)]
{Enguehard13}; it is not an inference from the cardinalities of
the two character sets.  The equivariant choice of the ordinary
series bijections and its covariance under central twisting are
the inputs from \cite[Theorems~3.2 and~3.4, Lemmas~3.5--3.7]{Rossi25}
already recorded in Proposition~\ref{prop:classical-packets}.

The following observation removes an unnecessary assertion about
the order of a scalar factor set in the type-$B$ argument.

\begin{lemma}\label{lem:bc-new-integral-untwisting}
Let $K\lhd K\rtimes P$, let $P$ be a finite $\ell$-group, and let
$\kappa\in\operatorname{dz}_\ell(K)$ be $P$-invariant.  Suppose
that $\kappa$ has an ordinary extension to $K\rtimes P$.  Then
the crossed product of $\mathcal OKb_\kappa$ by the actual action
of $P$ is a matrix algebra over $\mathcal OP$.  The same conclusion
with $\mathcal O[A\rtimes P]$ holds after adjoining a central
$\ell$-group $A$ on which $P$ acts.
\end{lemma}

\begin{proof}
Choose a splitting complete discrete valuation ring $\mathcal O$
with fraction field $\mathcal K$.  The defect-zero algebra is
$\mathcal OKb_\kappa\simeq M_d(\mathcal O)$.  Each automorphism
induced by $x\in P$ is inner, so choose a matrix
$U_x\in\operatorname{GL}_d(\mathcal O)$ implementing it, with
$U_1=1$.  Write
$U_xU_y=\alpha(x,y)U_{xy}$, where
$\alpha(x,y)\in\mathcal O^\times$.
The assumed ordinary extension says that this factor set is a
coboundary in $\mathcal K^\times$: there are
$\beta(x)\in\mathcal K^\times$, $\beta(1)=1$, for which
$\alpha(x,y)=\beta(x)\beta(y)\beta(xy)^{-1}$.
Applying the valuation gives
$v\beta(xy)=v\beta(x)+v\beta(y)$.
A homomorphism from the finite group $P$ to $\mathbb Z$ is zero.
Thus every $\beta(x)$ is a unit.  Rescaling $U_x$ by
$\beta(x)^{-1}$ untwists the crossed product over $\mathcal O$.
The matrices act trivially on $A$, and the assertion with $A$
follows by retaining the given action of $P$ on its group algebra.
\end{proof}

This lemma is only an integral block and defect calculation.
The equivariant ordinary correspondence below continues to use
the extension maps provided by the cited normalizer results;
no equivariance of an arbitrarily selected coboundary is assumed.

\subsection{The terminal symplectic sources}

Let $G=\operatorname{Sp}_{2n}(q)$ and
$e=\operatorname{ord}_\ell(q)$,
$d_0=e/\gcd(e,2)$, $\epsilon=(-1)^{e+1}$.
For $q$ odd we need the quasi-isolated $3$-blocks; for $q$ even
the terminal blocks are unipotent.  Their sources have
\begin{equation}
 L=\operatorname{Sp}_{2r}(q)\times T^w,
 \qquad |T|=q^{d_0}-\epsilon,
 \qquad A=T_\ell^w.                              \label{eq:bc-new-C-source}
\end{equation}
At $3$ one has $d_0=1$.  The two eigenspaces of a quasi-isolated
dual involution give orthogonal factors of types $B$ and $D$.
An $e$-cuspidal residual symbol has no removable $e$-hook or
$e$-cohook.  A residual split or nonsplit $SO_2$ with nontrivial
$\Phi_e$-part is therefore excluded.  All other residual centres,
component groups, and central-isogeny discrepancies have order
a power of two.  This proves \eqref{eq:bc-new-center}.
For $q$ even the dual centre is connected and the only
quasi-isolated terminal label is $1$; the same equality follows
from the unipotent $e$-cuspidal degree formula.

The decomposition in \eqref{eq:bc-new-C-source} gives
\[
 L=A\times K,\qquad
 K=\operatorname{Sp}_{2r}(q)\times(T_{\ell'})^w=O^\ell(L),
 \qquad \lambda=1_A\otimes\kappa,
 \quad \kappa\in\operatorname{dz}_\ell(K).
\]
The residual group is generated by elements of defining-prime
power order, so has no nontrivial $\ell$-group quotient.
Central defect gives the stated defect-zero degree on $K$.
For a regular covering source, the derived centres and the
central-isogeny kernel and cokernel have $2$-power order;
hence the same canonical splitting exists at every odd $\ell$.
The duality on each cyclic torus is perfect on its $\ell$-part,
and these $2$-power isogenies preserve it.  Thus the dual central
$\ell$-group parametrizes all of $\Irr(A)$, also for every
regular covering source.  These are the additional decomposition
and duality hypotheses of the packet proposition.

The individual coordinates of $A$ have different kernels on
the natural module.  Since $\ell$ is odd, a nontrivial coordinate
character is different from its inverse.  Consequently
\begin{equation}
 C_G(A)=L,
 \qquad N_G(A)=N_G(L).                           \label{eq:bc-new-normalizer}
\end{equation}
The $\ell$-part of the relative source group is a group of
permutations of equal coordinates.  These permutations have
genuine representatives in $G$.  If $P$ is its Sylow
$\ell$-subgroup, a maximal source pair therefore has
\begin{equation}
 D=A\rtimes P.                                  \label{eq:bc-new-defect}
\end{equation}
The defect-zero residual character is fixed, and tensor
permutation operators provide its ordinary extension across
$P$.  Lemma~\ref{lem:bc-new-integral-untwisting} verifies the
integral defect calculation.

The full coordinate module proves that $A$ is the unique maximal
abelian normal subgroup of $D$.  Indeed, if an abelian normal
subgroup has an element inducing a nonidentity permutation $x$,
normality and commutativity imply $(x-1)^2A=0$.  A nontrivial
cycle of an odd-order permutation has length at least three;
on three consecutive coordinate basis vectors its second
difference is nonzero, including in characteristic three.
Thus every abelian normal subgroup is contained in $A$.
In particular $A$ is characteristic in $D$ and
$N_G(D)\leq N_G(A)$.

The source Brauer pair $(A,c)$ belongs to
$B=b_G(\mathbf L,\lambda)$ by
\cite[Proposition~2.1.6]{Enguehard13}.  Its extension to a maximal
pair is the one in \eqref{eq:bc-new-defect}; the self-centralizing
pair construction in the proof of \cite[Proposition~3.10]{KM15}
requires only good $\ell\geq3$ here.  It does not require the
additional large-prime assumption used for the final Cabanes
assertion in the older source quoted there: the preceding
coordinate argument proves that assertion directly.
Uniqueness of inclusion of Brauer pairs and
\cite[Lemma~3.9]{KM15} identify the same source orbit globally
and locally.  This also identifies the block used in
\eqref{eq:bc-new-height}.

For completeness, no unproved ordinary correspondence for
strict type $D$ is being used inside this calculation.
Only unipotent residual symbols enter the Jordan source.
A degenerate symbol with a one-hook or one-cohook core has
equal rows consisting of consecutive initial entries and hence
rank zero.  Thus in the $e=1,2$ core used here no positive-rank
degenerate mark is discarded.  The ordinary series correspondence
is the connected-centre classical one stated above.

\subsection{The complete local characters in type \texorpdfstring{$C$}{C}}

Put $N=N_G(L)$ and $\widetilde N=N_{\widetilde G}(L)$.
The source characters in $c$ are all the
$\theta_t=\lambda\widehat t$ in the packet, not merely the
canonical character $\lambda$.  Tensoring by a central line
preserves $e$-cuspidality, so each $\theta_t$ is in the domain of
\cite[Theorems~1.1 and~1.2]{Brough22}.
Those theorems have no restriction $\ell\geq5$ and allow both
odd and even defining characteristic.

Theorem~1.2(a) gives an equivariant extension map for
$\Irr(L)$; Theorem~1.2(b) gives invariance of the relative
characters over the regular relative inertia subgroup.
The required multiplicity-one restriction follows from
\cite[Remark~4.6(b)]{BR23}, whose hypothesis excludes type
$D_{2m}$ and therefore holds here.
Theorem~1.1 applies to each complete local character
\begin{equation}
 \psi_{t,\eta}=\operatorname{Ind}_{N_{\theta_t}}^N
       \bigl(\Lambda(\theta_t)\eta\bigr).        \label{eq:bc-new-local-character}
\end{equation}
It supplies a regular conjugate with the diagonal--field
stabilizer factorization and a genuine extension to the full
field inertia.  In particular, the $\ell$-part of a field
automorphism group has not been removed.

We spell out why all these choices are compatible with the
prescribed block.  The distinguished constituent of multiplicity
one and unique degree in
\cite[2.4.1]{Enguehard13}, together with
\cite[Proposition~2.4.2(a)]{Enguehard13}, gives
\begin{equation}
 (N\widetilde L)_\lambda=N_\lambda\widetilde L_\lambda.
                                                               \label{eq:bc-new-nonfusion}
\end{equation}
For odd $q$, the global diagonal--field factorization is
\cite[Theorem~3.1]{CS17C}.  For even $q$ there is no diagonal
outer action, so this factorization is immediate; the field
inertia quotient is cyclic.  The distinguished-degree argument
in \cite[Corollary~4.3]{BR23}, with the good-prime block
uniqueness just proved, therefore chooses $\lambda$ with
$(\widehat N\widetilde L)_\lambda=
\widehat N_\lambda\widetilde L_\lambda$.
Since $N\cap\widetilde L=L$, equation
\eqref{eq:bc-new-nonfusion} and block uniqueness imply
\begin{equation}
 \widetilde L_B=\widetilde L_\lambda.             \label{eq:bc-new-block-inertia}
\end{equation}
Every element of this group centralizes $A$, and consequently
fixes every $\theta_t$ in $c$.
The proof of \cite[Proposition~4.7]{BR23} now adjusts
$\eta$ by a $\widetilde L_{\theta_t}$-conjugation.
This conjugation remains in $\widetilde L_B$ by
\eqref{eq:bc-new-block-inertia}.  Thus the preferred complete
character can be selected inside the required block orbit.
Its inertia quotient over $N$ is cyclic, so this preferred
character also has a genuine extension to the full field
inertia.  Thus changing to the block-preserving representative
does not discard the extension requirement.

Use this same extension map to construct its regular companion
$\widetilde\Lambda$ as in the proof of
\cite[Theorem~4.2]{CS19}.  A regular character above $\theta_t$
and $\Lambda(\theta_t)$ have a common extension on their common
inertia; induction gives $\widetilde\Lambda$.  This construction
is equivariant and commutes with multiplication by every member
of $\Irr(\widetilde N/N)$.  It is not a second independent choice
of local extensions.

For each specified covering source block $\widetilde c$, match
the regular global and local characters with equal
$(\widetilde\theta,\widetilde\eta)$ parameters.  Their restrictions
to $Z(\widetilde G)$ agree, and all quotient-line twists commute
with this matching.  The common Brauer pair above
$(A,c)$ identifies its local covering block $\widetilde b$
and gives
\begin{equation}
 \widetilde b^{\widetilde G}=\widetilde B.         \label{eq:bc-new-upper-block}
\end{equation}
The assertion is made separately for each covering source;
it is stronger than preservation of a union of covering blocks.
Lemma~\ref{lem:classical-regular-height} identifies these sets
with the entire ordinary fibres above lower height-zero
characters, because
$\widetilde G/GZ(\widetilde G)$ is a $2$-group.

Apply the block criterion to the relevant regular and field
orbit of blocks, transporting their maximal Brauer pairs to
the fixed subgroup $D$.  Since $A$ is characteristic in $D$,
the same transporters act on $N_G(A)$ and its corresponding
blocks.  These facts verify every part of
\cite[Theorem~2.4]{BS20}: cyclic regular quotients give the
regular inertia extensions in (i); the common parameter map,
central scalars, \eqref{eq:bc-new-upper-block}, and all linear
twists give (ii); \cite[Theorem~3.1]{CS17C} and cyclic field
inertia give (iii); the complete-character assertion of
\cite[Theorem~1.1]{Brough22} and the block-preserving choice above
give (iv); and the relevant outer group is abelian, giving (v).
Proposition~2.5 of the same paper gives the block-triple relation
on the central quotient belonging to the particular character.
Theorem~\ref{thm:upgrade} then gives the full ordinary systems
used in the subsequent Levi assembly.

For $q$ even and $n\geq4$, the natural group is centreless and
the field group is cyclic, so the same argument applies without
a diagonal obstruction.  For $n=2,3$, use instead the actual
normalizer bijections in \cite[Theorem~5.7]{SF14}; this retains
the exceptional graph--field automorphism when $n=2$.
The exceptional universal covers $6.A_6$ and $2.\operatorname{Sp}_6(2)$
are covered explicitly by \cite[Theorem~5.8]{SF14}.
The trivial central sector gives the natural
$\operatorname{Sp}_6(2)$ system.  For the centreless natural
groups in these ranks the outer group is cyclic, including
the exceptional graph--field generator in rank two.
Proposition~\ref{prop:cyclic-outer-endpoint} therefore supplies
the full ordinary relation from these actual-normalizer
bijections.  A regular embedding in characteristic two is
the product with its regular centre, so adjoining the same
central line on both sides gives every ordinary regular fibre.
An actual factor $\operatorname{Sp}_4(2)$ occurring inside a
Levi uses its inherited algebraic action, not the full
automorphism group of its derived simple quotient.

\subsection{Isolated type \texorpdfstring{$B$}{B} at three}

Let $G=\operatorname{Spin}_{2n+1}(q)$, with $q$ odd and
$3\nmid q$.  In \cite[Table~1 and Lemma~5.1]{BR23},
$d_0=\operatorname{ord}_3(q^2)=1$.  Consequently only the
following two source shapes occur:
\begin{center}
\begin{tabular}{lll}
dual connected centralizer & derived source & coordinate multiplicity\\
$C_k(q)C_{n-k}(q)$ & $B_m$ & $1$\\
$C_{n/2}(q^2)$ & $B_mA_1^r$ & $2$.
\end{tabular}
\end{center}
The third line of that table requires even $d_0$ and is absent.
In the second line, an $A_1$ factor has roots
$\pm(e_{2i}-e_{2i-1})$ and central coordinate
$z_{2i}=z_{2i-1}$.  This is why the actual weight multiplicity
is two.  Since $3\nmid2$, it causes no loss of a toral
coordinate or of the central-defect equality
\eqref{eq:bc-new-center}.

All derived centres and rational central-isogeny discrepancies
in these sources are $2$-groups.  The central $3$-group
$A=Z(L)_3$ maps isomorphically to the $3$-part of the
abelianization.  Its canonical retraction gives
$L=A\times K$, and
$\lambda=1_A\otimes\kappa$ with
$\kappa\in\operatorname{dz}_3(K)$.
Here $K=O^3(L)$, since the derived factors are generated by
defining-prime elements and the remaining torus in $K$ has
order prime to three.  The cyclic torus dualities, unchanged
by the $2$-power isogenies, identify the whole dual central
three-group with $\Irr(A)$.  This also verifies the packet
hypotheses in each connected-centre regular covering source.
The coordinate argument proves
\eqref{eq:bc-new-normalizer}; it also remains valid through
the Spin cover, since the commutator of an odd-order element
with a centralizing lift cannot be a nontrivial central
involution.

We use the actual normalizer and the actual extension maps in
\cite[Sections~6--9]{BR23}.  Their applicability at $3$ can be
checked before invoking any of that paper's final theorems.
The construction of $V'$, $H'$ and its Weyl image is a root-group
calculation.  Proposition~8.4 and its following observation give
$H'\cap L\leq Z(L)$.  Lemmas~9.3--9.6 identify the action as
\begin{equation}
 \bigl(\operatorname{SL}_2(\epsilon q^{d_0})
             \rtimes\langle c'_1H'\rangle\bigr)\wr S_r
             \ \times B_m(q),                   \label{eq:bc-new-B-action}
\end{equation}
with the full Frobenius action on the factors; the residual
$B_m(q)$ is fixed by $V'$.  Proposition~9.2 extends the central
characters on $H'$, and Propositions~9.7--9.8 extend the source
characters by these actual tensor and wreath-product actions.
They use $A(\infty)$ for the ordinary characters of
$\operatorname{SL}_2$ and $B_m$, the latter supplied by
\cite[Theorem~3.10]{CS19}.  A rank-one residual factor uses
the type-$A$ input and a rank-zero factor uses the identity.
None of these steps uses $\ell\geq5$.

In the second source shape, \cite[Lemma~6.1 and Remark~6.2]{BR23}
give $\widetilde L_\lambda=LZ(\widetilde G)$ and
$W(\theta)=W(\widetilde\theta)$ for each $\theta\in\Irr(c)$.
Thus the relative-character requirement of Assumption~4.5(ii)
is the identity, for both central characters of the Spin kernel.
We extend Proposition~9.8 to this specified source block using
that equality.  No assertion that Remark~6.2 applies to every
block of $L$ is needed.  For the toral source, the construction
in \cite[Remark~9.11]{BR23} uses \cite[Section~5.D]{CS19} and
gives the same two requirements of Assumption~4.5.

The relative Sylow $3$-subgroup consists of permutations:
the remaining coordinate factors have order two because
$d_0=1$.  Its inverse image in the finite Tits group has a
normal $2$-kernel, so Schur--Zassenhaus gives a genuine subgroup
$P$.  By \eqref{eq:bc-new-B-action} it permutes equal $A_1$
factors and coordinates, and fixes the $B_m$ factor.
The extension map just constructed gives an ordinary extension
of $\kappa$ across this actual $P$.
Lemma~\ref{lem:bc-new-integral-untwisting} therefore proves
\eqref{eq:bc-new-defect} integrally, without an unproved claim
that an arbitrary intertwiner factor set has $2$-power values.
The coordinate proof again makes $A$ characteristic in $D$.

The rest of the block-criterion verification is now the one
given above, with \cite[Theorem~3.10]{CS19} replacing
\cite[Theorem~3.1]{CS17C}.  In particular we use the same
distinguished source constituent, nonfusion, regular extension
map, every ordinary regular fibre, and the individual
covering-block equality \eqref{eq:bc-new-upper-block}.
This proves the strong iAM relation relative to $N_G(A)$
for each isolated type-$B$ block at $3$.

\subsection{Terminal blocks at the actual defect normalizer}

We complete the terminal construction before using it in a Levi
subgroup.  In both source shapes already proved, put
\[
 L=C_G(A)=A\times K,\qquad K=O^\ell(L),\qquad M=N_G(A),
 \qquad I=M_\kappa.
\]
The group $A$ is characteristic in the actual defect $D$, and
$K$ is characteristic in $C_G(A)$.  Thus both are preserved by
the full block-and-defect stabilizer.  In $I/K$, the image of
$A$ is a normal self-centralizing $\ell$-subgroup: if an element
centralizes it modulo $K$, its commutators with $A$ lie in
$A\cap K=1$, so it belongs to $C_G(A)=L$.
The source character $\kappa$ has defect zero.  These are all
the hypotheses of Theorem~\ref{thm:normal-source}, with normal
source group $K$ and base group $M$.

The unique source block in $I$ and its Fong--Reynolds block in
$M$ are the blocks identified by the actual source Brauer pair
above.  Applying that theorem in
$M\operatorname{Aut}(G)_{B,D}$ gives the full block relation
from this block of $M$ to its Brauer correspondent in
\[
                           N_M(D)=N_G(D).
\]
The equality follows from the characteristic property of $A$.
The incoming global correspondence and this outgoing relation
therefore have exactly the same middle group and block.
Since $Z(G)$ has order at most two and is contained in $K$,
the quotient clause of the source theorem applies to
$Z(G)\cap\ker\chi$.  Inflate both relations to the same
middle triple and compose.  This proves the strong relation
on that prescribed central quotient.  Applying the same
ordinary coefficients in the regular ambient also gives every
ordinary regular fibre, every quotient-line twist, and the
specified covering-block equality at its Clifford inertia.
The terminal natural-group systems now have the actual
normalizer endpoint required by Levi assembly.

\subsection{Full linear and unitary factors at all odd primes}

\begin{lemma}\label{lem:bc-all-odd-linear}
Let $R=\operatorname{GL}_m^\epsilon(Q)$ and let $\ell\nmid Q$
be odd.  Each block of $R$ has a height-zero correspondence
to its actual defect normalizer with full ordinary systems in
its actual algebraic, regular, field and graph ambient.  These
systems preserve all central scalars, quotient-line twists,
and specified regular Clifford-inertia blocks, including in
products with actual Frobenius returns.
\end{lemma}
\begin{proof}
For $m=1$ use the identity system on the torus.  For $m\geq2$,
realize the algebraic group with fixed group $R$ as the Levi
\[
       g\longmapsto\operatorname{diag}(g,\det(g)^{-1})
\]
of type $A_m$.  In the unitary case take the orthogonal sum
of the $m$-dimensional Hermitian space and a nondegenerate line;
this gives an $F$-stable algebraic Levi with fixed group
$\operatorname{GU}_m(Q)$.  Its derived fixed group is the
natural $H=\operatorname{SL}_m^\epsilon(Q)$.
Theorem~\ref{thm:type-a} supplies the full natural systems for
every covered $H$-block, including the nonperfect small groups
and their identity systems.  Theorem~\ref{thm:levi-assembly}
therefore applies.  It keeps the full determinant quotient
$R/H$, including its $\ell$-part, and explicitly passes from
$N_R(D\cap H)$ to $N_R(D)$.  Its last paragraph supplies the
stated full ordinary fibres and extension transfer.
Tensor permutations and the actual return on a Frobenius
cycle are included in that theorem.  In particular this
argument uses more than an iAM statement for the simple
quotient of $H$.
\end{proof}

\subsection{Actual rational Levi groups and the nonisolated blocks}

We induct on the semisimple rank, simultaneously over all field
sizes in the remaining range.  Rank one is type $A$.
The even-characteristic ranks two and three use the published
actual-normalizer systems cited above; the nonperfect natural
factor $\operatorname{Sp}_4(2)$ uses
Section~\ref{sec:bc-small-natural}.  The terminal systems at
larger rank have just been constructed independently of this
induction.

For type $C$, place the residual $+1$ and $-1$ eigenspaces of
the semisimple dual label in one symplectic summand.  All other
Frobenius and inverse orbits give actual linear or unitary
factors.  The resulting finite Levi is
\begin{equation}
 L=\operatorname{Sp}_{2r}(q)\times
       \prod_i\operatorname{GL}_{a_i}(q^{d_i})\times
       \prod_j\operatorname{GU}_{b_j}(q^{e_j}).    \label{eq:bc-new-C-Levi}
\end{equation}
It has no determinant constraint.  The dual Levi contains the
full centralizer, so its series normalizer is the Levi itself.
The symplectic factor has smaller rank, and the other factors
use Lemma~\ref{lem:bc-all-odd-linear} at the actual prime
$\ell$.  Similitudes act on each linear or unitary factor by
inner automorphisms; in the unitary case use surjectivity of
the finite-field norm.  Factor cycles keep their extension
fields and contragredient returns.  Theorem~\ref{thm:levi-assembly}
therefore gives the system at the actual $N_L(D)$ for every
specified source block.

For type $B$, let $\mathbf L^*$ be the minimal Levi containing
$C_{\mathbf G^*}^{\circ}(s)$.  The connected inverse image of
a linear packet in Spin is retained.  In a split packet it is
\begin{equation}
 \mathbf H=\{(g,z):z^2\det(g)=1\}.              \label{eq:bc-new-spin-packet}
\end{equation}
For a rational orbit use the product determinant and the
actual Frobenius.  Its derived fixed group is the natural
special linear or unitary group, and the kernel $\mu_2$ of
the orthogonal projection is disjoint from this derived group.
If $K_1$ is the full finite linear or unitary group and
$\delta$ its quadratic determinant character, then
\begin{equation}
 H^F/\mu_2=\ker\delta,\qquad
 \widehat H/\mu_2=K_1,\qquad
 \widehat H=\{x:F(x)x^{-1}\in\mu_2\}.            \label{eq:bc-new-spin-coset}
\end{equation}
Thus $F(x)=z(x)x$, $z(x)\in\mu_2$, is the actual return.
The product of these connected packets and the residual Spin
factor maps to $\mathbf L$ with a central $2$-kernel $Z_0$.
Its rational image $L_0$ has quotient
\begin{equation}
                       L/L_0=H^1(F,Z_0).        \label{eq:bc-new-rational-cosets}
\end{equation}
Apply Theorem~\ref{thm:levi-assembly} directly to
$[\mathbf L,\mathbf L]^F$, using the natural type-$A$ factors
and the smaller-rank Spin factor.  It retains the whole
finite quotient $L/[\mathbf L,\mathbf L]^F$, hence all the
cosets in \eqref{eq:bc-new-rational-cosets}.  Only tensor
characters agreeing on each central intersection descend;
all surviving central characters, including a faithful
$\mu_2$-character, remain in the ordinary systems.  This
gives each specified $L$-block its actual-normalizer system.

We also include the series-normalizer coset explicitly.
Write $R=N'$ for the finite BDR source normalizer and let
$c\in\Bl(R)$ be the source block.  In type $B$,
$L\lhd R$ and $|R:L|\leq2$, by the construction in
\cite[Theorem~4.2]{Ruh22QI}.  Choose a covered $L$-block
$c_0$ with the prescribed defect $D$.  This is the same
actual subgroup on both layers because $\ell$ is odd.
In the ambient stabilizer of $c_0$, apply
\cite[Proposition~1.12]{Ruh22JD} with base $L$, intermediate
layer $R_{c_0}$, and local ambient the stabilizer of $D$.
The local base is $N_L(D)$ and the resulting local layer is
$N_{R_{c_0}}(D)$.  Its block is the specified Brauer block of
the Fong--Reynolds correspondent of $c$.
If $c_0$ moves, Brauer's first main theorem identifies its
local block inertia, and \cite[Theorem~3.14]{NS14} induces
both sides to $R$ and $N_R(D)$.  A block transporter is
corrected within its inertia by a defect conjugator; this
gives both quotient-surjection hypotheses at every upper
subgroup.  The defects agree, so the height differences agree.
Consequently we have the full ordinary block relation for
\[
       \phi_c:\Irr_0(c)\longrightarrow\Irr_0(c_D),
                  \qquad c_D\in\Bl(N_R(D)).
\]
Using the same ordinary coefficients and inducing over moving
regular orbits gives all regular fibres and quotient-line
covariance.  The upper relations and their specified-block
restrictions are \cite[Proposition~3.9(b),(d)]{NS14}; genuine
extensions and all centralizer scalars are preserved.
For type $C$ take $R=L$ and use the preceding assembly map.

For type $B$ apply \cite[Theorem~9.2 and Remark~9.5]{Ruh22QI}
with $Q=D$, which is a characteristic subgroup of itself.
For type $C$ apply Proposition~\ref{prop:ordinary-jordan-transfer}
in its full-centralizer case.  All three transfer inputs are
now explicit: the entire ordinary regular fibres and their
central scalars; extension transfer in the actual field
inertia and equality of fibres over each lower character;
and the specified regular Clifford-inertia block equality.
For the last input use the same global complex and its
Brauer construction, as in \cite[Lemma~2.14]{Ruh22JD} and
\cite[Lemma~9.4]{Ruh22QI}.
The numerical hypothesis in type $B$ is
$\ell\nmid2|H^1(F,Z(\mathbf G))|$, since the latter group
has order at most two.

The full field action uses the two branches of the proof of
published \cite[Theorem~4.2]{Ruh22QI}.  When its field norm
lies in $L$, that proof gives the full field extension.
In the other branch the actual quotient over $L$ is cyclic;
the corresponding local quotient embeds in it.  Over the
ordinary coefficient field $\mathbb K$, the cyclic module
extension retains the entire field order and its genuine
inner return, globally and locally.  This is the local
version used in Remark~9.5.  The integral block comparison
at the regular Clifford inertia is the separate complex
construction just specified.  Thus the general integral
statement over the $\ell'$-part of the field group is not
used as a statement over its $\ell$-part.

Let $R_G$ and $R_D$ denote the ordinary maps of the global
and local Brauer complexes.  The resulting correspondence is
\begin{equation}
 \Omega_B=R_D\phi_cR_G^{-1}:
        \Irr_0(B)\longrightarrow\Irr_0(b_D),
                  \qquad b_D\in\Bl(N_G(D)).       \label{eq:bc-new-transfer}
\end{equation}
The inverse is $R_G\phi_c^{-1}R_D^{-1}$.  The source and
local complexes carry the same actual defect subgroup.
For an arbitrary regular ordinary character above a lower
height-zero character, use the regular global map, the full
source fibre, and the regular local map.  This also supplies
the strengthened natural system needed at the next rank.
The strong central quotient is the one in the transfer
criterion, with local group the quotient of this actual
$N_G(D)$.  This proves the remaining odd nondefining cases
of types $B/C$, and completes their contribution to the
main theorem.

\subsection{The nonperfect natural boundary \texorpdfstring{\(\operatorname{Sp}_4(2)\)}{Sp4(2)}}
\label{sec:bc-small-natural}

The natural factor \(\operatorname{Sp}_4(2)\cong S_6\) requires
its actual algebraic automorphism action, although its derived
simple subgroup is \(A_6\). We give this step separately.
At an odd nondefining prime the only possibilities are \(3,5\).
The proof of \cite[Theorem~5.8]{SF14} constructs the iAM system
for \(U=6.A_6\) with the actual endpoint \(N_U(P)\), for every
noncentral defect group \(P\); the same proof shows that these
are Sylow subgroups. On the trivial central-character sector,
its prescribed strong quotient gives the corresponding system
on \(A_6\), with endpoint \(N_{A_6}(D)\).

Put \(N=A_6\) and \(J=S_6\). Since \(|J:N|=2\) is prime to
\(\ell\), a block of \(J\) and any block of \(N\) it covers have
the same actual defect group after a single conjugation;
in particular \(D\leq N\). Use the full automorphism system on
\(N\), and take its local ambient subgroup to be the stabilizer
of \(D\). Applying \cite[Proposition~1.12]{Ruh22JD}, whose
normal-subgroup argument is \cite[Proposition~4.7(b)]{NS14},
to this intermediate group \(J\) gives a bijection for each
specified covering block of \(S_6\), with local group
\[
                         N_{S_6}(D).
\]
In the case of a moving covered block, apply the proposition
first in its inertia and then induce on both sides by
\cite[Theorem~3.14]{NS14}. All ordinary inverse-factor-set
coefficients are retained; the upper character-triple and
specified-block compatibilities are
\cite[Proposition~3.9(b),(d)]{NS14}.

Finally the restriction
\(\operatorname{Aut}(S_6)\longrightarrow\operatorname{Aut}(A_6)\)
is injective.  Indeed, if \(\alpha\) fixes \(A_6\) pointwise,
then \(x^{-1}\alpha(x)\in C_{S_6}(A_6)=1\) for every
\(x\in S_6\), by comparing its conjugation on \(A_6\).
Its image preserves the given \(S_6\); equivalently,
\(S_6/A_6\) is one of the order-two subgroups of
\(\operatorname{Out}(A_6)=V_4\). Thus the construction respects
the actual inherited field and exceptional graph action.
This proves the natural small-factor system needed in the
Levi induction, including its ordinary regular fibres.
The simple group \(\operatorname{Sp}_4(2)'\) and the extra
cover of \(\operatorname{Sp}_6(2)\) themselves are already
covered by \cite[Theorem~5.8]{SF14}.

\section{\texorpdfstring{Unipotent blocks of type \(D\)}{Unipotent blocks of type D}}
\label{sec:classical-d-unipotent}

Let \(G=\Spin_{2n}^{\epsilon}(q)\), \(n\geq4\).
We first construct all its unipotent blocks at odd
nondefining primes.  In this section a unipotent block
means the entire block in the blockwise series
\(\cE_\ell(G,1)\), including its ordinary
nonunipotent characters.

\begin{theorem}\label{thm:D-unipotent}
Let \(n\geq4\), \(\epsilon\in\{+,-\}\), and let \(\ell\) be an odd
prime not dividing \(q\). Every unipotent \(\ell\)-block of
\(\Spin_{2n}^{\epsilon}(q)\) has a full ordinary source system
at its actual defect normalizer, on the prescribed central
quotient. This includes the full diagram action in split
\(D_4\). The comparison uses the entire height-zero set,
including its ordinary nonunipotent characters.
\end{theorem}

\subsection{Actual signed-cycle sources}

Work initially with \(K=\bG_{\mathrm{ad}}^F\),
\(S=[K,K]\), and \(\Delta=K/S\).
The group \(\Delta\) is an abelian two-group of order
at most four.  Let \((L,\kappa)\) be the marked
unipotent \(e\)-cuspidal source of a block \(B\) of
\(K\), where \(e=\operatorname{ord}_\ell(q)\), and put
\[
 k=e/\gcd(e,2),\quad m=2k,\quad
 A=Z(L)_\ell,\quad K_0=O^\ell(L),\quad M=N_K(A).
 \]
The unipotent source is the marked \(e\)-cuspidal pair supplied by
\cite[Assumption~2.1.2 and Propositions~2.1.6--2.1.7]{Enguehard13}.
These results apply to all classical groups at every odd
nondefining prime, including three. In the signed-cycle model
its toral part consists of \(w\) cycles of length \(k\): positive
cycles if \(e\) is odd and negative cycles if \(e\) is even.
The residual orthogonal factor carries an \(e\)-cuspidal
unipotent character. That character has central defect by
\cite[Assumption~2.1.2 and Proposition~2.1.11]{Enguehard13}.
The centre of its residual derived group and the central
multiplication kernel have two-power order. The same holds for
the cokernel on rational points. Thus the odd part of the
central toral factor splits off, giving the actual finite groups
\begin{equation}
 L=A\times K_0,\qquad
 \kappa=1_A\otimes\kappa_0,\quad
 \kappa_0\in\operatorname{dz}_\ell(K_0),\qquad
 C_K(A)=L,\quad N_K(A)=N_K(L).                      \label{eq:cls-D1}
\end{equation}
Here \(A\) is a full product of \(w\) independent cyclic
\(\ell\)-coordinates. More explicitly, the residual factors
and the prime-to-\(\ell\) torus have no abelian quotient of
\(\ell\)-power order, while \(A\) embeds in the abelianization
and is its entire \(\ell\)-part. Its projection therefore gives
\(L=A\times O^\ell(L)\). This also includes a residual
one-dimensional torus of order prime to \(\ell\).

For completeness the centralizer assertion concerns all components.
Every root outside the residual core is nontrivial on at least
one independent coordinate of \(A\); a coefficient two is
nonzero since \(\ell\) is odd. Hence the connected algebraic
centralizer is the displayed Levi. An element of the full
centralizer can be multiplied by an element of that connected
centralizer to normalize its maximal torus. Its Weyl element
fixes every coordinate of \(A\). The signed-coordinate action is
faithful, so that Weyl element belongs to the residual Weyl
group. This removes every extra component. Finally \(A\) is
characteristic in \(L\), which proves both normalizer equalities.
The Brauer-pair assertion in Proposition~2.1.6 of the cited
reference supplies the specified pair \((A,\operatorname{bl}(\kappa))\).

For \(r\mid m\), let \(G(m,r,w)\) be the subgroup of
\(C_m\wr S_w\) whose product of diagonal entries belongs
to \(C_{m/r}\); the group with \(w=0\) is trivial.
The inertia \(M_\kappa\) can be proper in \(M\).
Its relative group is \(B_w\) or \(D_w\) for
\(e=1,2\), and
\begin{equation}
 W=M_\kappa/L=G(m,1,w)\quad\hbox{or}\quad G(m,2,w)
                                                               \label{eq:cls-D2}
\end{equation}
for \(e>2\).
All permutations of equal signed cycles and all their rotations
have actual normalizer lifts. The only restriction is the total
sign: an odd sign change on the moving support must be compensated
by the graph involution on the residual core. If that core
involution preserves \(\kappa\), the full group \(G(m,1,w)\)
occurs; otherwise only the even phase product occurs.
The index-two possibility therefore includes the empty
residual core and a degenerate symbol.
A normalizer can exchange the two degenerate
marks; one works in the actual source inertia
and then induces over both marks.
Ordinary extension of the unipotent core to its
actual stabilizer, with rational permutations,
is \cite[Theorem~3.3 and its tensor lemmas]{Spaeth25}.
It applies to every invariant ordinary
unipotent source character.

We make the splitting needed for every torus
colour in the full ambient explicit.
Suppose \(A\leq R\) are both normal in \(T\), \(R/A=W\), and
\(W\) has a normal \(\ell'\)-subgroup \(E\)
with \(A^E=1\).
In the preimage of \(E\), choose an
\(\ell'\)-complement \(E_1\).
Conjugacy of complements gives
\[
 R=A\,N_R(E_1),\qquad A\cap N_R(E_1)=1.
 \]
Thus \(W_0=N_R(E_1)\) is an actual complement.
Every other complement is \(A\)-conjugate:
first conjugate its \(E\)-part to \(E_1\),
then its whole normalizer is \(N_R(E_1)\).
It follows that
\begin{equation}
 T=A\rtimes Q,\qquad Q=N_T(W_0),\quad W_0\lhd Q.     \label{eq:cls-D3}
\end{equation}
In the application, work in the actual adjoint ambient generated
by \(K\) and its field and graph automorphisms. Let
\(\widehat T\) be the stabilizer there of the embedded source
pair and its torus \(A\), and take \(R=M_\kappa/K_0\) and
\(T=\widehat T/K_0\), identifying \(A\) with its image.
Here \(K_0=O^\ell(L)\) is characteristic in \(L\), and
\(M_\kappa\) is normal in \(\widehat T\), so both normality
requirements hold. For \eqref{eq:cls-D2}, take the sign or phase subgroup.
Its fixed space is zero except for the trivial group
\(D_1\) on one coordinate. For that boundary case the defect
is cyclic and the relative coefficient group is trivial.
There is also a direct extension argument, needed for the
ordinary source system: the obstruction for a line of the
normal \(\ell\)-group \(A\) has \(\ell\)-power order.
Its inertia quotient in \(T/A\) has cyclic Sylow
\(\ell\)-subgroups, since the field group is cyclic and the
possible graph part has order two; the split rank-four
triality case has already been excluded for this source by
Lemma~\ref{lem:D-source-image}. Restriction to a cyclic Sylow
\(\ell\)-subgroup kills that obstruction, and
restriction--corestriction kills its entire \(\ell\)-part.
Thus every colour extends to its actual inertia in this
boundary case as well. If \(A=1\), the block has defect zero
and uses the identity comparison.
In the split-complement cases, for any ordinary \(\theta\in\Irr(A)\),
\[
 \widehat\theta(au)=\theta(a),\qquad u\in Q_\theta,
 \]
is therefore a genuine extension in the actual
ambient, with all of its field and graph returns.

\subsection{All cyclotomic coefficients}

\begin{lemma}[Root coefficients and scalar returns]\label{lem:D-root-coefficients}
Let \(\ell\) be odd, \(a\geq1\), and let \(V=(\mathbb Z/\ell^a)^w\).
Let \(W\) be \(W(B_w)\) or \(W(D_w)\), in its signed-coordinate
action, with \(w\geq2\) in the \(D\)-case, and let \(R\) be a finite group of automorphisms of the
corresponding root system containing \(W\). Interpret half-integral
\(D_4\) root matrices over \(\mathbb Z_\ell\).
Put \(U=\langle pI\rangle\leq\operatorname{Aut}(V)\), where
\(\ell\nmid p\).
For \(\theta\in V\), every \(\eta\in\Irr(W_\theta)\) extends to
its inertia in \((RU)_\theta\).
The same conclusion holds for \(W=G(m,r,w)\), \(r\in\{1,2\}\)
with \(r\mid m\), \(\ell\nmid m\), \(m\mid\ell-1\), with
\(R=G(m,1,w)\).
\end{lemma}

\begin{proof}
First consider the real root systems.
Let \(\Phi_\theta\) consist of the roots whose pairing with
\(\theta\) vanishes modulo \(\ell^a\). The explicit signed-coordinate
description gives
\[
 W_\theta=W(\Phi_\theta)
   =W(B_z)\times\prod_jS_{b_j}
 \quad\text{or}\quad
 W(D_z)\times\prod_jS_{b_j}.
\]
Here \(z\) is the number of zero coordinates; the \(b_j\) are the
multiplicities of nonzero coordinates modulo sign, with conjugate
signed permutation realizations on those supports. At \(z=0,1\)
the evident empty or trivial factors are used. Since \(\ell\) is
odd, a nonzero coordinate cannot equal its negative, at any
valuation. These equalities follow directly by writing a stabilizing
signed permutation coordinate by coordinate.

It is essential to allow a root element to return \(\theta\) up to
a field scalar. Set
\[
 R^*=\{r\in R:r\theta\in U\theta\}.
\]
This is a subgroup. Every \(r\in R^*\) preserves
\(\Phi_\theta\), since multiplying a root pairing by a unit does
not change its vanishing. Thus \(R^*\) acts on this root system.
The kernel of this action intersects \(W(\Phi_\theta)\) trivially
and centralizes it.

We recall the elementary extension argument for root automorphisms.
For a finite reduced root system \(\Psi\),
\(\operatorname{Aut}(\Psi)=W(\Psi)\rtimes\mathcal D\), where
\(\mathcal D\) permutes its simple roots. For an irreducible
component the character inertia in its diagram group is cyclic
or a subgroup of \(S_3\). Its Schur multiplier is trivial, so
each invariant ordinary irreducible character extends to that
inertia. For repeated isomorphic components take these extensions
on the tensor factors and let permutations act by permutation of
tensor coordinates. This gives an extension of every
\(\eta\in\Irr(W(\Psi))\) to its full inertia in
\(\operatorname{Aut}(\Psi)\). Restriction to the action image of
\(R^*\), followed by inflation, gives an extension to \(R^*_\eta\).

For the complex monomial groups, write each nonzero coordinate
as a phase multiple of a chosen representative of its \(C_m\)-orbit.
No nonidentity phase fixes a nonzero coordinate: if
\((\zeta-1)x=0\), then \(\zeta-1\) is an \(\ell\)-adic unit.
Consequently
\[
 W_\theta=G(m,r,z)\times\prod_j S_{b_j}.
\]
The group \(R^*=\{r\in G(m,1,w):r\theta\in U\theta\}\)
preserves the zero support and permutes nonzero colour supports.
After the chosen diagonal change of coordinates, \(\theta\) is
constant on each nonzero support. An element of \(R^*\) has a
uniform phase on each such support: two different phases cannot
give the same multiple of its nonzero coordinate, by the unit
calculation above. Forgetting these uniform phases gives an
actual homomorphism
\[
 R^*\longrightarrow G(m,1,z)\times
                 \prod_{d\geq1}(S_d\wr S_{c_d}),
\]
where \(c_d\) is the number of nonzero colour supports of size
\(d\). Its kernel intersects \(W_\theta\) trivially and
centralizes \(W_\theta\); its restriction identifies the latter
with \(G(m,r,z)\times\prod_j S_{b_j}\).
Use ordinary Specht modules and their tensor permutation operators
on the nonzero factors. On the zero factor an irreducible of
\(G(m,2,z)\) extends to its inertia in \(G(m,1,z)\), whose
quotient has order at most two. For \(r=1\) the zero-factor
representation is already defined on the full group. Restrict
the tensor extension to the image of \(R^*_\eta\) and inflate.
This treats the actual subgroup even when its zero action and
its permutations of nonzero supports are coupled; no independent
motion of these factors is assumed.

In either case let \(E\) afford this extension. The subgroup
\(R^*_\eta\cap U\) is central, so its matrices are the values of
a linear character \(\omega\). A character of a subgroup of a
finite cyclic group extends to that cyclic group; choose
\(\nu\in\Irr(U)\) with \(\nu|_{R^*_\eta\cap U}=\omega\).
Then
\[
                    E^+(ru)=E(r)\nu(u)
\]
is well-defined on \(R^*_\eta U\).
Its restriction to \((RU)_{\theta,\eta}\) is the required
extension. In the real root case the scalar intersection is
contained in \(\{I,-I\}\). Indeed orthogonality gives \(u^2=1\)
modulo \(\ell^a\), and the torsion-free congruence kernel in
\(\operatorname{GL}_w(\mathbb Z_\ell)\), for odd \(\ell\),
then identifies the root matrix with \(I\) or \(-I\).
The monomial case allows all scalar phases in \(C_m\).
The construction imposes these actual intersections, rather than
replacing a field return by an independent cyclic generator.
\end{proof}

\begin{lemma}[Image of an actual unipotent source]\label{lem:D-source-image}
For the source in \eqref{eq:cls-D1}--\eqref{eq:cls-D2}, its actual
ambient action on \(A\) has the following form.
For \(e=1,2\) its root part preserves the relative root system
\(B_w\) or \(D_w\), including the full \(D_4\) root automorphism
group when triality occurs. For \(e>2\) its image is contained in
\(G(m,1,w)\langle pI\rangle\), except for the split \(D_4\),
\(e=4\) source in Lemma~\ref{lem:classical-quartic-triality}.
The kernel of this action centralizes the relative Weyl group.
\end{lemma}

\begin{proof}
Use signed cycles for the rational torus in the orthogonal
coordinate model. A moving coordinate is a signed cycle of
length \(k=e/\gcd(e,2)\). A root normalizer commuting with its
rational return can permute cycles of the same length, rotate
them, and change their signs; on the cyclotomic coordinate
these operations give \(C_{2k}\wr S_w\). The even-sign condition
selects its subgroup \(G(2k,2,w)\) when the source mark requires
it. Allowing the ambient graph involution removes that condition,
but introduces no further operation. A field map raises torus
coordinates to the \(p\)-th power, hence contributes the scalar
\(pI\); a correction taking the source back contributes one of
the preceding root operators. All of these descriptions are
on the actual signed cycle, so their return elements are retained.

The only extra root automorphisms occur in split \(D_4\).
For \(e=1,2\), the only possible residual cuspidal ranks at most
four are \(0,1,4\). Here is the small-rank check, including the
rational sign. In the symbol description of
\cite[proof of Proposition~5.2(a.3)]{Enguehard13}, a \(1\)-cuspidal
symbol has no hook of length one. After a common shift its rows
are an empty row and a consecutive row of even length \(2d\);
its rank is \(d^2\), and the residual sign is \((-1)^d\).
For \(e=2\), absence of a cohook of length one gives alternating
consecutive rows; the allowed even total length gives rank \(d^2\)
and positive residual sign. Thus, in split rank four, the
rank-one residual core would have negative total sign: for
\(e=1\) the core is negative, while for \(e=2\) the three moving
negative cycles have negative product. It does not occur in the
split form. The remaining sources have residual rank four
(and no moving coordinate), or residual rank zero (the full
four-dimensional torus). Hence triality acts on the full
relative root system \(D_4\) whenever this argument is needed.

For \(e=3,6\), there is one cyclotomic coordinate. The rational
cyclotomic plane is a one-dimensional vector space over
\(\mathbb Q(\zeta_3)\). The finite root centralizer acts by units
of finite order in this field and therefore has image contained
in \(\mu_6\). This is the allowed scalar subgroup of
\(G(6,1,1)\). The remaining nonzero case is \(e=4\): these are
all possibilities because the order polynomial of \(D_4\) has
cyclotomic indices \(1,2,3,4,6\). Its full root centralizer is
computed in Lemma~\ref{lem:classical-quartic-triality}.
The accompanying root calculation independently gives orders
\(36,96,36\) for the full root centralizers at \(e=3,4,6\),
respectively, and cyclotomic image \(C_6\) in the two rank-one cases.
Finally, after \eqref{eq:cls-D3}, a kernel \(Q_A\) has
\(Q_A\cap W_0=1\). Both are normalized by \(Q\), and
\([Q_A,W_0]\leq Q_A\cap W_0\), proving the last assertion.
\end{proof}

\begin{lemma}\label{lem:classical-quartic-triality}
For the \(D_4\), \(e=4\) source, every ordinary
little-group coefficient extends to its full
root and triality inertia at every
\(\ell\)-adic valuation.
\end{lemma}
\begin{proof}
Identify \(\mathbb R^4\) with \(\mathbb C^2\)
by \(z_1=x_1+ix_2,z_2=x_3+ix_4\), and put
\[
 X=\begin{pmatrix}0&1\\1&0\end{pmatrix},\quad
 Z=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\quad
 P=\begin{pmatrix}1&0\\0&i\end{pmatrix},\quad
 H=\frac{1+i}{2}
           \begin{pmatrix}1&1\\1&-1\end{pmatrix}.
 \]
Then
\begin{equation}
 W=\langle iI,X,Z\rangle,\qquad
 R=\langle P,H\rangle,\qquad
 |W|=16,\quad |R|=96,\quad R/W\simeq S_3.            \label{eq:cls-D5}
\end{equation}
Here \(W=\{i^aX^bZ^c:0\leq a<4,\ 0\leq b,c<2\}\).
The identities \(P^2=Z\), \(H^2=iI\),
\(HZH^{-1}=X\), and \((HP)^3=-I\)
show \(W\leq R\) and give its quotient of
order six.  The images act as the full
permutation group on the three Pauli axes.
The realifications preserve the \(24\)
roots \(\pm e_j\pm e_k\) and commute with
\[
 v=\operatorname{diag}(J,J),\qquad
 J=\begin{pmatrix}0&-1\\1&0\end{pmatrix}.
 \]
The even signed monomial centralizer of
\(v\) is \(W\).
Since the full root automorphism quotient
over \(W(D_4)\) has order six, \eqref{eq:cls-D5} is
the entire actual root centralizer.

Exactly six nonidentity \(W\)-elements
have eigenvalue \(1\).
Their fixed lines are
\begin{equation}
 (1,0),\ (0,1),\ (1,1),\ (1,-1),\
                  (1,i),\ (1,-i).                  \label{eq:cls-D6}
\end{equation}
The squared norms of pairwise determinants
are \(1,2,4\).
For every other nonidentity element,
the normal form \(i^aX^bZ^c\) gives
nonzero norm of \(\det(w-I)\) equal
to a power of two.
These are units at every possible
\(e=4\) prime, which is at least five.
Taking a Teichmüller fourth root \(i\),
the same calculation holds over
\(\mathbb Z/\ell^a\).
Divide a nonzero vector by its largest
common power of \(\ell\) and reduce
modulo \(\ell\): two distinct lines in
\eqref{eq:cls-D6} cannot fix it.
Thus a nonzero colour has stabilizer
\(1\) or \(C_2\), uniformly at all
valuations.  The centralizer of a
reflection in \(R\) is diagonal on its
two distinct complex eigenspaces,
hence abelian.  Its lines extend all
ordinary \(C_2\)-coefficients.

For the field action, use the saturated inertia
\(R^*=\{r\in R:r\theta\in\langle pI\rangle\theta\}\).
If \(W_\theta=C_2\), this group normalizes \(W_\theta\) and
therefore centralizes its unique nonidentity reflection.
Consequently it lies in the abelian centralizer just described;
every ordinary character of \(W_\theta\) extends to \(R^*\).
If \(W_\theta=1\), use the trivial representation.
Thus the argument covers a root operator which fixes the colour
only after a field scalar has been applied.

For zero colour, \(W\) has eight lines
and two irreducibles of degree two.
The two degree-two representations are
the displayed natural representation
and its complex conjugate; both extend to \(R\).
The \(R\)-invariant lines are \(1\)
and the determinant, which extend as
those same characters of \(R\).
The other six form two orbits of length
three; their inertia quotient over
\(W\) has order two, so each extends.
This proves every zero-colour case.  The scalar intersection
with the field action is imposed by
the central-product construction of Lemma~\ref{lem:D-root-coefficients}.
\end{proof}

\subsection{Ordinary inverse and the diagonal block anchor}

Tensor the genuine source extension with
the colour and coefficient extensions. Put
\(I_\theta=(M_\kappa)_\theta\), so
\(I_\theta/L=W_\theta\); the colour extension is inflated
from the quotient by \(K_0\). The local ordinary characters are
\begin{equation}
 \Ind_{I_\theta}^{M_\kappa}
       \bigl(\Lambda(\kappa\theta)\eta\bigr),
 \qquad \eta\in\Irr(W_\theta),                      \label{eq:cls-D7}
\end{equation}
over all source colours, modulo actual
source inertia.  This is ordinary
Clifford theory on the actual split
quotient \eqref{eq:cls-D3}.  If the source moves,
Fong--Reynolds induces its unique
covering block and all characters to
\(M\).  The unique source correspondent
also shows that induction of its full
inertia extension remains a genuine
extension.
The actual defect can be chosen as
\(D=A\rtimes P\), where \(P\in\Syl_\ell(W)\).
Here is an identification before any height-zero count is used.
The unipotent defect description, restated in the proof of
\cite[Theorem~5.2]{BS20}, says that a Sylow \(\ell\)-subgroup
of \(C^\circ_{\bG_{\mathrm{ad}}}([\bL,\bL])^F\) is a defect
of \(B\). On the moving signed-cycle support its order is
\(|A|\,|W|_\ell\): the classical order formula and the
lifting-the-exponent identity give the toral contribution
\(|A|\) and the permutation contribution \((w!)_\ell\);
the possible sign index has order two. Odd permutation cycles
have genuine lifts: the Tits kernel is a two-group, so
Schur--Zassenhaus lifts the permutation Sylow subgroup.
Together with \(A\) these form a Sylow subgroup of that
centralizer. They fix the marked core, so this same \(D\)
is a defect of the unique source block in \(M_\kappa\),
and of its Fong--Reynolds block in \(M\).
The common Brauer pair then identifies its induced block with
\(B\). The source normalizer has not replaced the defect
normalizer: the permutation-coordinate argument of
Lemma~\ref{lem:classical-coordinate} makes \(A\) characteristic
in this \(D\), and hence \(N_K(D)\leq M\).
The local degree formula gives height zero exactly when
\begin{equation}
 [W:W_\theta]_\ell\eta(1)_\ell=1.                   \label{eq:cls-D8}
\end{equation}

We now give both ordinary parameter inverses. Start with an
arbitrary \(\chi\in\Irr_0(B)\). By \cite[Theorem~5.2]{BS20}
its dual semisimple \(\ell\)-parameter has a representative
\(t\in(Z(\bL^*)^{F^*})_\ell\), dual to a colour \(\theta\)
of \(A\). The centralizer of this odd-order element is a rational
Levi: in the orthogonal eigenvalue description its nonunit
reciprocal eigenvalue pairs give general linear or unitary
factors and the unit eigenspace gives the residual \(D\)-factor.
There is no minus-one eigenvalue. Lifting across the central
isogeny of two-power degree changes none of this odd-order
centralizer. Denote by \(\bG(t)\) the dual rational Levi in
\(\bG_{\mathrm{ad}}\), chosen to contain \(\bL\).

Proposition~2.3.6 of \cite{Enguehard13}, applied with its
\(s=1\), \(s_0=t\), has all its hypotheses here: the algebraic
centre is connected, its Assumption~2.1.2 permits the prime,
and its Assumption~2.2.3 is the classical Mackey formula.
Since \(t\) is central in \(\bL^*\), the source in that
proposition is exactly \((L,\kappa\widehat t)\). Its
formula~(2.3.6.3) gives
\[
 \Irr(B)\cap\cE(K,t)
   =\cE\bigl(K,(L,\kappa\widehat t)\bigr)
   =\varepsilon\,R_{\bG(t)}^{\bG_{\mathrm{ad}}}
       \bigl(\widehat t\,\cE(G(t),(L,\kappa))\bigr).
\]
The sign \(\varepsilon\) is the usual Jordan sign, chosen to
make the corresponding characters ordinary irreducibles.
Apply \cite[Theorem~3.4]{Rossi25} to this unipotent
\(e\)-Harish--Chandra series, and use the normalized Jordan
map of \cite[Theorems~2.1 and 6.2]{SFTV25}.
To identify the relative group, a normalizer of
\((L,\kappa\widehat t)\) must fix the dual central parameter
\(t\). After correction inside \(L^*\), its dual representative
lies in \(C_{\bG^*}(t)\). Rational normalizer duality, with the
same marked unipotent character, then gives the actual relative
group
\[
 N_{G(t)}(L,\kappa)/L
       \simeq N_K(L,\kappa\widehat t)/L=W_\theta.
\]
Thus \(\chi\) determines exactly one \(\eta\in\Irr(W_\theta)\)
for the chosen marked parameter. Its degree satisfies
\[
 \chi(\theta,\eta)(1)_\ell
      =\frac{|K|_\ell}{|A|\,|W_\theta|_\ell}\eta(1)_\ell.
\]
This proves that a height-zero \(\chi\) gives precisely a
pair in \eqref{eq:cls-D8}. Conversely, the same formula shows
that every pair in \eqref{eq:cls-D8} produces a height-zero
character in this specific block, by the displayed block
identity from Proposition~2.3.6.

There is no extra fusion of labels in this inverse. If two
pairs produce the same character, Jordan decomposition first
conjugates their semisimple parameters. The unipotent
\(e\)-Harish--Chandra partition in that centralizer then
conjugates the marked cuspidal pairs. Adjusting the first
conjugation by this centralizer conjugation gives an element
of the actual marked-source normalizer. This is precisely
Clifford equivalence on the local side of \eqref{eq:cls-D7}.
The reverse implication follows from naturality of induction.
The two degenerate markings are retained as characters of their
actual core; if a normalizer interchanges them, the same
Fong--Reynolds induction is used on both sides.
Propositions~2.1.7--2.1.8 and the inverse in Proposition~2.3.6
of \cite{Enguehard13} keep these rational marked pairs, not
merely their geometric types. The cited Jordan and series maps
are equivariant, so the resulting height-zero bijection is
equivariant in the whole source ambient.

We pass to the actual defect normalizer before descending the
base group. Apply Theorem~\ref{thm:normal-source} with
\(N=K_0\), \(V=M\), and the defect-zero source \(\kappa_0\).
The inertia quotient \(M_{\kappa_0}/K_0=A\rtimes W\) has
\(C_{A\rtimes W}(A)=A\), since the coordinate action of \(W\)
is faithful. The actual ambient is the stabilizer of the
source block in the normalizer of \(A\). It normalizes
\(K_0\) and \(M\), as required. The theorem gives an
equivariant bijection from the source block in \(M\) to its
Brauer correspondent \(b_K\) in \(N_K(D)\).
Composing with the preceding ordinary packet map gives
\[
                 \Irr_0(B)\longrightarrow\Irr_0(b_K),
                 \qquad b_K^K=B.
\]
The normal-source relation has matching Clifford factor sets
on the entire ambient. Therefore a genuine extension of the
source-normalizer character gives a genuine extension of the
matched \(N_K(D)\)-character to its full inertia in the
actual defect normalizer of that ambient. The source,
colour, and coefficient constructions above provide precisely
the former extension. Let \(\mathcal Y\) be the full actual
adjoint automorphism ambient stabilizing \(B\). Since \(A\)
is characteristic in \(D\), every element of
\(N_{\mathcal Y}(D)\) normalizes \(M=N_K(A)\) and
\(K_0\). It also fixes the source block of \(M\): that block
is the unique block of \(M\) with defect \(D\) inducing \(B\),
by Brauer correspondence through \(N_K(D)\leq M\).
Thus it lies in the ambient used for the normal-source theorem.
The target extension is consequently defined on the full
required inertia in \(N_{\mathcal Y}(D)\), including automorphisms which
move a chosen core mark and return after an element of \(M\).

For a nontrivial
\(\delta\in\Irr(\Delta)\), twisting the
unipotent block \(B\) changes its dual
central \(\ell'\)-label from \(1\)
to a nontrivial central \(2\)-element.
The \(\Irr(\Delta)\)-orbit is free.
Lemma~\ref{lem:classical-fourier} proves
that \(B\) restricts irreducibly and
bijectively onto one block \(b\) of
\(S\), including all its ordinary
characters.  Every lower character
has a canonical \(K\)-extension in
\(B\).
The Fourier identity also shows that all blocks of \(K\)
covering \(b\) are the displayed twists \(B\delta\).
Only \(B\) has unipotent central label. Thus every
automorphism stabilizing \(b\) stabilizes \(B\), so the
preceding full ambient contains the required lower character
inertia.
The rational source \(L\) surjects onto \(\Delta\), because
its simply connected preimage is connected and Lang's theorem
gives the full connecting image in \(H^1(F,Z(\bG))\).
At the actual endpoint one also has
\[
 K=S\,N_K(D),\qquad
 N_K(D)/N_S(D)\simeq\Delta.
\]
Indeed \(D\leq S\), since it has odd order, and the unique
block \(b\) of \(S\) under \(B\) is \(K\)-stable. The
Frattini argument for its actual defect groups gives the
first equality. For a nontrivial line \(\delta\) of \(\Delta\),
\(b_K\delta=b_K\) would imply \(B\delta=B\) by block induction.
Consequently the orbit of \(b_K\) is free as well.
Lemma~\ref{lem:classical-fourier} now applies to
\(N_S(D)\lhd N_K(D)\). It gives the canonical local
diagonal extension at the actual defect normalizer, and
the paired extensions have the specified induced-block
anchor at \(K\). Write these extensions as \(\chi_K,\psi_K\).
Their restrictions are irreducible at every
\(S\leq V\leq K\), because they already restrict irreducibly
to \(S\) and \(N_S(D)\), respectively. Since \(K/S\) is
abelian, \cite[Lemma~2.2]{Ruh22JD} now gives
\[
 \bl\bigl(\psi_K|_{N_V(D)}\bigr)^V
       =\bl\bigl(\chi_K|_V\bigr)
                     \qquad(S\leq V\leq K).
\]
This is an anchor on every intermediate diagonal preimage,
including the three order-two preimages when \(\Delta=V_4\).

Except for the natural group \(\Omega_8^+(2)\), the global
canonical diagonal extension extends over its full
field--graph inertia by
\cite[Theorem~3.21]{Spaeth25}:
inflate to the regular group,
extend there, and descend its already
trivial central torus kernel.
For \(\Omega_8^+(2)\), its field--graph group is \(S_3\).
Each character inertia quotient is a subgroup of \(S_3\),
whose complex Schur multiplier is trivial; the same applies
locally. Thus the needed genuine extensions exist in this
case directly, without a universal-cover hypothesis on the
natural group.
The local genuine extension was
constructed above.
We explain the remaining block
correction for split triality.
If \(S\leq K\lhd Y\leq\Aut(S)\) is
the character inertia and
\(R=Y[b]\), the prescribed-character
ramification theorem gives a
correction line on \(R/S\).
Its \(\ell'\)-part is invariant,
by uniqueness on each cyclic
\(\ell'\)-layer
\cite[Lemma~3.7]{KS15}.
The canonical diagonal anchor gives
the same block equality on every
subgroup below \(K\)
\cite[Lemma~2.2]{Ruh22JD};
the same uniqueness forces this line
to be trivial on \((R\cap K)/S\).
It therefore defines an invariant
line on \(RK/K\).

Outside split \(D_4\), \(Y/K\) is abelian, so the descended
line extends. This includes the twisted groups, whose field
and graph operations can form a single cyclic group of order
\(2f\); they need not embed in \(C_2\times C_f\).
In split \(D_4\), \(Y/K\) is a subgroup of \(S_3\times C_f\).
Every subgroup \(F\leq S_3\times C_f\)
has derived group \(1\) or \(C_3\).
For each \(R_0\lhd F\),
\[
 R_0\cap F'=[R_0,F].
 \]
Indeed, if \(F'=C_3\), either \(R_0\)
contains that subgroup, in which
case a transposition acts by inversion,
or their intersection is trivial.
An invariant line on \(R_0\) kills
this intersection and extends through
the abelianization of \(F\).
Taking its \(\ell'\)-part gives the
required extension of the correction
line on \(Y/K\).
It leaves the entire diagonal anchor
unchanged.
Corollary~\ref{cor:anchored-correction}, with its diagonal
subgroup \(J=K\), now supplies the full block relation at every
intermediate upper group. Its line-extension hypothesis is
imposed on \(Y/K\), just verified above; no such property is
being asserted for the larger quotient \(Y/S\).

The comparison is now directly between \(S\) and
\(N_S(D)\). No assertion that an upper-base block-triple
relation automatically restricts to a different base group
is used in this descent.
Unipotent natural blocks kill their
whole central two-subgroup.
The construction on \(S\) is
therefore already the prescribed
strong quotient for their natural
covers; ordinary inflation is
performed only afterwards.
For the full ordinary regular fibres, inflate the canonical
\(K\)-extension to a regular group \(\widetilde G\).
Every character above the fixed natural character is this
extension multiplied by a line of \(\widetilde G/G\), by
Gallagher's theorem; the quotient is abelian. Use the same
line, restricted to the actual local regular normalizer,
on its canonical local extension. Frattini gives the identical
regular quotient on both sides. The associated block systems
therefore preserve every ordinary regular character, every
quotient linear twist, and the full scalar on
\(Z(\widetilde G)\). This is the natural source system at odd
nondefining primes asserted in Theorem~\ref{thm:D-unipotent},
with the entire split triality action.

\section{Type \texorpdfstring{\(D\)}{D} in even characteristic}
\label{sec:classical-d-join}

\begin{theorem}\label{thm:D-even}
At every odd prime, the inductive Alperin--McKay condition holds
for the simple groups of type \(D_n^\epsilon(q)\) with \(q\) even.
The natural groups carry the full ordinary source systems used
in rational Levi subgroups.
\end{theorem}

Throughout this section \(q\) is even and \(\ell\) is odd.

\subsection{Characteristic two and actual rational factors}

In characteristic two, the identity is the
only quasi-isolated semisimple parameter of
adjoint type \(D_n\);
this is \cite[Theorem~4.6,
Example~4.8]{Bonnafe05}.
In fact the ordinary orthogonal model gives the stronger fact
needed for transfer. For a semisimple \(s\), decompose the natural
space into its unit eigenspace and the pairs of eigenspaces for
\(\lambda,\lambda^{-1}\ne1\). In characteristic two there is no
separate minus-one eigenspace. The centralizer is a product of
general linear factors on the nonunit pairs and a connected
orthogonal factor on the unit eigenspace; the latter must have
trivial Dickson invariant because the full element does.
It is precisely a Levi subgroup, with the indicated rational
Frobenius action. Passing through the central isogeny, whose
kernel has only trivial geometric points in this characteristic,
preserves this description. Thus the whole algebraic
\(C_{\bG^*}(s)\) is a proper \(F^*\)-stable Levi whenever
\(s\ne1\). In particular the strictly quasi-isolated initial
blocks are exactly the whole unipotent blocks already constructed.

We induct on the absolute rank \(n\),
simultaneously over all field sizes
and both rational signs.
If \(\bL\) is a proper Levi of \(D_n\),
its simply connected derived group
is a product of type-\(A\) components
and at most one residual \(D_r\);
the sum of their ranks is less than
\(n\).
For a cycle \(j,Fj,\ldots,F^{a-1}j\)
of components, the map
\begin{equation}
 x\longmapsto xF(x)\cdots F^{a-1}(x),
 \qquad x\in\mathbf H_j^{F^a},                     \label{eq:cls-D24}
\end{equation}
is an isomorphism onto the
fixed points of that component
product; projection to the first
factor is its inverse.
A type-\(A\) return gives
\(\SL_m(q^a)\) or \(\SU_m(q^a)\)
with its actual inner correction.

On a residual \(D_r\)-support,
an ambient signed permutation
restricts to a signed permutation.
Modulo \(W(D_r)\) its graph image
has order at most two.
It cannot be the half-integral
triality transformation on \(D_4\).
This proves that the proper-Levi
rank induction of natural
\(D_n^\epsilon\) uses only
\(D_r^\pm\) at smaller rank.
At top rank \(D_4\), every proper
Levi has only type-\(A\)
components; triality can permute
its actual \(A_1^3\)-factors.
The notations \(D_3=A_3\),
\(D_2=A_1^2\), and \(D_1\) as a
torus give the low-rank
interpretations in \eqref{eq:cls-D24}.

Let \(L_0=[\bL,\bL]^F\),
\(\mathbf T=Z^\circ(\bL)\).
The central multiplication has
kernel \(\mathcal K\), and its
fixed-point sequence is
\begin{equation}
 1\longrightarrow\mathcal K^F
 \longrightarrow\mathbf T^F\times L_0
 \longrightarrow L
 \longrightarrow H^1(F,\mathcal K)
 \longrightarrow1.                               \label{eq:cls-D25}
\end{equation}
The kernel need not have two-power
order: in the even-characteristic
\(D_4\) Levi of derived type \(A_2\),
\[
 L\simeq\GL_3(q)\times\F_q^\times,\quad
 L_0\simeq\SL_3(q),\quad
 [L:\mathbf T^F L_0]=\gcd(3,q-1).
 \]
Its scalar \(\mu_3\) intersection
persists although the ambient
rational centre is trivial.
For \(l=zh\in L\) with geometric
\(z\in\mathbf T,h\in[\bL,\bL]\),
\[
 h^{-1}F(h)=zF(z)^{-1}\in\mathcal K.
 \]
This is the genuine rational
diagonal action on the factors.
Choose actual quotient
representatives \(l_a\) in the
relevant defect normalizer.
Their products and operators
have the form
\begin{equation}
 l_al_b=m_{a,b}l_{ab},\qquad
 U_aU_b=\alpha(a,b)\rho(m_{a,b})U_{ab}.              \label{eq:cls-D26}
\end{equation}
The lower factor systems have
the same embedded return
\(m_{a,b}\) and factor set.
Theorem~\ref{thm:levi-assembly}
applies to \eqref{eq:cls-D24}--\eqref{eq:cls-D26}, including
moving covered blocks and the
specified central-defect quotient
blocks.  It gives the source
map at the actual \(N_L(D)\)
and all ordinary regular fibres.
Every type-\(A\) factor is supplied by the natural-group,
all-odd-prime assertion of Theorem~\ref{thm:type-a}, including
its full ordinary regular fibres. For non-universal natural
factors, its proper-Levi step is
Lemma~\ref{lem:a-natural-jordan-transfer}, together with the
direct small-factor systems in Section~\ref{sec:type-a};
no universal-cover hypothesis is imposed on these inputs.
The needed general linear
and unitary rational factors are then furnished by
Theorem~\ref{thm:levi-assembly}; the prime-three-only
linear-factor proposition is not used for other primes.

Every residual \(D_r\) is at
strictly smaller rank.

\subsection{The actual Jordan functors and the standard ambient}

For a semisimple \(\ell'\)-parameter \(s\ne1\), take
\(\bL^*=C_{\bG^*}(s)\), the proper rational Levi just described,
and let \(\bL\) be its dual. Put \(L=\bL^F\).
This satisfies the full algebraic centralizer containment of
\cite[Theorems~5.8 and 5.11]{Ruh22Derived}; no weakening of
that hypothesis is used in this section. The BDR series
normalizer is \(L\), since a rational series normalizer can
be corrected inside \(L^*\) to centralize \(s\).
Let
\[
 \mathcal C=
 G\Gamma_c(Y_{\mathbf U}^{\bG},\cO)^{\mathrm{red}}
 e_s^L.
 \]
Its block summand gives the
global equivalence and, by
\cite[Theorem~7.7]{BDR17}, the
actual subpair correspondence
\((Q,c_Q)\mapsto(Q,b_Q)\),
with subgroup coordinate unchanged.
Conjugate once to install the
specified actual \(D\leq L\).
The Brauer construction at
\(\Delta D\) and normalizer
induction give the local
equivalence between
\(N_L(D)\) and \(N_G(D)\).
If their ordinary maps are
\(R,R_D\), set
\begin{equation}
 \Omega_b=R_D\phi_cR^{-1},\qquad
 \Omega_b^{-1}=R\phi_c^{-1}R_D^{-1}.                \label{eq:cls-D27}
\end{equation}
The same-complex construction
and its Frattini equality give
the required lower equivariance.

For extension transfer through
an order-three diagram element
at \(\ell=3\), use the ordinary
coefficient field \(\mathbb K\),
of characteristic zero, in
\cite[Theorems~5.8 and 5.11]{Ruh22Derived}.
All finite orders are invertible
there. For the universal natural groups,
Proposition~\ref{prop:ordinary-jordan-transfer}
supplies the ordinary transfer and its separate integral
block anchor; here the stronger algebraic containment holds.
For \(\Omega_8^+(2)\) only the preceding ordinary global and
local maps and their natural equivariance are used at this
point. Their construction by the same Brauer complexes does
not require that the finite natural group be a universal
cover; the final extension step is supplied directly below.

For the following standard-ambient extension argument, first
assume that the natural group is the universal cover of its
simple quotient. The sole extra-cover exception in this section,
\(\Omega_8^+(2)\), has the same lower Brauer-complex bijection
and is treated directly below.

Let \(\mathcal B\) be the
standard field--graph group.
It includes the whole \(S_3\)
in split \(D_4\), and
\[
 C_{\widetilde G\mathcal B}(G)
                         =Z(\widetilde G).
 \]
\cite[Theorem~A]{Spaeth25}
gives good natural-group
origins with
\begin{equation}
 (\widetilde G\mathcal B)_\chi
        =\widetilde G_\chi\mathcal B_\chi,
 \quad
 \chi\text{ extending to }G\mathcal B_\chi.         \label{eq:cls-D28}
\end{equation}
When a regular conjugation selects
such an origin, transport
the whole tuple
\((b,c,D,\phi_c)\), both functors
and both systems, then transport
the relation back.
The single equivariant map
\eqref{eq:cls-D27} is unchanged.
Theorem~3.21 of the same
reference supplies the corresponding
regular-group extensions.

The corrected automorphism group
\(\mathcal A\) stabilizing the
Jordan Levi can have a larger
centralizer than the standard
\(\mathcal B\).
Outside split \(D_4\),
\cite[Lemmas~2.3--2.4]{Ruh22JD}
transfers extension between
the commuting corrected
generators and the standard
ones, globally and locally.
Transfer \eqref{eq:cls-D28} backwards
through \(R\), across the
source system, and forwards
through \(R_D\), then return
to \(\mathcal B\).
The final criterion is applied
in the standard ambient.

For split \(D_4\), do this
for each noncyclic Sylow
two- and three-subgroup
of the actual inertia.
The corrected groups have
generators
\[
 \operatorname{ad}(x)\gamma_r,\ F_r,
 \qquad r=2,3,\quad x\in G^{F_0},
 \]
as in \cite[Section~2.3,
Lemmas~2.7--2.8]{Ruh22JD}.
The ordinary functors apply
to these commuting corrected
pairs and their genuine
inner returns.
The source transfers their
extensions, and the local
functor returns them.
\cite[Proposition~2.13]{Ruh22JD}
then kills every Sylow
obstruction by restriction
and corestriction of the
Clifford cocycle.
All remaining prime Sylow
subgroups are cyclic.
This proves joint extension
to the full standard inertia.

\subsection{The block correction and ordinary regular fibres}

Since \(q\) is even, the natural type-\(D\) group has trivial
rational centre and has no diagonal outer automorphisms.
Its effective outer inertia is cyclic, a subgroup of
\(C_2\times C_f\), or, in split rank four, a subgroup of
\(S_3\times C_f\). The preceding transfer gives genuine
extensions of each matched global and local character to its
actual automorphism inertia. The composite
\eqref{eq:cls-D27} has the specified induced-block anchor and
the same actual defect on both sides.

The line-extension condition in Theorem~\ref{thm:upgrade}
holds for every such outer inertia. The abelian cases are
immediate. If \(F\leq S_3\times C_f\) is nonabelian, then
\(F'=C_3\). For a normal subgroup \(R_0\lhd F\), either
\(R_0\cap F'=1\), or a lift of a transposition in \(F\)
inverts \(R_0\cap F'=C_3\). Hence
\[
                  R_0\cap F'=[R_0,F].
\]
Every invariant line of \(R_0\) therefore extends through the
abelianization of \(F\). Taking its prime-to-\(\ell\) part
preserves a prescribed line of prime-to-\(\ell\) order.
Apply Theorem~\ref{thm:upgrade} in the actual automorphism
inertia, whose centralizer of the centreless natural group is
trivial. It supplies every intermediate block equality and
every ordinary upper coefficient, including a nonlinear
coefficient of \(S_3\). The block Butterfly theorem then gives
the required semidirect automorphism realization.

For the regular fibres no diagonal ambiguity remains in this
characteristic. Indeed
\(\widetilde G=GZ(\widetilde G)\) and
\(G\cap Z(\widetilde G)=1\), by Lang's theorem and the trivial
rational centre. Each regular character above \(\chi\) is
\(\chi\otimes\nu\), for a line \(\nu\) of the regular centre.
Match it to \(\psi\otimes\nu\). The common line preserves the
entire central scalar, all quotient twists, and the specified
block at every regular inertia. Equivalently these are the
maps of the integral diagonal complex and its
\(\Delta D\)-Brauer construction, as in
\cite[Lemmas~2.14 and 2.2]{Ruh22JD}. This proves the full
ordinary system required for subsequent Levi assembly.

The natural group \(\Spin_8^+(2)\) is treated directly in
this last extension step. The lower maps
\eqref{eq:cls-D27} and their inverses are obtained from the
same ordinary global and local Brauer complexes and their
natural equivariance. This construction does not use the
universal-cover hypothesis of the final criterion in
\cite{Ruh22JD}. The natural group has
trivial centre and an
extra universal kernel
\(V_4\).  Its natural
lower construction is \eqref{eq:cls-D27}.
Here \(\Aut(S)=S\rtimes S_3\).
For a matched pair, put
\(Y=\Aut(S)_\chi\),
\(H=N_Y(D)\), \(M=N_S(D)\).
Then
\[
 Y=SH,\qquad H/M=Y/S\leq S_3,\qquad C_Y(S)=1.
 \]
Every subgroup of \(S_3\)
has trivial ordinary
Schur multiplier, so
both characters extend.
For \(S_3=\langle r,t:
r^3=t^2=1,\ trt^{-1}=r^{-1}\rangle\),
this follows directly:
normalize projective
operators \(U^3=V^2=1\);
the remaining relation
is \(VUV^{-1}=cU^{-1}\),
\(c^3=1\).
Replacing \(U\) by
\(\zeta U\), \(\zeta^3=1\),
changes \(c\) by
\(\zeta^2\) and removes it.
The cyclic cases require
only one power normalization.

Apply the prescribed-character
ramification theorem.
If its normal outer
ramification subgroup
is \(C_3\), an invariant
\(\ell'\)-correction
is trivial when
\(\ell\ne3\); at
\(\ell=3\) any
three-primary correction
changes no block.
The other normal subgroup
possibilities are immediate.
Theorem~\ref{thm:upgrade}
therefore gives the
full ordinary relation,
including the nonlinear
\(S_3\)-coefficient.
The trivial-extra-kernel
block of the universal
cover is precisely this
natural block, by
\(\cO Ue_{V_4}\simeq\cO S\);
its actual defect normalizer
quotient is exact.
The other three central
colours are the separate
cases of
Theorem~\ref{thm:exceptional-covers}.

In this characteristic the natural central quotient is the
natural group itself. At the extra cover just discussed,
the quotient by the prescribed central kernel is taken
before ordinary inflation; its defect-normalizer quotient
is the actual one. For all other natural type-\(D\) groups
here the standard universal-cover hypotheses apply.

At rank four the quasi-isolated initial blocks in characteristic two
are the unipotent blocks of Section~\ref{sec:classical-d-unipotent},
and every proper Levi has only type-\(A\) derived factors.
At rank \(n>4\), any residual \(D_r\)-factor has \(r<n\).
Equations~\eqref{eq:cls-D24}--\eqref{eq:cls-D27} therefore give
an induction on rank which stays in characteristic two, regardless
of the extension-field size. No nonunipotent quasi-isolated
block of type \(D\) in odd characteristic is an initial case
of this induction.

\section{Groups of type \texorpdfstring{$F_4$}{F4}}\label{sec:f4}

\begin{theorem}\label{thm:f4}
The simple groups $F_4(q)$ satisfy the inductive Alperin--McKay
condition for every prime.  The condition is understood on their
universal covering groups, including $2.F_4(2)$.
\end{theorem}

The defining prime, the prime two, cyclic defect groups, and
$F_4(2)$ are covered by the results recalled in the introduction and
\cite[Proposition~4]{Sambale17}.  We verify below the remaining
ordinary character correspondences for $G=F_4(q)$, $q>2$, and an odd
prime $\ell\nmid q$.  Here $G$ is centreless and is its own universal
cover.  Its outer automorphism group is cyclic; in characteristic two
we include the exceptional graph--field generator.  We use the
cyclic-outer criterion \cite[Lemma~7.1(i)]{BR22} only after reaching
the Brauer correspondent in the actual group $N_G(D)$.

\subsection{Sources and ordinary parameters}

Fix a block $B$ and an actual maximal Brauer pair $(D,b_D)$.
Whenever $A\leq D$ is an abelian characteristic subgroup with
$C_D(A)=A$, put
\[
 L=C_G(A),\qquad M=N_G(A),\qquad
 (A,b_A)\leq(D,b_D).
\]
In the cases used below, except for one explicitly separated row,
$L=\mathbf L^F=A\times K$ with $K=O^\ell(L)$ and
\[
 \operatorname{Irr}(b_A)
   =\{\lambda\theta:\theta\in\operatorname{Irr}(A)\},
 \qquad \lambda=1_A\otimes\kappa,
 \qquad \kappa\in\operatorname{dz}(K).
 \tag{F1}\label{eq:f4-source}
\]
The character $\lambda$ is intrinsic: it is the unique character of
$b_A$ trivial on $A$.  Thus its inertia group $I=M_\lambda$ is also
the inertia group of $b_A$.  Since $C_I(A)=L$, the quotient $I/K$ has
the self-centralizing normal $\ell$-subgroup $AK/K$.

We record two ordinary character facts used repeatedly.  A genuine
extension $E$ of $\lambda$ to $I$ untwists its defect-zero source:
\[
 \mathcal O I e_\kappa\simeq
 \operatorname{End}_{\mathcal O}(V_\kappa)
       \otimes_{\mathcal O}\mathcal O[I/K].
 \tag{F2}\label{eq:f4-untwist}
\]
Here one takes an $I$-stable lattice affording $E$; the defect-zero
algebra $\mathcal O K e_\kappa$ is the corresponding full matrix
algebra.  Since $AK/K$ is normal and self-centralizing, $I/K$ has
one block.  Fong--Reynolds correspondence consequently gives one
block of $M$ over the orbit of $b_A$, namely the actual correspondent
$c$ of $B$.  This assertion concerns the whole ordinary block.

If $I/L$ is an $\ell'$-group, each $\theta\in\operatorname{Irr}(A)$
has a unique extension of $\ell$-power order to $I_\theta/K$.
Existence follows by taking a complement to $A$ in $I_\theta/K$;
uniqueness follows because a quotient of two such extensions has
both $\ell$-power order and $\ell'$-order.  Write it as
$\widehat\theta$.  If $E$ is invariant under the full stabilizer of
the source, then
\[
 E_\theta=E|_{I_\theta}\widehat\theta
 \tag{F3}\label{eq:f4-prime-power-extension}
\]
is covariant under every return to the chosen source.  Clifford
theory now gives all ordinary local characters, with parameters
$(\theta,\eta)$, $\eta\in\operatorname{Irr}(I_\theta/L)$, modulo $I/L$.

On the global side we use the equivariant Jordan decomposition and
unipotent $e$-Harish--Chandra parameterization of
\cite[Theorems~3.2 and~3.4]{Rossi25}.  Their equivariance includes
bijective algebraic endomorphisms commuting with $F$.
For Theorem~3.2 the ambient group is the simple group $\mathbf G$
of type $F_4$, whose centre is connected; the theorem supplies its
Jordan maps for every $F$-stable Levi subgroup.  Theorem~3.4 itself
applies to an arbitrary connected reductive group, so it also
applies to the semisimple centralizers below at the bad prime three.
If $s$ is an $\ell'$-element, set
$\mathbf C=C_{\mathbf G^*}(s)$ and $C=\mathbf C^F$.
All semisimple centralizers in $\mathbf G^*$ are connected.
Let $(\mathbf M,\mu)$ be a marked unipotent $e$-cuspidal pair in
$\mathbf C$, and suppose its central $\ell$-group $A^*$ is identified
dually with $\operatorname{Irr}(A)$.  For $t\in A^*$ put
\[
 C_t=C_{\mathbf C}(t)^F,
 \qquad
 W_t=N_{C_t}(\mathbf M,\mu)/\mathbf M^F.
\]
The global parameter attached to $\eta\in\operatorname{Irr}(W_t)$ is
\[
 X(t,\eta)=J_{G,st}^{-1}
       \bigl(I^{C_t}_{(\mathbf M,\mu)}(\eta)\bigr).
 \tag{F4}\label{eq:f4-global-map}
\]
The local parameter is
\[
 Y(t,\eta)=\operatorname{Ind}_{I_{\theta_t}}^M
       \bigl(E_{\theta_t}\operatorname{Inf}(\eta)\bigr),
 \tag{F5}\label{eq:f4-local-map}
\]
where $\theta_t$ is the line dual to $t$.  A rational normalizer
stabilizing the $\mathbf L^F$-class of $s$ can be corrected inside
$\mathbf L^{*F}$ to centralize $s$.  This correction fixes every
element of $Z(\mathbf L^*)^F_\ell$, and identifies the groups $W_t$
with $I_{\theta_t}/L$, simultaneously for all $t$.  This is the
normalizer identification in \cite[Corollary~3.3]{Rossi25}; it is
also immediate from the proof of \cite[Lemma~2.1]{KM25}.

\subsection{Good odd primes}

Assume $\ell\geq5$.  The non-defining part of the order polynomial is
\[
 \Phi_1^4\Phi_2^4\Phi_3^2\Phi_4^2\Phi_6^2\Phi_8\Phi_{12}.
\]
Only $\Phi_e(q)$ can contribute to its $\ell$-part, so condition
$(*)$ in \cite{Malle14} holds.  By Propositions~2.3--2.4 and
Theorem~2.6 there, the block $B$ has an actual maximal pair of the
form \eqref{eq:f4-source}, with
\[
 D=A=Z(\mathbf L)^F_\ell,\qquad
 N_G(D)=N_G(\mathbf L),\qquad \ell\nmid |N_G(\mathbf L)/L|.
\]
In particular, the local group already is the defect normalizer.

Let $s$ label $\lambda$, put $\mathbf M=C_{\mathbf L^*}(s)$ and
$\mu=J_{L,s}(\lambda)$.  The dual source construction of
\cite[Theorem~2.9 and its proof]{Malle14} identifies
\[
 A^*=Z(\mathbf M)^F_\ell=Z(\mathbf L^*)^F_\ell
 \quad\hbox{and}\quad
 W=N_C(\mathbf M,\mu)/\mathbf M^F=I/L,
 \tag{F6}\label{eq:f4-good-source}
\]
including their mutual action.  The centre closure is equivalently
\cite[Proposition~2.2]{KM25}.  The equality of the embedded central
$\ell$-groups also follows directly from degrees: $\lambda$ and
$\mu$ have central $\ell$-defect, so the Jordan degree formula
gives $|Z(\mathbf M)^F|_\ell=|Z(\mathbf L^*)^F|_\ell$, while
$Z(\mathbf L^*)\leq Z(\mathbf M)$.  For each $t\in A^*$ the same marked
pair is $e$-cuspidal in $C_t$.  The map of blocks in
\cite[Theorem~1, Propositions~3.6 and~4.1]{KM25} sends its unipotent
block to $B$.  Thus every character in \eqref{eq:f4-global-map}
belongs to $B$.

There is no fusion missing from these parameters.  Indeed, if two
values of \eqref{eq:f4-global-map} coincide, first conjugate their
$\ell'$-parts to $s$.  Equality of the Jordan correspondents then
identifies their marked $e$-Harish--Chandra pairs inside $C_t$.
Correcting by that conjugacy leaves an element of
$N_C(\mathbf M,\mu)$, and hence exactly the $W$-identification of
$(t,\eta)$.  This proves injectivity on the parameter orbits.
For completeness, the total number of these orbits is
\[
 |\operatorname{Irr}(A\rtimes W)|=|\operatorname{Irr}(B)|
 \tag{F7}\label{eq:f4-good-count}
\]
by \cite[Theorems~2.8--2.9]{Malle14}.  Consequently the injection is
surjective onto the entire ordinary block.  This use of Malle's
ordinary isotypy is stronger than a count of a unipotent basic set.
All its characters have height zero, and the local assertion follows
from \cite[Proposition~2.7]{Malle14}.

The required source extensions exist by
\cite[Corollary~4.20, Lemma~4.21 and Theorem~7.1(b)]{AHL22}.
For nonunipotent sources their invariance under the full field
stabilizer is \cite[Proposition~8.13]{AHL22}; the cases $l(B)=1$
have $W=1$ by \cite[Proposition~3.6]{Malle14}.
For unipotent sources use
\cite[Theorem~3.3, Lemmas~3.4--3.6 and Remark~3.7(a)]{Spaeth25}.
The characteristic-two exceptional returns are verified below.
Formula \eqref{eq:f4-prime-power-extension} supplies all central
ordinary twists, so \eqref{eq:f4-global-map} and
\eqref{eq:f4-local-map} give a full-stabilizer equivariant bijection.

\subsection{The principal three-block}

Now let $\ell=3$, $e=\operatorname{ord}_3(q)$,
$\varepsilon=1$ or $-1$ according as $e=1$ or $2$, and
$a=v_3(q-\varepsilon)$.
Tables~1--19 of \cite{AHL22} show that the principal block is the
unique block of full defect $3^{4a+2}$.  The apparent full-defect
$A_2\widetilde A_2$ centralizer does not provide another block in
a $3'$-series: its isolated parameter has order three.
Brauer's first main theorem gives the same uniqueness for the
full-defect block of $N_G(P)$, $P\in\operatorname{Syl}_3(G)$.
The equivariant McKay correspondence
\cite[Theorem~B]{CS26} therefore restricts to the two principal
blocks.  We use uniqueness of the full-defect block here, not an
assertion that either group has only one block.

\subsection{All nonprincipal nonabelian three-blocks}

The exhaustion of the remaining nonabelian defect groups is
\cite[Proposition~6.18(b) and Section~6.20]{AHL22}:
they belong to the rows $R_{29},\ldots,R_{34}$, with the existence
conditions in its Tables~25--26.  Thus a row absent at a small value
of $q$ introduces no additional case.  In Table~26 the rows
$R_{29},\ldots,R_{32}$ require $q\ne2$, whereas $R_{33},R_{34}$
require $q\notin\{2,4,8\}$; a block row additionally requires an
actual $3'$-parameter $s$ of the indicated rational class type.
The abelian subgroup in their torus-normalizer models is as follows;
the intrinsic argument after the table proves its uniqueness.
\[
\begin{array}{c|c|c|c}
 D & A\text{ in the notation of AHL}&A\text{ abstractly}&|D|\\\hline
 R_{29},R_{30}&R_{12},R_{11}
     &C_{3^{a+1}}\times C_{3^a}&3^{2a+2}\\
 R_{31},R_{32}&R_{16},R_{17}
     &C_{3^a}^{\,3}&3^{3a+1}\\
 R_{33},R_{34}&R_{18}
     &C_{3^a}^{\,4}&3^{4a+1}
\end{array}
\tag{F8}\label{eq:f4-three-rows}
\]
There is a small-field qualification to the names in the second
column.  Table~26 omits $R_{11},R_{12}$ from its list of radical
subgroups at $q=4,8$, although $R_{29},R_{30}$ are present.
For those two values we take $A$ to be the three-part of the same
mixed torus in the Sylow model of $D$; it is normal of index three
and has the displayed abelian structure.  We do not use the
additional assertion in AHL Lemma~6.9 that this $A$ is radical.
Neither our source construction nor Theorem~\ref{thm:normal-source}
requires that assertion.  Away from these values, the indicated
centralizers and subgroup names agree with AHL Lemmas~6.7--6.9.
In the first and last rows $C_G(A)$ is respectively a mixed maximal
torus of order $(q-\varepsilon)(q^3-\varepsilon)$ and a pure
$\varepsilon$-torus of order $(q-\varepsilon)^4$.  In the middle
row it is a rank-one Levi subgroup.  These are actual rational
groups; the rational central-isogeny coset in
$(\mathrm{SL}_3^\varepsilon\circ_3
\mathrm{SL}_3^\varepsilon).3$ is retained.

Here is also an intrinsic check of the subgroup used in
\eqref{eq:f4-three-rows}.  Write $D=\langle A,u\rangle$ with
$D/A$ of order three.  Its action satisfies
$(u-1)^2A\ne1$, whence $D'=(u-1)A$ is noncentral and
$C_D(D')=A$.  An abelian normal subgroup not contained in $A$
would generate $D$ together with $A$, hence contain $D'$ and
centralize it, a contradiction.  Thus $A=C_D(D')$ is characteristic
and $C_D(A)=A$.  This is the argument of AHL Lemma~6.9.
It can be checked directly in the $F_4$ root lattice: for a mixed
torus put $w=s_1s_2$ or $s_3s_4$, $N=1+w+w^2$,
$K_0=w+2w^2$.  A character $x$ is trivial on its three-part precisely
when
\[
 (N+3^a vK_0)x\equiv0\pmod{3^{a+1}},\qquad 3\nmid v.
 \tag{F9}\label{eq:f4-lattice}
\]
Enumeration of the 48 roots and 1152 Weyl matrices gives no trivial
root and only the identity pointwise stabilizer.  For $a\geq3$ the
largest entries of $N\alpha$ and $N(h-1)$ are at most 12 and 16,
so the congruence reduces to $Nx=0$, $K_0x\equiv0\pmod3$.
The perpendicular $A_2$ has $(u-1)^2A\ne1$; the two pure-torus
order-three classes with two-dimensional fixed space both have
size 32 and nonzero square difference modulo three.
The rank-one annihilator has exactly the roots $\{\alpha,-\alpha\}$
and pointwise Weyl stabilizer $\{1,s_\alpha\}$.
These finite checks certify the asserted centralizers and actions;
the ordinary character exhaustion is proved separately below.
There really are $3'$-parameters for both mixed rows at the two
small fields.  For example, use the simple roots
$e_2-e_3,e_3-e_4,e_4,(e_1-e_2-e_3-e_4)/2$, and represent a torus
point by its values on these roots, as exponents modulo a prime $r$.
For $w=s_1s_2$ or $w=s_3s_4$, one may take
\[
\begin{array}{c|c|c|c|c}
q&r&w&y&\text{rational type}\\\hline
4&7&s_1s_2&(5,3,1,0)&(17,5)\\
4&7&s_3s_4&(0,1,4,1)&(13,5)\\
8&19&s_1s_2&(15,10,1,0)&(17,4)\\
8&19&s_3s_4&(0,10,11,1)&(13,4)
\end{array}
\]
Each column vector $y$ satisfies
$(\varepsilon qw-1)^{\mathsf T}y=0\pmod r$.
Exactly six roots annihilate it, forming the perpendicular $A_2$;
its stabilizer among all 1152 Weyl matrices is precisely that
$A_2$ Weyl group, of order six, and commutes with $w$.
The long-$A_2$ twist $s_1s_2$ has a short-$A_2$ centralizer
(type $17$), while the short-$A_2$ twist $s_3s_4$ has a
long-$A_2$ centralizer (type $13$).  This gives the rational
types in the table, as in AHL Tables~23 and~25.  The executable calculation
\texttt{f4\_small\_field\_parameters\_round3.py} records the
coordinates, matrices and assertions.  Identifying their blocks
and the dual actual defect groups still uses AHL
Tables~13 and~17 and Proposition~6.18; parameter existence alone
does not supply that identification.

For the rank-one row, the kernel and rational cokernel of the
central multiplication map have order at most two.  Its derived
finite group is $\mathrm{SL}_2(q)$, which is perfect for the present
$q>2$, $3\nmid q$.  Hence
$L=A\times O^3(L)$.  The other rows have the same decomposition by
primary decomposition of their tori.  Defect intersection for the
actual subpair at $A$ now gives \eqref{eq:f4-source}.
In every row the canonical character $\lambda$ is regular semisimple
in $L$.  This is immediate for a torus; in rank one its three-part
forces the opposite torus of order $q+\varepsilon$ in the derived
factor.  The canonical character kills $A$, so its parameter has
no nontrivial central three-part.  The degree test is also the
rank-one case of \cite[Lemma~6.14(b)]{AHL22}.

\paragraph{Recovering the precise global parameter.}
The label of this source is the actual rational $3'$-class $s$
labeling $B$.  To see this without losing a rational flag, take a
toral pair $(\mathbf S,\zeta)$ for the source, with $A\leq\mathbf S$
and $\zeta$ of $3'$-order.  Apply
\cite[Proposition~4.11 and Theorem~4.14]{BDR17} along a cyclic flag
of $A$.  Every intermediate identity component contains the same
full-rank torus $\mathbf S$.  The torus enlargement in the cyclic
construction is therefore $\mathbf S$ itself.  The flag generators
centralize this torus, so its Lang commutator is trivial.  On
quotienting by a flag subgroup the kernel and cokernel on rational
torus points are three-groups; $\zeta$ has a unique $3'$-order
continuation.  Thus $i_A$ sends the source pair to the identical
rational toral pair in $\mathbf G$.
Since $\operatorname{Br}_A(e_s)b_A\ne0$, the BDR identity
\[
 \operatorname{Br}_A(e_s)
       =\sum_{i_A(Y)=\mathcal E(s)}e_Y
 \tag{F10}\label{eq:f4-bdr-anchor}
\]
identifies the source parameter with $s$ in its actual rational
conjugacy class.  The argument allows the disconnected intermediate
groups in BDR Proposition~4.11.

By the proof of \cite[Proposition~6.18(b)]{AHL22}, a block in
$\mathcal E_3(G,s)$ not corresponding to the principal block of
$C$ has abelian defect.  Our block is therefore the row marked $1$
in column~5 of the relevant table and has $|D|=|C|_3$.
The tables determine this block uniquely by $(s,|D|)$, as stated
in AHL Section~6.16.  The semisimple character of $\mathcal E(G,s)$
has degree $|G|_3/|C|_3$ in three-part, so its block has this maximal
defect and is $B$.  Accordingly \cite[Proposition~4.3]{KM25}
applies to this precise block.

\paragraph{The inverse for every height-zero ordinary character.}
Put $\mathbf T^*=C_{\mathbf L^*}(s)$.  The local rows give
\[
 A^*=(\mathbf T^{*F})_3=Z(\mathbf L^*)^F_3,\qquad
 W=N_C(\mathbf T^*)/\mathbf T^{*F},\qquad
 |C|_3=3|A^*|,\quad |W|_3=3.
 \tag{F11}\label{eq:f4-nonabelian-relative}
\]
For $t\in A^*$ let $W_t=N_{C_t}(\mathbf T^*)/\mathbf T^{*F}$.
These are precisely the local inertia quotients for the twists
$\lambda\theta_t$.  A Sylow subgroup $P_C$ of this torus normalizer
is Sylow in $C$, and $Z(P_C)\leq A^*$ because $A^*$ is
self-centralizing in $P_C$.

Take an arbitrary $\chi\in\operatorname{Irr}_0(B)$, say
$\chi\in\mathcal E(G,st)$, and write $\rho=J_{G,st}(\chi)$.
The height formula gives
\[
 [C:C_t]_3\,\rho(1)_3=1.
 \tag{F12}\label{eq:f4-height-inverse}
\]
Thus $t$ centralizes a Sylow three-subgroup of $C$.  After conjugating
that subgroup to $P_C$, the group $P_C\langle t\rangle$ is a
three-subgroup, so Sylow maximality gives
$t\in Z(P_C)\leq A^*$.
The torus $\mathbf T^*$ is the centralizer of a Sylow $e$-torus
in $C_t$: in the mixed row its derived $A_2$ is split of sign
$\varepsilon$ and its remaining torus has order $\Phi_{3e}(q)$;
in the other rows Frobenius acts as $\varepsilon q$ on the
relevant root subsystem.  Malle's prime-to-three unipotent
criterion \cite[Proposition~6.5 and Corollary~6.6]{Malle07}
therefore places $\rho$ in the toral $e$-Harish--Chandra series.
Rossi's degree formula identifies its coefficient $\eta$ and gives
exactly
\[
 \mathcal P_B=
 \{(t,\eta):t\in A^*,\ \eta\in\operatorname{Irr}(W_t),\
             [W:W_t]_3\eta(1)_3=1\}/W.
 \tag{F13}\label{eq:f4-bad-parameters}
\]
This is an inverse starting from an arbitrary ordinary character.
Conversely every parameter in \eqref{eq:f4-bad-parameters} lies
in the principal unipotent block of $C_t$ and hence in $B$ by
\cite[Theorem~1 and Proposition~4.3]{KM25}.  If two parameters
give the same character, conjugate their $3'$-parts to $s$ and
restore the toral $e$-Harish--Chandra support inside $C_t$.
The remaining conjugation belongs to $N_C(\mathbf T^*)$.
Thus the quotient by $W$ is exactly the global fusion relation.

\paragraph{Extensions for all ordinary parameters that occur.}
For the toral sources in characteristic two,
$N_G(\mathbf T)=T\rtimes C_V(v)$,
where $V$ is the Tits group, $v$ is the rational twist, and the
Tits kernel is trivial.  The extension
$E_\xi(tw)=\xi(t)$ on its inertia is covariant under field returns;
the relation $F_p^f=\operatorname{Int}(v^{-1})$ on this frame is
retained.  By \cite[Proposition~5.13(a) and Section~8.21]{AHL22},
no nonprincipal nonabelian three-block is stabilized by an odd
power of the exceptional graph--field generator.

The rank-one sources in characteristic two also admit extensions
for every ordinary twist.  In the standard positive or negative
torus frame, \cite[Proposition~4.19(a),(b) and its proof]{AHL22}
gives
\[
 L=Z\times K_0,\qquad
 M=(Z\rtimes V_0)\times K_0,\qquad
 K_0\cong\mathrm{SL}_2(q),\quad V_0\cong W(C_3).
\]
Indeed the root lifts in $V_0$ centralize $K_0$ because the
possible signs in their root actions are trivial in characteristic
two; this is the explicit calculation
$n^{-1}u_\alpha(x)n=u_\alpha(\pm x)$ in the proof of
AHL Proposition~4.19(a).  The Tits kernel is trivial, so these
lifts give the stated complement, rather than merely its Weyl
quotient.  The negative longest lift centralizes these lifts,
so the same complement survives the rational negative twist.
More precisely, in the frame with Frobenius
$F_v=\operatorname{Int}(\dot w_\varepsilon)F_q$, where
$\dot w_\varepsilon=1$ or the longest lift, $F_p$ preserves
$Z$, $V_0$ and $K_0$ and satisfies
$F_p^f=\operatorname{Int}(\dot w_\varepsilon^{-1})$ on the
fixed-point group.
If
$\lambda\theta=\zeta_\theta\otimes\nu$, put
$E_\theta(zvk)=\zeta_\theta(z)\nu(k)$ on its inertia.
Its inertia is
$(Z\rtimes(V_0)_{\zeta_\theta})\times K_0$, so this is a
genuine extension for every ordinary twist.  The formula is
covariant under $F_p$ and under conjugation by $V_0$;
conjugation by $L$ acts innerly on the corresponding inertia
character.  Since $F_p$ preserves $A$, any return to this
source is a product of a field power and an element of $M$.
Consequently covariance holds for the complete field stabilizer,
including its relation
$F_p^f=\operatorname{Int}(\dot w_\varepsilon^{-1})$.
This case does not require a weight-relevant subpair.

For odd $q$, in the pure-torus row put
$H_2=T\cap V$.  All three-power twists have the same restriction
$\delta=\lambda|_{H_2}$.  The construction in
\cite[Lemmas~5.5--5.6 and~6.1]{Spaeth09} gives a line
$\xi_\delta$ on $V_\delta$ extending $\delta$, with value one on
the specified generating root lifts.  Thus
\[
 E_\theta(tv)=(\lambda\theta)(t)\xi_\delta(v),
       \qquad v\in V_{\lambda\theta},
 \tag{F14}\label{eq:f4-tits-extension}
\]
is an extension.  Field automorphisms fix $V$; the lift of the
longest Weyl element is central in $V$.  A return stabilizing the
source has Tits part in $V_\delta$, where the line is invariant
under inner conjugation.  Formula \eqref{eq:f4-tits-extension}
therefore respects the full field stabilizer.

In any characteristic, for a mixed-torus row
$W\cong\mathfrak S_3$ is the full Weyl group
of a regular $A_2$ Levi.  Its connected root stabilizers are
$1$, $C_2$ and $\mathfrak S_3$.  Condition
\eqref{eq:f4-bad-parameters} forces $W_t=W$, so $t$ is central
in $\mathbf C$.  Let $\mathbf H$ be the regular Levi in
$\mathbf G$ dual to $\mathbf C$, with the source torus
$\mathbf T\leq\mathbf H$.  The dual normalizer identification
gives $I=I_{\theta_t}=N_{H}(\mathbf T)$, where $H=\mathbf H^F$.
The linear character of $H$ with central dual parameter $st$
restricts to $\lambda\theta_t$ on $T$, so its restriction to
$I$ is the required extension.  A return fixes the $3'$-part
$s$ and normalizes $\mathbf H$; the linear character of $H$
is determined by its restriction to $T$ and is therefore fixed
whenever that twist is fixed.  This proves covariance under the
complete field return.
This construction uses the regular $A_2$ Levi and its linear
character, not maximal extendibility for an $e$-split Levi of
$\mathbf G$; it therefore also covers $q=4,8$ with the intrinsic
mixed-torus subgroup $A$ specified above.

For the rank-one row with odd $q$, maximal extendibility is
\cite[Corollary~4.20 and Lemma~4.21]{AHL22}.  The possible
geometric and rational centralizer types, and their full relative
groups, are
\[
\begin{array}{c|cc|c}
 i&\varepsilon=1&\varepsilon=-1&W\\\hline
 6&(6,2)&(6,1)&W(B_3)\\
 8&(8,2)&(8,3)&W(A_3)\\
 13&(13,2)&(13,3)&W(A_2)\\
 10&(10,2)&(10,1)&W(C_3)\\
 17&(17,3)&(17,2)&W(A_2)
\end{array}
\tag{F15}\label{eq:f4-rank-one-types}
\]
The full field stabilizer of each such source has odd order.  In
fact an even return degree forces $\varepsilon=1$; AHL Table~23
then gives rational type $1$ for $i=6,8,10$, and type $1$ or $5$
for $i=13,17$.  None occurs in the first column of
\eqref{eq:f4-rank-one-types}.  This is the field-return argument
used in the proof of AHL Proposition~8.13; it is applied here to
the actual source, independently of whether $A$ supports a weight.
Each $W_t$ is the Weyl group of a connected root subsystem, since
Frobenius fixes the ambient Weyl group pointwise.  Hence its group
of linear characters is an elementary abelian two-group.
The extensions of $\lambda\theta_t$ form a torsor for this group.
The point stabilizer acts on that torsor through the odd-order
outer stabilizer.  Averaging in the two-group gives a fixed
extension.  Choosing on orbits and transporting supplies the
covariant extensions needed in \eqref{eq:f4-local-map}.

These constructions give the full local inverse as well.  A local
character over $\lambda\theta$ has degree
$[M:I_\theta]\lambda(1)m$, where $m$ is the degree of its
irreducible projective Clifford coefficient.  Since $|W|_3=3$,
height zero forces
\[
 m_3=|W_\theta|_3/3.
\]
Thus $|W_\theta|_3=3$ and $m_3=1$.  These are exactly the twists
treated above; their genuine extensions turn the coefficient into
an ordinary character $\eta$.  The parameters are exactly
\eqref{eq:f4-bad-parameters}.

\paragraph{The actual defect normalizer.}
Matching \eqref{eq:f4-global-map} and \eqref{eq:f4-local-map}
first gives a bijection from $\operatorname{Irr}_0(B)$ to
$\operatorname{Irr}_0(c)$ in $M$.  Correct an automorphism fixing
$B,D$ by an element of $N_G(D)$ to fix the maximal Brauer pair.
It then fixes the intrinsic source, and all preceding
constructions commute with its action.  The correcting element
acts innerly on $G$ and $M$.

Apply Theorem~\ref{thm:normal-source} to $K\lhd M$, with source
$\kappa$.  Its quotient $I/K$ has the self-centralizing normal
three-subgroup $AK/K$: if $xK$ centralizes $AK/K$, then
$[x,A]\leq A\cap K=1$, so $x\in L=AK$.
The identities
$A=C_D(D')$ and $K=O^3(C_G(A))$ ensure invariance in the entire
block-and-defect stabilizer.  The actual group $D$ is contained
in $I$, since it stabilizes its subpair at $A$ and hence the
intrinsic character $\lambda$.  Moreover
$N_M(D)=N_G(D)$, since $A$ is characteristic in $D$.
Brauer correspondence therefore supplies a block of $M$ with
the prescribed subpair at $D$.  It lies over the $M$-orbit of
$b_A$, so the uniqueness in \eqref{eq:f4-untwist} identifies
it with $c$, with this actual defect group.
We obtain an equivariant bijection from $\operatorname{Irr}_0(c)$
to the actual Brauer correspondent in $N_G(D)$, with the ordinary
upper character systems of that theorem.  Compose the two
bijections.  Only now do we apply \cite[Lemma~7.1(i)]{BR22}.

\subsection{The abelian three-blocks}

Cyclic defect is already known, so assume $D$ noncyclic abelian.
The source classification is
\cite[Corollary~6.19 and Lemmas~6.13--6.14]{AHL22}.
Apart from its disconnected-centralizer row, $D=A$ is the
three-part of the centre of the regular subgroup $\mathbf L$.
This is an $e$-split Levi except for the mixed-torus rows with
$s$ of class type $(18,3),(19,8)$ when $e=1$, and
$(18,7),(19,9)$ when $e=2$.  In those exceptions $\mathbf L$
is an $F$-stable maximal torus; its dual torus is still the
centralizer of a Sylow $e$-torus in $\mathbf C$.
There are exactly
two source forms: a regular semisimple source, and
\[
 A=C_{3^a}^{\,2},\qquad
 [\mathbf L^*,\mathbf L^*]\text{ of type }B_2,\qquad
 \lambda=\widehat s\,\zeta_e,\qquad
 \zeta_e(1)=q(q-\varepsilon)^2/2,
 \tag{F16}\label{eq:f4-B2-source}
\]
where $s\in Z(\mathbf L^*)^F$ is a $3'$-element.
The BDR argument \eqref{eq:f4-bdr-anchor} applies to a toral pair
in the rational series of either source, so it recovers the same
global $s$.  In the regular semisimple cases the preceding toral
inverse applies with $|C|_3=|A^*|$ and $|W|_3=1$: among the
noncyclic abelian rows of AHL Tables~1--19 these are precisely the
principal-centralizer rows.  The other nonprincipal-centralizer
rows are either cyclic or have the $B_2$ source below.  Thus the
same maximal-defect argument identifies $B$ as the semisimple
block, and KM25 Proposition~4.3 gives the reverse block arrow.
In \eqref{eq:f4-B2-source}, AHL Section~6.16 and the $B_2$-marked
table row identify the individual block from $s$ and $|A|=3^{2a}$.
Its relative group satisfies $W\leq D_8$.

We give the missing ordinary inverse in the $B_2$ case explicitly.
Put $\mathbf H=[\mathbf L^*,\mathbf L^*]$,
$R=C_{\mathbf C}^{\circ}(\mathbf H)^F$ and
$Q=C_{\mathbf C}(\mathbf H)^F$.
Use the usual Euclidean $F_4$ roots and put the $B_2$ subsystem
on the $e_3,e_4$ plane.  In odd characteristic its connected
centralizer has roots $\pm e_1\pm e_2$; in characteristic two it
also has $\pm e_1,\pm e_2$, since the extra root commutators have
coefficient $\pm2$.  The cocharacter lattice on this plane is
generated by $e_1+e_2,e_1-e_2$.  Thus the respective derived
centralizers are simply connected of type $A_1^2$ or $B_2$.
Their displayed maximal torus is $Z(\mathbf L^*)$, with
Frobenius $\varepsilon q$.
Centralizing $s$ retains a root subsystem of this group.  Its
degrees are among two and four, and the other factors of those
degrees are prime to three.  Hence
\[
 |R|_3=3^{2a}=|A^*|,
       \qquad A^*=Z(\mathbf L^*)^F_3\in\operatorname{Syl}_3(R).
 \tag{F17}\label{eq:f4-B2-Sylow}
\]
This also controls the possibly disconnected centralizer $Q$.
For $g\in Q$, the groups $(A^*)^g$ and $A^*$ are Sylow
subgroups of the normal subgroup $R$, so correct $g$ by an
element of $R$ to normalize $A^*$.  Since
$C_{\mathbf G^*}(A^*)=\mathbf L^*$, the corrected element
normalizes $\mathbf L^*$ and fixes its unipotent character
$\zeta_e$.  Its image modulo $Z(\mathbf L^*)^F$ embeds in
$W\leq D_8$.  As the three-part of this centre is already in
$R$, $Q/R$ is a $3'$-group.  Consequently every three-element
of $Q$ lies in $R$ and is $R$-conjugate into $A^*$.

Now take any ordinary $\chi\in\operatorname{Irr}(B)$ in the
$st$-series, and let $\rho=J_{G,st}(\chi)$.  The block containing
$\rho$ has a marked unipotent $e$-cuspidal pair
$(\mathbf M_t,\mu_t)$ of quasi-central three-defect, as in the
proof of KM25 Proposition~4.1(b).  By
\cite[Theorem~1 and Proposition~4.1]{KM25}, its transported pair
defines the particular block $B$.  This implication must be
combined with injectivity: \cite[Theorem~A(d)]{KM15} gives a
bijection on $e$-Jordan quasi-central cuspidal pairs for $F_4$
at three, and \cite[Proposition~2.2]{KM25} is a bijection on
their dual unipotent marked pairs.  Both pairs are in this scope.
For the source, $\zeta_e$ is the unipotent $e$-cuspidal character
in AHL Lemmas~5.7 and~6.14(a), and
\[
 \zeta_e(1)_3=3^{2a}
   =|\operatorname{Sp}_4(q)|_3.
\]
Thus it has three-defect zero on the derived $B_2$ factor, and
central, hence quasi-central, three-defect on $\mathbf L^{*F}$;
for the transported pair, quasi-central defect is retained by
KM25 Proposition~3.6.  Thus that transported pair is
$C$-conjugate to $(\mathbf L^*,\zeta_e)$, and the derived pair
of $(\mathbf M_t,\mu_t)$ is $C$-conjugate to
$(\mathbf H,\zeta_e|_{\mathbf H^F})$.
The replacement in Proposition~3.6(b) of that paper requires an
$E_n$ component with $n\geq6$, as its proof states, and cannot
occur in $F_4$.  After this conjugation, $t\in Q$.
By \eqref{eq:f4-B2-Sylow} and the preceding paragraph we may
assume $t\in A^*$.  Both marked pairs are now $e$-split in
$C_{\mathbf C}(t)$ and have the same derived pair.  The
rational-conjugacy argument at the start of the proof of KM25
Proposition~3.6 restores the entire marked pair inside this
centralizer, while fixing $t$.

There are no omitted unipotent coefficients at this last step.
If $st\ne1$, the list of semisimple centralizers in
\cite[Table~25]{AHL22} shows that its centralizer has classical
components and no rational ${}^3D_4$ component.  In particular,
the $A_2\widetilde A_2$ centralizer cannot contain this $B_2$
subsystem.
For classical groups at three, the cuspidal block classification
in \cite[Assumption~2.1.2 and Proposition~2.1.7]{Enguehard13},
together with the unipotent $e$-Harish--Chandra partition, says
that the unipotent characters of this marked block are exactly
its marked series.  This cited assumption permits three for
classical groups.  If $st=1$, then $s=t=1$, and
\cite[Lemma~5.7]{AHL22} lists exactly the five unipotent
characters of the $B_2$-source block.  Thus in both cases
$\rho=I^{C_t}_{(\mathbf L^*,\zeta_e)}(\eta)$ for a unique
ordinary relative coefficient, up to the prescribed normalizer
action.  The converse follows from KM25 Theorem~1.  The same
source-restoring conjugation proves that its fusion is exactly
the $W$-fusion of the parameters.

For all the connected-centralizer abelian rows, the source
extension is supplied by AHL Theorem~7.1(b) and
Proposition~8.13, or by the unipotent extension result of Sp\"ath
when the source is unipotent.  Here $(D,b_D)$ is a maximal
abelian pair and its inertial quotient is a $3'$-group, so it is
relevant in AHL's sense.  If $W=1$ the extension is tautological;
otherwise the tables give $l(B)>1$, as required in its
Hypothesis~8.2.  This argument includes the non-$e$-split
mixed tori just identified.  Since $W$ is a $3'$-group,
\eqref{eq:f4-prime-power-extension} supplies every ordinary twist.
The degree formula gives height zero on both sides.  This proves
the full ordinary bijection for \eqref{eq:f4-B2-source}; here
$M=N_G(D)$ from the start.

\paragraph{The disconnected centralizer.}
The remaining row is $D=R_8\cong C_3^2$, with
\[
 S=\mathbf S^F,\qquad |S|=\Phi_{3e}(q)^2,\qquad
 C_G(D)=S.3,\qquad N_G(D)/S=3.\mathrm{SL}_2(3).
\]
For a block with this defect, the $3'$-line $\lambda_s$ on $S$
has a free orbit under the group of order 72; this is precisely
the defect-group case of \cite[Lemma~6.13(a)]{AHL22}.
The local source is $\operatorname{Ind}_S^{S.3}(\lambda_s)$.
The sum of its three torus block idempotents is primitive by
Fong--Reynolds correspondence, since the inertia of $\lambda_s$
is $S$.  Formula \eqref{eq:f4-bdr-anchor} identifies its actual
maximal pair and global parameter.  The nine local characters are
\[
 \operatorname{Ind}_{S}^{N_G(D)}(\lambda_s\theta_t),
                 \qquad t\in(\mathbf S^{*F})_3.
\]
Globally $C_{\mathbf G^*}(s)=C_{\mathbf G^*}(st)=\mathbf S^*$,
so there are exactly nine singleton Jordan series.  They are in
one block by \cite[Lemma~2.7]{KM25}.  There is no additional
fusion after fixing $s$, since its normalizer orbit is free.
The inverse is restriction to $S$ locally and the Jordan
parameter globally.  A return fixing $s$ is unique modulo $S$,
which proves full equivariance without an extension choice.

\subsection{Exceptional returns and the small covering group}

Let $q$ be even.  The source extensions for unipotent characters
in \cite[Theorem~3.3 and Remark~3.7(a)]{Spaeth25} use all
bijective algebraic endomorphisms, and hence include the
exceptional isogeny.  For a nonunipotent block fixed by an odd
graph--field power, AHL Proposition~5.13 and Section~8.21 leave
toral sources or mixed sources of derived type $A_1^2$ or $B_2$.
For the toral sources use the complement $C_V(v)$ and the
extension already described: the exceptional endomorphism
preserves the Tits representatives, and returning to the torus
frame uses a Tits representative.

For the mixed sources the commuting root lifts in
\cite[Propositions~4.18--4.19 and the proof of
Proposition~8.22]{AHL22} give a complement $V_0\cong C_2^2$ or
$D_8$ centralizing the derived source.  In characteristic two
there is no toral Tits kernel and the group has the product form
$(Z\rtimes V_0)\times K_0$.  The negative-torus twist centralizes
$V_0$, and the exceptional endomorphism preserves the indicated
mixed root subsystem and its Tits group.  For an invariant source
$\lambda=\zeta\otimes\nu$, the formula
\[
 E(zvk)=\zeta(z)\nu(k)
\]
defines a genuine extension on its inertia and is invariant under
the actual return.  Here $\nu$ need not be unipotent: invariance
of $\lambda$ and preservation of the two factors suffice.
The unique power-order extensions in
\eqref{eq:f4-prime-power-extension} supply all ordinary central
twists.  These observations complete the full automorphism action
in the preceding good-prime and abelian three-block constructions.

For $q>2$ every branch has now reached the actual Brauer
correspondent in $N_G(D)$.  The maps are equivariant under the
block-and-defect stabilizer, $Z(G)=1$, and $\operatorname{Out}(G)_B$
is cyclic.  Thus \cite[Lemma~7.1(i)]{BR22} applies to each of
these blocks, including the principal three-block.

For clarity about the exceptional Schur multiplier, the result
used for $F_4(2)$ is the published iAM statement
\cite[Proposition~4]{Sambale17}, whose proof treats the double
cover.  Its full-defect three-block argument can be written with
the following precise normalizer calculation.  Put $X=2.F_4(2).2$.
The proof of \cite[Theorem~4.1]{Malle08NonLie} places its Sylow-three
normalizer inside
\[
 H=C_2\times(\mathrm{PSL}_4(3).2^2).
\]
If $P$ is the upper-unitriangular Sylow three-subgroup, then
$N_X(P)=N_H(P)$.  A diagonal representative centralizing
$P/\Phi(P)$ is scalar; a graph coset exchanges the first and third
simple-root spaces and cannot centralize it.  The remaining
unitriangular centralizer is $Z(P)$.  Hence
\[
 C_X(P)=Z(P)\times C_2.
\]
There are exactly two full-defect blocks of $N_X(P)$, distinguished
by their central $C_2$ character, and therefore exactly two such
blocks of $X$.  The central-character-preserving McKay map of
\cite[Theorem~B]{CS26} restricts to each colour.  This supplies the
upper-group Alperin--McKay assertion used in Sambale's proof.
The other blocks are treated there by the cyclic-defect and
explicit defect-two arguments.  In particular one does not
identify the nonsolvable overgroup $H$ with a Sylow normalizer.
The universal-cover case and hence Theorem~\ref{thm:f4} follow.

\section{The extra cover of \texorpdfstring{\(\Omega_8^+(2)\)}{Omega8+(2)}}
\label{sec:exceptional-covers}

\begin{theorem}\label{thm:exceptional-covers}
The additional central-character sectors of the universal cover of
\(\Omega_8^+(2)\) satisfy iAM at every odd prime.
\end{theorem}

\begin{proof}
Write \(S=\Omega_8^+(2)\), and let \(U\) be its universal cover.
Its centre is \(V_4\), and the outer group \(S_3\) permutes
its three nontrivial central characters \cite{Atlas,Malle08NonLie}.
For each such character \(\nu\), first work on the exact quotient
\(G=U/K\), where \(K=\ker\nu\). Thus \(G=2.S\), its central
character is faithful, and its full outer colour stabilizer is
\(C_2\). It suffices to construct one equivariant system and
transport it over this orbit of three colours.

Here is an actual group model for that stabilizer.
Generate the Weyl group \(Y=W(E_8)\) on the 240 roots.
In doubled coordinates these roots are the 112 vectors with two
entries \(\pm2\), together with the 128 vectors with eight entries
\(\pm1\) and an even number of minus signs. The reflection in a root
\(\alpha\) is \(v\mapsto v-(v\cdot\alpha)\alpha/4\).
Let \(L\) be the lattice generated by the roots after dividing
these coordinates by two. Its Gram determinant is one. On \(L/2L\)
the quadratic form \(x\mapsto(x,x)/2\pmod2\) is nonsingular and
has 136 zeros, including zero, so has plus type.
Two roots have the same image modulo two precisely when they
differ by sign: otherwise their difference has norm less than eight,
whereas a nonzero vector in twice this even lattice has norm at
least eight. The kernel of the Weyl action on the quotient is
therefore \(\{\pm I\}\); connectedness of the root system forces an
element fixing every root line to be a common scalar.
The central inversion belongs to \(Y\): it is the product of
reflections in eight mutually orthogonal roots. The computed orders
\[
 |Y|=696729600,\qquad |Y'|=348364800,\qquad |Z(Y')|=2
\]
identify the image with the full orthogonal group \(O_8^+(2)\)
and its derived image with \(S\). The script also verifies that
\(Y'\) is perfect. Since the determinant kernel has index two,
it equals \(Y'\) and contains \(-I\). Thus \(G=Y'\) is the
required perfect double cover.

We also need the action, not just these group orders.
An element of \(Z(Y)\) preserves every root line, so the same
connectedness argument gives \(Z(Y)=\{\pm I\}=Z(G)\).
If an element outside \(G\) centralized \(G\), it would,
together with \(G\), generate \(Y\), and would therefore be
central in \(Y\), a contradiction. Hence
\[
                      C_Y(G)=Z(G).
\]
Conjugation by \(Y\) consequently has image of order
\(2|S|\) in \(\Aut(G)\), exactly the full colour stabilizer.
In particular its nontrivial outer action is the same action
as that induced by the specified library inclusion
\(2.S<2.S.2\); there is only one nonidentity element of
\(\Out(G)\).

For \(\ell=3,5\), let \(P\in\Syl_\ell(G)\),
\(M=N_G(P)\), and \(H=N_Y(P)\).
The following data are obtained in that permutation inclusion;
the supplied GAP scripts construct the roots, the groups, the
Sylow subgroups, the normalizers, and their class fusion.
The ordinary global tables and their specified index-two fusion
are from \cite{CTblLib}.
\begin{center}\small
\begin{tabular}{@{}rrrrrll@{}}
\toprule
\(\ell\)&\(|P|\)&\(|M|\)&\(|H|\)&\(|C_G(P)|\)&
faithful local degrees&involution orbits\\
\midrule
3&243&1944&3888&18&\(1^4,2^{10},4^4\)&\(1^{12},2^3\)\\
5&25&800&1600&50&\(1^8,2^2,8^6\)&\(1^8,2^4\)\\
\bottomrule
\end{tabular}
\end{center}
In both rows \(C_G(P)=Z(P)\times Z(G)\). The centralizer has
exactly one block over the faithful character of \(Z(G)\),
because \(Z(P)\) is an \(\ell\)-group. This block is
\(N_G(P)\)-stable. Brauer's first main theorem therefore gives
exactly one faithful block \(b\) of \(M\) with defect \(P\).
The global calculation gives exactly one faithful block \(B\)
of full defect, with
\[
 (k(B),k_0(B))=(27,18)\quad(\ell=3),\qquad
 (k(B),k_0(B))=(16,16)\quad(\ell=5).
\]
Brauer correspondence preserves the central \(\ell'\)-character,
so \(b^G=B\). Its global height-zero set has the same orbit
data as the local set displayed above. Pair singleton orbits
and two-element orbits, using the actual order-two action to
transport the second member of each pair. Inner automorphisms
of \(M\) act trivially on its characters, and
\(H/M\simeq Y/G\); thus this is an
\(\Aut(G)_{B,P}\)-equivariant, central-character-preserving
bijection \(\Omega:\Irr_0(B)\longrightarrow\Irr_0(b)\).

For clarity, the passage from these finite data to the full
inductive condition is a character-triple argument.
For \(\psi=\Omega(\chi)\), put
\(Y_\chi=\operatorname{Stab}_Y(\chi)\) and
\(H_\chi=N_{Y_\chi}(P)\). Then \(Y_\chi\) is \(Y\) or
\(G\), according as \(\chi\) is fixed or moved by the outer
action, and equivariance gives
\(H_\chi=\operatorname{Stab}_H(\psi)\).
Frattini gives \(Y_\chi=G H_\chi\), with
\(G\cap H_\chi=M\). The quotients \(Y_\chi/G\) and
\(H_\chi/M\) are cyclic, so \(\chi\) and \(\psi\) have
genuine extensions to those two groups. Their factor sets are
both one, and their scalar characters coincide on the whole
\(C_{Y_\chi}(G)=Z(G)\).
Moreover \(P\) is an actual defect group of both \(b\) and
\(B\), \(b^G=B\), and \(C_{Y_\chi}(P)\leq H_\chi\).
The effective quotient
\(Y_\chi/(G C_{Y_\chi}(G))\) is trivial or \(C_2\), so it
satisfies the linear-extension hypothesis of
Theorem~\ref{thm:upgrade}. That theorem supplies
\[
                  (Y_\chi,G,\chi)\ge_b(H_\chi,M,\psi),
\]
with every intermediate group and every ordinary upper
coefficient included.

Here is the precise change to the ambient in
\eqref{eq:strong-iAM}. Put \(\Gamma=\Aut(G)_{B,P}\),
\(X=G\rtimes\Gamma_\chi\), and let
\(\varepsilon:X\longrightarrow\Aut(G)\) be conjugation on
\(G\). The conjugation images of \(X\) and \(Y_\chi\)
both equal \(\Aut(G)_\chi\): any character stabilizer can
be corrected by an inner automorphism to stabilize \(P\).
The image of \(H_\chi\) is precisely
\(\Aut(G)_{\chi,P}\). Consequently its actual inverse image
in \(X\) is
\[
       \varepsilon^{-1}(\Aut(G)_{\chi,P})
                 =M\rtimes\Gamma_\chi=N_X(P).
\]
The block Butterfly theorem
\cite[Theorem~1.10]{Ruh22JD} therefore gives the required relation
on these actual semidirect groups. This also retains the scalar
condition on all of \(C_X(G)=\ker\varepsilon\), which need
not be central in \(X\), and the ordinary coefficients for
noncyclic subgroups of \(\Gamma_\chi\).

All other positive-defect faithful odd blocks in the ordinary
tables have defect one. At seven this also follows from
\(|G|_7=7\). Their lifts to \(U\) still have cyclic defect,
so they use \cite[Theorem~1.1 and Definition~7.2(iii)]{KS16Cyclic}
on the universal cover. The proof of that theorem uses
\(M=N_U(D)\) and the quotient by \(\ker\chi\cap Z(U)\).
Defect-zero blocks have no noncentral-defect requirement and
use the identity construction.
The extra central kernel has order prime to \(\ell\);
its trivial-character idempotent
\(e_K=|K|^{-1}\sum_{k\in K}k\) gives
\(\cO Ue_K\simeq\cO G\), with commuting Brauer maps, and
\[
       N_{U/K}(DK/K)=N_U(D)/K.
\]
Here \(DK\) has the unique Sylow \(\ell\)-subgroup \(D\),
which proves the normalizer equality. Every automorphism of
\(G\) lifts to \(U\); perfectness makes that lift unique,
and the colour stabilizer fixes \(K\). This identifies the
block and defect stabilizers used above with the ones in the
universal-cover condition. Since the central character on
\(G\) is faithful, its inflation has
\(\ker\chi\cap Z(U)=K\). Thus the construction was made on
the exact central quotient required in iAM. Transport over the
three central colours completes the proof.
\end{proof}

The exceptional type-\(A\) universal covers are included in the
published all-prime input \cite[Section~6.1]{CS15}; the natural
groups needed for the Levi induction were treated separately in
Section~\ref{sec:type-a}. The remaining small covers of types
\(B/C\) and \(F_4\) use the published results identified in their
respective sections.

\section{Completion of the proof}\label{sec:completion}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The published prime-two and defining-characteristic results
dispose of those primes. At odd nondefining primes,
Theorem~\ref{thm:type-a} gives types \(A\) and \({}^2A\), including
the natural systems and the exceptional universal covers.
Section~\ref{sec:bc-reconstruction}, together with
Section~\ref{sec:bc-small-natural}, gives types \(B/C\);
the remaining previously published range is included as stated
there. Theorem~\ref{thm:D-unipotent} gives the whole unipotent
blocks of type \(D\), and Theorem~\ref{thm:D-even} gives every
block when the defining characteristic is two.
Theorem~\ref{thm:exceptional-covers} supplies the extra central
colours of \(\Omega_8^+(2)\).
Finally Theorem~\ref{thm:f4} gives \(F_4\), including its small
universal cover.

At odd nondefining primes, the constructions above are made in
the block stabilizer of an actual defect group. The central quotients in the character-triple
condition are the quotients by
\(\ker\chi\cap Z(G)\); their local groups are the corresponding
quotients of the actual defect normalizers.
The common source and transfer results retain every ordinary
inverse-factor-set coefficient, so the required upper block
relations follow for every intermediate group.
These are exactly the quantifiers in
\eqref{eq:strong-iAM} for the newly constructed cases. The
prime-two and defining-characteristic conclusions use the
published iAM results cited in the introduction, with their
own specified local subgroups; no additional regular-fibre
assertion at those primes is needed here.
\end{proof}

\appendix
\section{Finite certificates}\label{sec:finite-certificates}

The \href{https://github.com/tqyqiqi1509/further-cases-inductive-alperin-mckay-certificates/tree/dbddd4dc7af7b63ea0f1671e49262d46eaa1931e}{\textcolor{CertificateLink}{\textbf{computational certificates on GitHub}}} include the complete scripts and their recorded outputs.
The finite checks used in the proof have the following precise roles.
\begin{center}\small
\begin{tabular}{@{}p{.25\textwidth}p{.42\textwidth}p{.25\textwidth}@{}}
\toprule
Check & Exact result & Use in the proof\\
\midrule
Hessian boundary &
All \(262144\) matrices over \(\mathbb F_4\) are tested;
\(|\GL_3(4)|=181440\), the full normalizer has order \(648\),
and its determinant-one part has order \(216\) &
The natural \(\SL_3(4)\) endpoint\\
Augmentation modules &
The tested boundary cases isolate the order-three kernel at
\((n,\ell,a)=(3,3,1)\) &
A check of the separate exceptional case; the general argument is algebraic\\
Quartic \(D_4\) &
\(|W|=16\), \(|R|=96\); six reflection lines;
abelian reflection centralizers of order \(16\);
linear-character orbits \(1,1,3,3\) &
All ordinary relative coefficients and their actual triality action\\
\(F_4\) root sources &
All \(48\) roots and \(1152\) Weyl elements;
mixed-torus valuation bounds, order-three classes,
rank-one annihilators, and the \(B_2\) complement &
The stated actual centralizers and source actions\\
Extra \(D_4(2)\) cover &
Actual Weyl-group Sylow normalizers at \(3,5\);
faithful global and local block characters and involution orbits &
The two noncyclic extra-cover cases\\
\bottomrule
\end{tabular}
\end{center}

The quartic calculation is reproduced both by exact Gaussian-rational
matrix arithmetic and by an independent Wolfram Language evaluation.
The determinant norms and unit arguments in the proof extend these
finite identities to every admissible \(\ell\)-adic valuation.
The \(F_4\) calculation similarly uses explicit coefficient bounds
for the unbounded valuation parameter; it is not an extrapolation
from finitely many field sizes.
An independent reconstruction at (q=4,8), in both mixed-torus
orientations, checks the source orders, the commutator subgroups,
the root annihilators, and the pointwise Weyl stabilizers. These
small-field checks do not assume that the torus subgroup is radical.
A separate root-datum computation constructs rational semisimple
parameters of orders (7) and (19), respectively, and verifies
their root centralizers and rational relative groups in both
orientations. Identifying their Brauer blocks uses the independent
arguments and references in Section~\ref{sec:f4}.

The GAP computations were executed with GAP \(4.14.0\) and
CTblLib \(1.3.9\). They use the actual group inclusions for local
class fusion and the specified library fusion for the global
index-two inclusion. The archive records version information,
source hashes, and commands. Character counts and orbit checks
are used only at the indicated finite boundaries; the ordinary
block and character-triple arguments are supplied in the text.

\enlargethispage{3\baselineskip}
\end{document}